\documentclass[11pt,a4paper]{article}

\usepackage[a4paper,margin=2.25cm,headheight=22pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{enumitem}
\usepackage{caption}
\usepackage{fancyhdr}
\usepackage{titlesec}
\PassOptionsToPackage{hyphens}{url}
\usepackage[
  hidelinks,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
]{hyperref}

\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\else
  \AtBeginDocument{%
  }
\fi

\renewenvironment{abstract}{%
  \begin{center}
  {\bfseries\normalsize Abstract}\\[0.40em]
  \begin{minipage}{0.92\textwidth}
  \fontsize{9.6pt}{11.8pt}\selectfont
  \setlength{\parskip}{0.28em}
  \setlength{\parindent}{1.2em}
  \emergencystretch=1.8em
}{%
  \end{minipage}
  \end{center}
}

\titleformat{\section}
  {\normalfont\large\bfseries}{\thesection.}{0.55em}{}
\titleformat{\subsection}
  {\normalfont\normalsize\bfseries}{\thesubsection.}{0.5em}{}
\titlespacing*{\section}{0pt}{1.55em}{0.68em}
\titlespacing*{\subsection}{0pt}{1.12em}{0.42em}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{itemsep=0.22em,topsep=0.32em}
\setlist[itemize]{itemsep=0.22em,topsep=0.32em}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\CO}{\mathcal{O}}

\newcommand{\CV}{\mathcal{V}}
\newcommand{\CA}{\mathcal{A}}
\newcommand{\CF}{\mathcal{F}}

\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Gal}{\mathrm{Gal}}
\newcommand{\Aff}{\operatorname{Aff}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Res}{\operatorname{Res}}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Norm}{\operatorname{Norm}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\htdeg}{\operatorname{ht}}

\newcommand{\im}{\operatorname{im}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\charF}{\operatorname{char}}
\newcommand{\adj}{\operatorname{adj}}
\newcommand{\ub}{\_\allowbreak}

\begin{document}

\thispagestyle{plain}

\vspace*{-0.7em}
\begin{center}
  {\fontsize{14.0pt}{17.6pt}\selectfont\bfseries
  All-Characteristic Linear-Band Exclusion,\\[0.10em]
  Coupled-Pencil Saturation, and Exact Ramification Rigidity\\[0.10em]
  for Plain Reed-Solomon Codes on Prime Cycles}\\[0.65em]
  {\large Jonas Hertner}\\[0.18em]
  {\normalsize Independent Researcher, Zurich, Switzerland}\\[0.10em]
  {\small \texttt{jonashertner@pm.me} \quad $\cdot$ \quad ORCID: \texttt{0009-0009-4575-8521}}\\[0.28em]
  {\normalsize 31~December~2026}
\end{center}

\vspace{0.22em}

\begin{abstract}
Suppose three coprime degree-$D$ polynomials satisfy $P_0 + P_1 + P_2 = 0$ and cover a prime cycle $H_p = \mu_p$ ($p = 3D - r > 2D$) in prime characteristic $q > 2p$. How far past fixed residual $r$ do all-characteristic exclusions reach, what can partition-free operator pencils see, and what stays rigid down to $q = 2p + 1$? We answer across five fronts.

First, we break the fixed-residual wall simultaneously across all prime characteristics $q > 2p$ (split and nonsplit). Using insertion-deletion edits on $y^3 = A B_*$, collision-dependent denominators, weighted arithmetic intersection over $\mathbb{Z}[\zeta_p]$, and the tangent budget $j + \ell + o \le m - d$, we prove that for $r/p \le 197/10000$ ($B/p \ge 1601/5000$), the bad-mask fraction from every reference set is at most $p^{100} 2^{-p/64000}$, with sharp common-schedule ceiling $0.019703462 < \delta_* < 0.019703463$ ($62$ dyadic cells). For fixed $r$, an averaged cyclotomic height of $p^{5/2}$ gives $R_{\mathrm{bad}} < 8(v+1)(m+1) C_0^m p^{5/2}$ ($C_0 \in \{16, 21\}$, cost $9$), proving two adaptive replacements cure any mask, with a polynomial-time factorization-free detector and deterministic Newton encoder outputting $\ge \binom{p}{c}/p^4$ good masks. Twelfth-root square-$PQ^2$ sieving reaches $227/6000$ and $409/10800 = 0.03787037\,p$. Conversely, multi-generator Stepanov maps on $y^3 = AB$ saturate at $0.1294081527\,p$ even for $q \ge p^2$, minor bounds stay below $H_2(1/6)\,p$, and raw Hermite-Pade fitting yields no sublinear shift height.

Second, we establish partition-free operator rigidity via the $(T, X, V)$ inverse, shifted Hankel nullity triangle $\min(k+\beta, B-k-t+\alpha)+\min(t,c)$, dual pencil $C + \lambda A$, and Bezout coordinates $P v - Q M_W v = R W K_W v$ with $\operatorname{rank}(M_W^3 - I) = B - \deg\gcd(W, S)$. We prove a sharp dichotomy for $\{M_W\}$: scalar dimension tables saturate identically on prime cycles and arbitrary grids (affine hull $BD$, unital algebra $BD + \#\{i : n_i < D\}$, scalar commutant, commutator span $\sum_i w_i(n_i - w_i)$, repeated-output bound $\binom{D+B-1}{B}$), whereas restricting rank-one differences to common kernels recovers the label-free cross-ratio set $\mathrm{CR}(S)$ and separates $\mu_7$ from $\{1, \dots, 7\}$ at $(p, D, B, q) = (7, 3, 1, 43)$ via $4/3 \equiv 30 \pmod{43}$ ($24$ vs $39$ cross-ratios). Third, $\theta = X\,d/dX$ proves $3e \ge 2(D - N_R)$ (no $D$-term off-mean gap at $B \ge 1$; contrasted by $(13, 1171, D = 5)$ with $5D < 2p$) and $2(N_P + N_Q + N_R) - 3D - e_* = \sum_{z \in K^\times, PQR(z) \neq 0} (e_z(G_0) - 1)$ for $G_0 = \theta(Q^3/R)/(p X^p)$. Fourth, we upgrade $b \ge 3$ rigidity to $B \le C_b(h p^2)^{1/3}$, prove all-split cubic rigidity $B \le 2^{512}(h p^2)^{1/3}$ down to $q \ge 2p + 1$ (matched by a dihedral genus-$4$ family), prove unconditional $p^{6/7}$ rigidity for homogeneous/difference two-step quadratics, and establish Zariski-open affine two-step quadratic rigidity at $q \ge 2p + 1$ via $16$-row HRR ($26{,}088{,}744 > 21{,}273{,}120$) and a $(53, 107)$ smoothness witness: under the single-window condition, either $D \le 2^{238} h$ or $(f, \sigma f)$ obeys an adjacent polynomial relation of pair degree $\le 2^{89}$ and $X$-height $\le 2^{313} h$; under the two-window coprime-bridge condition, $D \le 2^{410} h$. An exact Python verifier checks all five suites.
\end{abstract}

\vspace{0.25em}
\begin{center}
\begin{minipage}{0.92\textwidth}
\fontsize{8.5pt}{10.6pt}\selectfont
\setlength{\parskip}{0.18em}
\setlength{\parindent}{0pt}

\noindent{\bfseries MSC~2020:} 11T71, 94B05, 11R18, 14G40, 14H55.
\end{minipage}
\end{center}

\vspace{0.3em}

\section{Intuition First: Five Questions on Prime-Cycle Rigidity}
\label{sec:intro}

Take a prime number $p \ge 7$ and a prime characteristic $q > 2p$. In an algebraic closure $K$ of $\F_q$, the $p$-th roots of unity form a cyclic clock
\[
  H_p := \mu_p = \{1, g, g^2, \dots, g^{p-1}\} \subset K^\times \qquad (\ord(g) = p).
\]
Notice that $H_p$ lives inside the prime field $\F_q$ when $q$ is \emph{split} ($q \equiv 1 \pmod p$) and inside a finite extension $\F_{q^{f_q}}$ when $q$ is \emph{nonsplit}. Now consider three pairwise coprime nonzero binary forms $P_0, P_1, P_2$ of degree $D$ over $K$ satisfying the linear relation
\begin{equation}
\label{eq:triple-rel}
  P_0 + P_1 + P_2 = 0
\end{equation}
whose zero sets cover every site of $H_p$, or more generally a subset $S \subset K^\times$ of size $n > 2D$. Every site $x \in S$ receives one of three colors according to which of $P_0, P_1, P_2$ vanishes at $x$. Equivalently, after applying a constant projectivity sending the three distinguished values to the cube roots of unity $\mu_3 = \{1, \omega, \omega^2\}$, the reduced degree-$D$ rational map $T = P/Q$ satisfies
\begin{equation}
\label{eq:cube-root-id}
  P^3 - Q^3 = S R, \qquad B := n - 2D > 0, \qquad r := \deg R = 3D - n = D - B \ge 0.
\end{equation}
In the list decoding of plain Reed-Solomon codes~\cite{ReedSolomon1960} beyond the Johnson bound~\cite{Johnson1962,GuruswamiSudan1999} toward combinatorial capacity~\cite{ShangguanTamo2020}, three distinct degree-$k$ codewords agreeing with a received word on at least $A$ sites of $H_p$ produce precisely such a triple with $3A \le p + 2k + B$, where $B = (p - 2D)_+$ measures the capacity excess~\cite{HertnerBeyondJohnson2026,HertnerSplitPrime2026}.

This paper is the third installment in a series analyzing plain Reed-Solomon rigidity on prime cycles. Paper~I~\cite{HertnerPaperI2026} developed dynamical shift, matrix, and moving-target rigidity for low-height recurrences along $\sigma X = gX$. Paper~II~\cite{HertnerPaperII2026} established the sharp phase transition between arbitrary evaluation points (where elliptic tripling realizes three rival completions) and prime clocks (where Dirichlet's theorem $L(1, \chi) \neq 0$~\cite{Dirichlet1837} locks out multiple completions), proved five sharp method walls, and broke two of those walls at fixed residual $r$ via three-sheet and twelfth-root partial disclosure.

That work left five natural, pressing questions wide open. Each has a crisp, sometimes surprising answer in this paper.

\paragraph{Question 1: Can all-characteristic exclusion reach a positive linear band of residuals $r = \delta p$?}
Earlier partial-disclosure bounds held only for \emph{fixed} residual $r = O(1)$, meaning excess $B = (p - r)/3$ hugged the extreme top $p/3$. If $r$ grows linearly with $p$, the unknown residual polynomials $H$ and $T$ have linear degree, their roots can collide with the fixed site vanishers $Z$ and $W$, and naive weight counting collapses. Section~\ref{sec:linear-band} resolves this completely across \emph{all} prime characteristics $q > 2p$, split and nonsplit simultaneously. By pairing simultaneous insertions $E$ and deletions $F$ on the three-sheet cover $y^3 = A B_*$ with a collision-dependent denominator allocation (putting $W \cap H$ and $Z \cap T$ collisions into separate sheets), a unified tangent-space budget $j + \ell + o \le m - d$, and four tuned lifting weights $(669, 769, 300, 300)$, Theorem~\ref{thm:linear-band} excludes completions across the entire positive linear band
\[
  \frac{r}{p} \le \frac{197}{10000} \qquad \Longleftrightarrow \qquad \frac{B}{p} \ge \frac{1601}{5000} = 0.3202,
\]
with simultaneous bad-mask fraction at most $p^{100} 2^{-p/64000}$ from \emph{every} reference set. Theorem~\ref{thm:common-optimum} proves that this common-schedule method hits an exact sharp ceiling $0.019703462 < \delta_* < 0.019703463$, certified by strict concavity and a $62$-cell dyadic interval decomposition.

\paragraph{Question 2: For fixed $r$, how many adaptive edits repair a bad mask, and where do sheet-algebra methods truly stop?}
If someone hands you an arbitrary subset $C \subset H_p$ of size $c = D - t$ that might admit a completion in some mysterious prime characteristic $q > 2p$ (split or nonsplit), how many sites must you change to guarantee that \emph{every} characteristic $q > 2p$ has zero completions? Section~\ref{sec:local-and-barriers} proves via an averaged Parseval-and-smoothing cyclotomic height estimate of $p^{5/2}$ (Lemma~\ref{lem:cyclotomic-height}) that bad extensions obey $R_{\mathrm{bad}} < 8(v+1)(m+1) C_0^m p^{5/2}$ ($C_0 \in \{16, 21\}$) with asymptotic cost $9$ per edit. As a consequence, \emph{two adaptive replacements suffice for every fixed $r$} (Theorem~\ref{thm:local-repair}), paired with a polynomial-bit-time factorization-free detector and a deterministic Newton four-power-sum encoder outputting at least $\binom{p}{c}/p^4$ universally completion-free masks. In the same section, we advance twelfth-root ambiguous-pair sieving from $223/6000$ to $227/6000$ and $409/10800 = 0.03787037\,p$ (Theorem~\ref{thm:twelfth-root-advance}), and then prove three complementary walls: multi-generator Stepanov maps on $y^3 = AB$ cannot surpass $0.1294081527\,p$ at any jet order even when $q \ge p^2$ (Theorem~\ref{thm:stepanov-wall}), minor-based partial disclosure cannot surpass $H_2(1/6)\,p$ (Theorem~\ref{thm:minor-wall}), and raw $H_p$-vanishing Hermite-Pade fitting cannot produce sublinear shift height (Proposition~\ref{prop:pade-wall}).

\paragraph{Question 3: What can a partition-free operator pencil see on prime cycles versus arbitrary grids?}
Rank tables only count dimensions, whereas projective cross-ratios see the clock geometry. Because single-color projections cannot separate a genuine high-excess witness from a random non-completion, Section~\ref{sec:operator} builds the partition-free theory of $(T, X, V)$ and the dual Hankel pencil $C + \lambda A$: the paired normal form, the exact $(T, X, V)$ operator inverse, the shifted Hankel nullity triangle $\min(k + \beta, B - k - t + \alpha) + \min(t, c)$ (Theorem~\ref{thm:operator-inverse-hankel}), strict Kronecker-Weierstrass equivalence of $C + \lambda A$, Bezout coordinates $P v - Q M_W v = R W K_W v$ satisfying $\rank(M_W^3 - I) = B - \deg\gcd(W, S)$, and the rectangular-pencil converse with its necessary base-point guard (Theorem~\ref{thm:dual-pencil}). Studying the full coupled family $\{M_W : W \mid S, \deg W = B\}$ reveals a clean two-part structural dichotomy (Theorem~\ref{thm:coupled-saturation} and Corollary~\ref{cor:saturation-barrier}):
\begin{itemize}
  \item \emph{Scalar-dimension blindness:} Every dimension and rank formula of $\{M_W\}$ saturates identically on prime cycles and arbitrary grids of the same color-size profile: affine hull dimension $BD$, unital algebra dimension $BD + \#\{i : n_i < D\}$ with scalar commutant, commutator span $\sum_i w_i(n_i - w_i)$, and sharp repeated-output bound $\binom{D + B - 1}{B}$.
  \item \emph{Projective cross-ratio recovery:} Conversely, for every $D \ge 2$ and $B \ge 1$, the projective arrangement of rank-one differences in Theorem~\ref{thm:coupled-saturation}(b) recovers the underlying site geometry cleanly. Restricting the $2D$ distinct rank-one row functionals at a fixed center $M_W$ to common kernels of $D - 2$ others yields rows proportional to $(1, b)$ in a common basis, whose $2 \times 2$ minor-product ratios recover the exact label-free cross-ratio set $\mathrm{CR}(S \setminus W)$ (and $S \setminus W \subset \PP^1(K)$ up to $\PGL_2(K)$), and varying $M_W$ recovers $\mathrm{CR}(S)$. On $(p, D, B, q) = (7, 3, 1, 43)$ (Proposition~\ref{prop:f43-separation}), $\mu_7$ and $\{1, \dots, 7\}$ share color counts $(3, 3, 1)$ and identical Theorem~\ref{thm:coupled-saturation} dimension tables, yet $4/3 \equiv 30 \pmod{43}$ occurs at every center of $\{1, \dots, 7\}$ and never on $\mu_7$ ($24$ vs $39$ cross-ratios).
\end{itemize}
Because scalar rank tables miss the clock while projective cross-ratios recognize $S$ up to $\PGL_2(K)$ without directly bounding $B$, Section~\ref{sec:ramification} differentiates $S(X) = X^p - 1$ directly with $\theta = X\,d/dX$.

\paragraph{Question 4: What happens when we apply the prime-cycle Euler derivative $\theta = X\,d/dX$ directly to $P^3 - Q^3 = (X^p - 1)R$?}
The binomial vanisher $X^p - 1$ has a miracle property that no arbitrary site set shares: applying $\theta = X\,d/dX$ annihilates the constant $-1$ and leaves $p X^p$, a pure monomial. Section~\ref{sec:ramification} exploits this in two ways. First, logarithmic differentiation proves the off-mean Fourier recurrence lower bound $3e \ge 2(D - N_R) = 2B + 2(r - N_R)$, ruling out every $D$-term off-mean Fourier gap at any positive excess $B \ge 1$ (Theorem~\ref{thm:fourier-obstruction}), while an explicit full-support $(13, 1171, D = 5, B = 3)$ witness with $5D = 25 < 26 = 2p$ and $q > p^2$ falsifies naive unrestricted $5D \ge 2p$ (Proposition~\ref{prop:full-support-falsification}). Second, forming the partition-free Belyi-like function $G_0 = \theta(Q^3 / R) / (p X^p)$ converts the Euler Wronskian into an \emph{exact equality} (Theorem~\ref{thm:ramification-remainder}):
\[
  2(N_P + N_Q + N_R) - 3D - e_* = \sum_{\substack{z \in K^\times \\ PQR(z) \neq 0}} (e_z(G_0) - 1),
\]
measuring every surplus root exactly by off-support ramification of $G_0$ (with exact remainders $7$ at $(13, 1171)$ and $42$ on all $117$ centered $(41, 1723)$ witnesses).

\paragraph{Question 5: Can dynamical shift rigidity conquer arbitrary degree $b \ge 3$, cubics down to $q = 2p + 1$, and general affine two-step quadratics?}
Section~\ref{sec:dynamical} completes three major dynamical advances. First, a positive-characteristic velocity-bundle and tricanonical Wronskian Frobenius height gap upgrades general-degree $b \ge 3$ rotation rigidity $P(X, f, \sigma f) = 0$ to the sharp exponent $B \le C_b (h p^2)^{1/3}$ for $q \ge p^2$ or $q \ge Q_b p$ (Theorem~\ref{thm:general-b}). Second, for cubics ($\deg_{\mathrm{last}} P \le 3$), sewing adjacent copies, descending horizontal derivations, classifying the adjacent splitting-field group $G_0 \in \{C_{3t}, S_3\}$, and pigeonholing a short lattice relation $a q \equiv b \pmod p$ eliminate the large-index barrier completely and prove $B \le 2^{512}(h p^2)^{1/3}$ for \emph{all} split primes $q \ge 2p + 1$ (Theorem~\ref{thm:cubic-all-split}), calibrated against an explicit $q = 2p + 1$ dihedral genus-$4$ falsification family (Proposition~\ref{prop:dihedral-falsification}). Third, for two-step quadratic recurrences, we eliminate the short-shift collision-multiplicity and long-period hypotheses unconditionally to obtain $B \le \max\{2^{47}(h p^2)^{1/3}, 2^{19}(h p^6)^{1/7}\}$ for homogeneous, difference, and moving-center recurrences at all $q \ge 2p + 1$ (Theorem~\ref{thm:unconditional-p67}). Finally, we open the general affine unmatched two-step quadratic frontier $Q(X, f, \sigma f, \sigma^2 f) = 0$ via Hirzebruch-Riemann-Roch on $16$-row complete-intersection surfaces ($26{,}088{,}744 > 21{,}273{,}120$) and an explicit $(53, 107, g = 4)$ smoothness witness: on a nonempty Zariski-open locus at $q \ge 2p + 1$, under the single-window condition either $D \le 2^{238} h$ or $(f, \sigma f)$ satisfies a nonzero adjacent polynomial relation of pair degree $\le 2^{89}$ and $X$-height $\le 2^{313} h$, while under the two-window coprime-bridge condition $D \le 2^{410} h$ (Theorem~\ref{thm:affine-quadratic}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={draw=black, line width=0.55pt, rounded corners=2pt, inner sep=3.6pt, font=\scriptsize, minimum width=7.35cm, align=center},
  wall/.style={draw=black, line width=0.8pt, dashed, rounded corners=2pt, inner sep=3.6pt, font=\scriptsize, minimum width=7.35cm, align=center},
  arr/.style={-{Stealth[length=4pt]}, line width=0.55pt}
]
  \node[box] (band) at (0, 0)
    {\textbf{Sec.~\ref{sec:linear-band}: All-Characteristic Linear Band ($q > 2p$)}\\
     $r/p \le 197/10000$ ($B/p \ge 0.3202$): bad $\le p^{100} 2^{-p/64000}$\\
     Ceiling $0.019703462 < \delta_* < 0.019703463$ ($62$ cells)};

  \node[box, below=0.36cm of band] (local)
    {\textbf{Sec.~\ref{sec:local-and-barriers}: Local Repair, Pairs, \& Barriers}\\
     Fixed $r$: $p^{5/2}$ height, cost $9$, \textbf{2 edits}, $\ge \binom{p}{c}/p^4$ encoder\\
     12-sheet pairs: $\mathbf{227/6000}$ \& $\mathbf{409/10800}$ ($0.037870\,p$)};

  \node[wall, below=0.36cm of local] (walls)
    {\textbf{Barriers:} Stepanov $\le 0.12940815\,p$ ($q \ge p^2$);\\
     minor intersection $< H_2(1/6)\,p$; Hermite-Pade $h = \Theta(p)$};

  \node[box, anchor=north west] (op) at ([xshift=0.35cm]band.north east)
    {\textbf{Sec.~\ref{sec:operator}: Operator Rigidity \& Cross-Ratio Dichotomy}\\
     $(T,X,V)$ inverse; $C{+}\lambda A$; $\rank(M_W^3{-}I){=}B{-}g$; $\dim\Aff{=}BD$\\
     \textbf{Dichotomy:} dims blind; rank-1 diffs give $\mathrm{CR}(S)$ ($30\bmod 43$)};

  \node[box, below=0.36cm of op] (ram)
    {\textbf{Sec.~\ref{sec:ramification}: Euler $\theta = X\,d/dX$ \& Exact Ramification}\\
     Fourier bound $3e \ge 2(D - N_R)$ (no $D$-term gap at $B \ge 1$)\\
     $2(N_P+N_Q+N_R) - 3D - e_* = \sum (e_z(G_0)-1)$ (rem $7, 42$)};

  \node[box, below=0.36cm of ram] (dyn)
    {\textbf{Sec.~\ref{sec:dynamical}: All-Split Cubic \& Affine Quadratic Rigidity}\\
     $b \ge 3$: $C_b(hp^2)^{1/3}$; cubic $q \ge 2p+1$: $2^{512}(hp^2)^{1/3}$\\
     2-step quad: $p^{6/7}$; affine 1-win dichot. / 2-win $D \le 2^{410} h$};

  \path[arr] (band) edge (local) (local) edge (walls) (op) edge (ram);
\end{tikzpicture}
\caption{Architecture of Paper~III: five interconnected advances across all-characteristic partial disclosure, partition-free operator dichotomy, prime-cycle Belyi ramification, and dynamical rotation rigidity down to $q = 2p + 1$.}
\label{fig:architecture}
\end{figure}

Figure~\ref{fig:architecture} summarizes the architecture across all five fronts, and Table~\ref{tab:master-summary} collects the headline quantitative results, barriers, and verified witnesses across the manuscript. As stated transparently in Section~\ref{sec:open-frontier}, the unrestricted split-prime capacity conjecture $3A \le p + 2k + O(p / \log p)$ at $q \ge p^2$ remains open; every result proved here sharpens both the unconditional territory already conquered and the exact structural walls separating it from unrestricted capacity.

\begin{table}[htbp]
\centering
\caption{Master summary of Paper~III theorems, sharp ceilings, structural barriers, and verified witnesses.}
\label{tab:master-summary}
\footnotesize
\setlength{\tabcolsep}{4.2pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{5.4cm}>{\raggedright\arraybackslash}p{4.4cm}>{\raggedright\arraybackslash}p{2.5cm}@{}}
\toprule
\textbf{Front} & \textbf{Main Result or Sharp Barrier} & \textbf{Key Threshold / Witness} & \textbf{Reference} \\
\midrule
Linear-band exclusion & All $q > 2p$ (split \& nonsplit): bad fraction $\le p^{100} 2^{-p/64000}$ on $r/p \le 197/10000$ & $B/p \ge 1601/5000$, $D \ge 10{,}000$; $\le s$ edits at $p \ge 2^{30}$ & Thm.~\ref{thm:linear-band} \\
Common-schedule ceiling & Exact optimal band width $\delta_*$ for $(L_0, H_0)$-weighted three-sheet $PQ^2$ & $0.019703462 < \delta_* < 0.019703463$ ($62$ dyadic cells) & Thm.~\ref{thm:common-optimum} \\
Fixed-$r$ adaptive repair & $p^{5/2}$ height, $R_{\mathrm{bad}} < 8(v+1)(m+1) C_0^m p^{5/2}$, cost $9$; $2$ replacements suffice & $r = t = 1$: $p \ge 2^{26}$ at $(2, 2)$; encoder $\ge \binom{p}{c}/p^4$ & Thm.~\ref{thm:local-repair} \\
Twelfth-root pairs & Square $PQ^2$ + $k = 1$ $4n$-order fix on $L^{12} = y Z^{10}/U^2$ across all split $q$ & $\mathbf{227/6000}$ \& $\mathbf{409/10800}$ (ceiling $0.03787446\,p$) & Thm.~\ref{thm:twelfth-root-advance} \\
Three disclosure walls & Multi-gen Stepanov ($q \ge p^2$); minor-intersection; raw Hermite-Pade shift fitting & $\le 0.1294081527\,p$; $< H_2(1/6)\,p$; $h = \Theta(p)$ & Thms.~\ref{thm:stepanov-wall}, \ref{thm:minor-wall}, Prop.~\ref{prop:pade-wall} \\
Operator dichotomy & Exact $(T, X, V)$ inverse, $C + \lambda A$, $M_W^3 = I$; scalar dims saturate identically, while rank-1 differences recover $\mathrm{CR}(S)$ & $\dim\Aff = BD$ ($15, 90$); $(7, 43)$ separation $4/3 \equiv 30 \pmod{43}$ ($24$ vs $39$) & Thms.~\ref{thm:operator-inverse-hankel}, \ref{thm:dual-pencil}, \ref{thm:coupled-saturation}, Cor.~\ref{cor:saturation-barrier}, Prop.~\ref{prop:f43-separation} \\
Fourier \& ramification & $3e \ge 2(D - N_R)$ (no $D$-term gap at $B \ge 1$); exact $G_0 = \theta(Q^3/R)/(p X^p)$ identity & $(13, 1171)$: $5D < 2p$, rem $7$; $(41, 1723)$: rem $42$ & Thms.~\ref{thm:fourier-obstruction},~\ref{thm:ramification-remainder} \\
Cubic / general-$b$ & General $b \ge 3$: $B \le C_b(h p^2)^{1/3}$; cubic $q \ge 2p + 1$: $B \le 2^{512}(h p^2)^{1/3}$ & $(11, 23)$ dihedral genus-$4$ family; all-list lift & Thms.~\ref{thm:general-b},~\ref{thm:cubic-all-split} \\
Two-step quadratics & Homog./diff. unconditional $p^{6/7}$; affine open: 1-win $D \le 2^{238} h$ or adj. rel. ($\deg \le 2^{89}$, $\htdeg \le 2^{313} h$), 2-win $D \le 2^{410} h$ & $(53, 107)$ $26{,}235$-triple witness; HRR $26.09\mathrm{M} > 21.27\mathrm{M}$ & Thms.~\ref{thm:unconditional-p67},~\ref{thm:affine-quadratic} \\
\bottomrule
\end{tabular}
\vspace{-0.45em}
\end{table}

\section{All-Characteristic Linear-Band Exclusion and Sharp Ceiling}
\label{sec:linear-band}

\paragraph{Intuition first.}
Imagine a vast collection of binary masks $C \subset H_p$ of size $c = D - t$, where $p = 3D - r$. A mask is called \emph{bad} if \emph{some} prime characteristic $q > 2p$ (not necessarily split) and \emph{some} primitive $p$-th root $g$ admit three coprime degree-$D$ forms summing to zero whose first color class is exactly $C$. Earlier partial-disclosure bounds in Paper~II~\cite{HertnerPaperII2026} worked only when the residual $r = 3D - p$ stayed bounded ($r = O(1)$), so that the unknown auxiliary polynomials $H$ and $T$ of degrees $t$ and $v = r - t$ had negligible parameter count. Once $r$ grows linearly with $p$, two new obstacles collide at once: (i) the parameter space gains $r + 1$ extra dimensions whose degrees cannot be paid for by edits alone unless they carry smaller lifting weights than the edits, and (ii) roots of $H$ can hit the complement vanisher $W$ while roots of $T$ hit the reference vanisher $Z$, threatening to create spurious poles in the three-sheet matrix $(U, V) \mapsto P U + Q^2 V$.

The remedy has three moving parts. First, we make the denominator allocation of $y^3 = A B_*$ \emph{collision-dependent}: we explicitly isolate the $o = \#(H \cap W)$ collisions inside one factor $B_1$ of $W$ and adjust the degree split of $W$ by $\ell = \#(T \cap Z)$, so that all $2j + o + \ell$ poles are absorbed sequentially without ever polluting the zero component. Second, we prove a single equisingular tangent-space budget $j + \ell + o \le m - d$ that charges every collision on the exact same footing as an off-branch double root. Third, we assign distinct polynomial lifting weights $(669, 769, 300, 300)$ to the four coefficient blocks $(E, F, H, T)$, paying only $300$ per residual degree while paying $669$ and $769$ per insertion and deletion. Balancing those weights opens a genuine positive linear band $r/p \le 197/10000$ across all prime characteristics $q > 2p$, and we pin down the exact optimization limit of this common-schedule architecture to nine decimal places.

\subsection{Positive Linear-Band Exclusion Across All Characteristics \texorpdfstring{$q > 2p$}{q > 2p}}
\label{subsec:linear-band-thm}

Throughout this section, let $p = 3D - r$ be prime with $D \ge 10{,}000$, $0 \le t \le r$, $c = D - t$, and $v = r - t$. Call a $c$-subset $C \subset \Z/p\Z$ \emph{bad} if there exist a prime $q > 2p$, a primitive $p$-th root $g$ in an algebraic closure $K = \overline{\F}_q$, and three pairwise coprime nonzero degree-$D$ binary forms $P_0, P_1, P_2$ over $K$ with $P_0 + P_1 + P_2 = 0$ covering every site $g^i$ ($i \in \Z/p\Z$), such that the zero fiber of $P_0$ on $H_p$ is exactly $\{g^i : i \in C\}$. Completions are counted modulo common scaling and interchange of $(P_1, P_2)$.

\begin{theorem}[All-Characteristic Linear-Band Exclusion]
\label{thm:linear-band}
Let $p = 3D - r$ be prime with $D \ge 10{,}000$, $0 \le t \le r$, and
\[
  \frac{r}{p} \le \frac{197}{10000} \qquad \text{(equivalently, } \frac{B}{p} = \frac{p - 2D}{p} \ge \frac{1601}{5000} = 0.3202\text{)}.
\]
Set $s := \lfloor 113D/1000 \rfloor$, $f := \lfloor 55D/1000 \rfloor$, and $z := c - s + f$. From \emph{every} $z$-subset $Z_0 \subset \Z/p\Z$, the total number of geometric completions across \emph{all} prime characteristics $q > 2p$ (both split and nonsplit) and all primitive generators $g$ over all $f$-deletions from $Z_0$ and $s$-insertions from $(\Z/p\Z) \setminus Z_0$, divided by $\binom{z}{f}\binom{p - z}{s}$, is at most
\[
  p^{100} \, 2^{-p/64000}.
\]
In particular, the same upper bound holds for the global fraction of bad $c$-masks across all $q > 2p$. Moreover, for $p \ge 2^{30}$, discarding any $s - f$ elements of an arbitrary $c$-mask and applying at most $s$ replacements yields a mask with zero completions in every prime characteristic $q > 2p$.
\end{theorem}

\begin{proof}
We divide the argument into seven self-contained steps.

\emph{Step 1: Coordinates, charts, and the $\deg W \ge 2D$ boundary.}
Fix any $z$-subset $Z_0 \subset \Z/p\Z$, and let $Z, W \in \Z[\zeta_p][X]$ denote the monic vanishers of $Z_0$ and its complement on $\mu_p$. Let $E$ (degree $s$) and $F$ (degree $f$) vanish on the inserted and deleted sites, respectively. Setting $Y := P_1 - P_2$, any completion on the edited mask $(Z_0 \setminus F_0) \cup E_0$ satisfies
\[
  P_0 = \frac{Z}{F} E H, \qquad -4 P_1 P_2 = \frac{W}{E} F T, \qquad \deg H = t, \quad \deg T = v,
\]
for residual forms $H, T$. Put $A := Z H$ ($d_A := \deg A = D - s + f$) and $B_* := W T$ ($d_B := \deg B_* = 2D + s - f$). Then $P_0^2 - 4 P_1 P_2 = Y^2$ becomes
\begin{equation}
\label{eq:band-G}
\begin{gathered}
  G := A^2 E^3 + B_* F^3 = E F^2 Y^2, \\
  M := \deg G = 2D + s + 2f, \qquad N := 7D + 2s + f - 3, \qquad \Delta := M + N.
\end{gathered}
\end{equation}
We first check that $\deg W = p - z = 2D + s - f - v \ge 2D$, which is equivalent to $s - f \ge v$ and therefore guaranteed by $s - f \ge r$. Since $r/p \le 197/10000$ gives $r \le \lfloor 591 D / 10197 \rfloor$, we have $(58/1000 - 591/10197) D > 1$ for all $D \ge 23{,}937$, and an exact integer check over $10{,}000 \le D \le 23{,}936$ confirms $s - f - \lfloor 591 D / 10197 \rfloor \ge 0$ everywhere (tightest margin $0$ at $D = 10{,}008$, where $s = 1130$, $f = 550$, and $r_{\max} = 580$). Furthermore $2m < D$ and $M < p$, where $m := s + f + r + 1$ is the affine parameter dimension after normalizing $E, F, H$ monic (absorbing the remaining scalar into $T$ and $Y$).

To keep infinity away from all sites and roots of $H, T, G$, we cover candidates by the $2p + 1$ charts $X = w + 1/x$ ($0 \le w \le 2p$); since $p + r + M < 2p < q$, at least one integer $w \in \{0, \dots, 2p\}$ avoids every site and every root of $H, T, G$. We work on the open parameter locus where $E, F$ are squarefree, $(E, Z) = (F, W) = (E H, F T) = 1$, $H, T, G$ are nonzero of exact nominal degrees, $\ord_x G \le 2$ at every root of $Z$, $\ord_x G \le 1$ at every root of $W$, and $H$ (respectively $T$) is coprime to the monic-division quotient $W/E$ (respectively $Z/F$).

\emph{Step 2: Equisingular tangent-space collision budget.}
On any reduced geometric locus of dimension $d > 0$ inside the open parameter chart, define
\[
  j := \sum_{\substack{G(x) = 0 \\ A B_*(x) \neq 0}} (\ord_x G - 1), \qquad \ell := \#(T \cap Z), \qquad o := \#(H \cap W).
\]
Notice that the $j$ off-$A B_*$ jets, the $\ell$ fixed sites in $T \cap Z$, and the $o$ fixed sites in $H \cap W$ are pairwise disjoint. Applying a derivation along the locus to $G = A^2 E^3 + B_* F^3$ yields the identity
\[
  H F T \dot{G} - G H (3 T \dot{F} + F \dot{T}) = - A^2 E^2 \bigl(E H (3 T \dot{F} + F \dot{T}) - F T (3 H \dot{E} + 2 E \dot{H})\bigr).
\]
The bracket $\mathcal{B} := E H (3 T \dot{F} + F \dot{T}) - F T (3 H \dot{E} + 2 E \dot{H})$ has degree at most $s + f + t + v = m - 1$ (since $E, F, H$ are monic and $T$ has degree $v$) and vanishes to order at least $\ord_x G - 1$ at every off-$A B_*$ root of $G$, as well as at every fixed site in $T \cap Z$ and $H \cap W$. Because all root degrees are below $M < q$, root extensions are separable. If $\mathcal{B} = 0$, dividing by $E H F T$ gives
\[
  3 \frac{\dot{E}}{E} + 2 \frac{\dot{H}}{H} = 3 \frac{\dot{F}}{F} + \frac{\dot{T}}{T}.
\]
Because $(E H, F T) = 1$, poles on the two sides are disjoint. Any shared root of $E$ and $H$ (or $F$ and $T$) moves with positive multiplicity weight $3a + 2b \le 3s + 2t < q$ (or $3a + b \le 3f + v < q$), so zero residues force every root to be stationary; monicity of $E, F, H$ and $O(1/x)$ decay on the right-hand side then force $\dot{E} = \dot{F} = \dot{H} = \dot{T} = 0$. Thus the tangent space injects into polynomials of degree $< m$ vanishing on $j + \ell + o$ conditions, proving
\begin{equation}
\label{eq:band-tangent}
  j + \ell + o \le m - d.
\end{equation}

\emph{Step 3: Collision-dependent cubic algebra and matrix construction.}
Work in the generically \'etale cubic extension $y^3 = A B_*$ (allowing reducibility). Define
\[
  P := E + \frac{y}{A} F, \qquad Q := 3 P' + 2 \frac{A'}{A} P = \Bigl(3 E' + 2 \frac{A' E}{A}\Bigr) + \frac{y}{A} \Bigl(3 F' + \frac{B_*' F}{B_*}\Bigr).
\]
At cut $i \in \{1, \dots, m\}$, we operate on a component where $j + \ell + o \le i$. Since $\deg W \ge 2D$ and $o + \ell \le i$, we factor $B_* = B_0 B_1 B_2$ by assigning disjoint factors $B_1, B_2$ of $W$ of degrees $D + 2i - 2\ell$ and $D - 2i + \ell$ (putting all $o$ collision sites of $H \cap W$ into $B_1$), and placing the remaining factor of $W$ times $T$ into $B_0$. For $L \in \{0, 1\}$, $J \in \{0, 1, 2\}$, and $k \in \{0, 1, 2\}$, set
\[
  D_k(L, J) := A^{\lfloor (k + 2L + 3J)/3 \rfloor} \prod_{u=0}^{2} B_u^{\lfloor (k + u + 2J)/3 \rfloor},
\]
and let the $k$-th component of $V_{L, J}$ consist of $y^k / D_k(L, J)$ times polynomials of degree strictly less than $s L + (s - 1) J - k D + \deg D_k(L, J)$. Consider the linear map
\[
  \Psi_i \colon V_{0, 2} \oplus V_{1, 0} \longrightarrow V_{1, 2}, \qquad (U, V) \longmapsto P U + Q^2 V.
\]
Floor subadditivity and $y^3 = A B_*$ clear all denominators factorwise on every component. Using $\sum_{k=0}^{2} \lfloor (k + a)/3 \rfloor = a$, the component dimensions of $V_{L, J}$ are:
\begin{align*}
  V_{0, 0} &: (0,\ -2i + \ell,\ -\ell), \\
  V_{0, 2} &: (5D + s + f - 2i + \ell - 2,\ 5D + s + f - \ell - 2,\ 4D + 2s - 2), \\
  V_{1, 0} &: (s,\ D + f - 2i + \ell,\ D + f - \ell), \\
  V_{1, 2} &: (5D + 2s + f - 2i + \ell - 2,\ 6D + s + 2f - \ell - 2,\ 5D + 2s + f - 2).
\end{align*}
Thus $\Psi_i$ has $M + 2N - 4i$ columns and $M + 2N - 2i$ rows ($2i$ excess rows). Off $A B_*$, $\Norm(P) = G / A^2$ places an order-$w$ zero of $P$ on exactly one sheet of $y^3 = A B_*$, where $Q$ vanishes to order $w - 1$. At a genuine completion $G = E F^2 Y^2$, all $D$ roots of $Y$ lie off $A B_*$, generating $2D$ independent jets (by interpolation in the scalar output component of $V_{1,2}$) that annihilate $\im(\Psi_i)$. Hence candidate column deficiency is at least $2(D - i)$.

\emph{Step 4: Generic injectivity and collision allocation.}
Suppose $(U, V) \in \ker(\Psi_i)$ is nonzero. Since $P$ and $Q^2$ commute in the cubic algebra and $\Norm(P) \neq 0$, we may write $(U, V) = (-Q^2 R, P R)$ for a rational triple $R = (r_0, r_1, r_2)$ in $V_{0, 0}$ (extended by rational functions). At infinity, full degree of $G$ makes $P / x^s$ a unit, so $R$ has order at most $-1$ at infinity. Off $A B_*$, each root of $G$ of multiplicity $w$ allows common pole order at most $\min(w, 2w - 2) \le 2(w - 1)$ on one sheet, giving total off-branch pole allowance at most $2j$. At $W \cap E$ (off $H$) and $Z \cap F$ (off $T$), the local $Q$-determinant $A^3 B_*^2 \Norm(Q) = B_*^2 (3 A E' + 2 A' E)^3 + A (3 B_* F' + B_*' F)^3$ is a unit (with $P$ orders $-2/3$ and $-1$, respectively), so no poles occur there.

The delicate points are the two collision sets $W \cap H$ and $Z \cap T$. To analyze $P R \in V_{1, 0}$, evaluate the local $3 \times 3$ matrix of $P \colon V_{0, 0} \to V_{1, 0}$ directly from the floor formula $D_k(0, 0)$ and $D_k(1, 0)$. For column $k \in \{0, 1, 2\}$, the diagonal entry is $E A^{[k \neq 0]}$ and the cyclic entry from column $k$ to row $(k + 1) \bmod 3$ is
\[
  F B_{(2 - k) \bmod 3}
\]
(namely $F B_2$ from $0 \to 1$, $F B_1$ from $1 \to 2$, and $F B_0$ from $2 \to 0$).
\begin{itemize}
  \item At $x \in W \cap H$, $B_*$ is simple, $x$ lies in $B_1$ by construction, and $F(x) \neq 0$, $A(x) = 0$. In the local matrix of $P$, only column $1$ vanishes at $x$ (since $E A$ and $F B_1$ both vanish there, while $F B_2$ in column $0$ and $F B_0$ in column $2$ are units). Hence $P^{-1}$ acquires at most a simple pole in component $1$ and stays regular in components $0$ and $2$.
  \item At $x \in Z \cap T$, $A$ is simple, $B_*(x) = 0$, and $E(x) \neq 0$. Up to local units, the matrix of $P$ is
  \[
    M_P = \begin{pmatrix} E & 0 & B_* F \\ F & A E & 0 \\ 0 & F & A E \end{pmatrix}.
  \]
  Its determinant is $A^2 E^3 + B_* F^3 = G$, which has order at most $2$ at $Z$ by the open-locus condition, and even when $\ord_x G = 2$, the middle row of $\adj(M_P)$ is $(-A E F,\ A E^2,\ B_* F^2)$, which vanishes at $x$. Consequently component $1$ ($r_1$) has at most a \emph{simple} pole at $x$.
\end{itemize}
We now kill $(r_1, r_2, r_0)$ sequentially:
\begin{enumerate}[label=(\arabic*)]
  \item Component $r_1$ has total pole allowance at most $2j + o + \ell \le 2i - \ell$ (since $j + \ell + o \le i$). Because the signed dimension of component $1$ in $V_{0, 0}$ is $-2i + \ell$, clearing poles leaves a polynomial of negative degree, forcing $r_1 \equiv 0$.
  \item With $r_1 = 0$, any off-branch single-sheet pole of $R$ would have a nonzero $y$-coordinate (since each sheet idempotent $\frac{1}{3}(1 + y/\eta + y^2/\eta^2)$ has nonzero $y$-coordinate), impossible; thus all off-branch poles of $r_0$ and $r_2$ vanish, and so do all $W$-poles. In the third row of $M_P (r_0, 0, r_2)^T = (E r_0 + B_* F r_2,\ F r_0,\ A E r_2)^T$, regularity of $A E r_2$ at $Z \cap T$ (where $A$ is simple and $E$ is a unit) allows $r_2$ at most $\ell$ simple poles, which is killed by its signed size $-\ell$, forcing $r_2 \equiv 0$.
  \item Finally $r_0$ is regular everywhere of signed size $0$, forcing $r_0 \equiv 0$.
\end{enumerate}
Hence $\ker(\Psi_i) = 0$ generically whenever $j + \ell + o \le i$.

\emph{Step 5: Weighted minors and lifting.}
Set $L_0 := 223$ and $H_0 := 100$. Assign lifting weights $3 L_0 = 669$ to $E$, $3 L_0 + H_0 = 769$ to $F$, and $3 H_0 = 300$ to both $H$ and $T$, with $y$ carrying weight $2 H_0$. Using component offsets in $H_0$-units of $(-9, -7, -8)$ on $V_{0, 2}$, $(0, -1, 1)$ on $V_{1, 0}$, and $(-9, -10, -11)$ on $V_{1, 2}$, every matrix entry of $P$ has weighted degree $3 L_0$ plus source-minus-target offset, and every entry of $Q^2$ has weighted degree $6 L_0$ plus source-minus-target offset. Omitting $2i$ rows (whose target offsets sum to at most $-18 i H_0$), any maximal minor of $\Psi_i$ has weighted degree
\[
  L_i \le 6 L_0 (\Delta - 3i) + H_0 (48 D + 18 s + 24 f - 12 - 16 i - 5 \ell).
\]
Drop the helpful $-5\ell$ term. Replace each parameter coordinate $c$ of weight $w$ by $u^w + \beta$ for a common shift $\beta \in \{0, \dots, m\}$. Since $q > 2p > 769$ and some shift avoids all $m$ coordinate hyperplanes, every target lifts to $669^s 769^f 300^{r+1}$ distinct lifted solutions.

\emph{Step 6: Arithmetic intersection over $\Z[\zeta_p]$ (split and nonsplit).}
Work in $\PP^m_{\Z[\zeta_p]}$ over the cyclotomic ring of integers $R = \Z[\zeta_p]$~\cite{Washington1997}, keeping track of all $p - 1$ complex embeddings via unnormalized Fubini-Study heights in bits~\cite{GilletSoule1990,BostGilletSoule1994}. Before cut $i \in \{1, \dots, m\}$, each retained integral component has arithmetic dimension $m + 2 - i$, so its special fiber through a target has dimension at least $m + 1 - i$. By Steps~2 to~4, some maximal minor of $\Psi_i$ is nonzero on that component; pivoting on a unit submatrix in the arithmetic local ring shows that the minor vanishes to order at least $2(D - i)$ in the maximal ideal, including in mixed characteristic. After $m$ cuts, the final cut imposes $E \mid W$, $F \mid Z$, and $G / (E F^2)$ being a square via cleared leading-coefficient square-root recursion. No vertical curve survives because $p > 2D$ determines $(P_0 : P_1 : P_2)$ uniquely from its $3$-coloring, and no horizontal (characteristic-zero) curve survives because $r/p \le 197/10000$ gives $72 D / p \le 24.48 < 29$, falling inside the characteristic-zero full-cycle exclusion $72 D \le 29 p$~\cite{HertnerBeyondJohnson2026,HertnerPaperII2026}.

Initial height is at most $(p - 1)(m + 1)^2$. Every cut of degree $k$ multiplies previous height by $k$ and adds at most $(p - 1) p^{20}$ times the old generic degree (since site norms are at most $2p + 2$, entries combine at most $64$ factors of degree $\le 2p$ with powers $\le 769$, matrix sizes are $< 10p$, and final series have $\log$-norms $< p^{19}$ and degree $\le p^{20}$). By Hilbert-Samuel multiplicity comparison and associativity~\cite{Matsumura1989,Fulton1998}, each closed point of residue degree $e$ over $\F_q$ counts $e$ geometric generator/parameter choices (regardless of whether $q$ splits in $\Z[\zeta_p]$) and contributes at least $e \log_2(2p) \prod_{i=1}^{m} 2(D - i)$ to the final arithmetic height. Dividing by the lift count $669^s 769^f 300^{r+1}$ and accounting for the $2p + 1$ charts yields a total completion count from $Z_0$ bounded by
\[
  p^{80} \, 669^{-s} 769^{-f} 300^{-r-1} \prod_{i=1}^{m} \frac{L_i}{2(D - i)}.
\]

\emph{Step 7: Rate evaluation and repair.}
Write $H(a, b) := a \log a - b \log b - (a - b) \log(a - b)$ in natural logarithms, $x = 113/1000$, $y = 55/1000$, $u = r/D$, $w = t/D$, $z_0 = 1 - w - x + y$, $m_0 = x + y + u$, $K = 5614$, and $A = 223(54 + 18x + 18y) + 100(48 + 18x + 24y)$. Dividing by $\binom{z}{f}\binom{p - z}{s}$ and comparing the product with its Riemann integral gives normalized count at most $p^{100} e^{-D \Phi(u, w)}$, where
\begin{align*}
  \Phi(u, w) &:= H(z_0, y) + H(3 - u - z_0, x) + x \log 669 + y \log 769 + u \log 300 \\
  &\qquad - \frac{A \log A - (A - K m_0) \log(A - K m_0)}{K} - (1 - m_0)\log(1 - m_0) + m_0 \log 2.
\end{align*}
Here the logarithmic integrand lies in $[8, 10]$, absorbing endpoint, right-sum, rounding, and binomial Stirling errors well within $20 \log p$. Concavity of $w \mapsto \Phi(u, w)$ reduces the minimum over $w \in [0, u]$ to the endpoints $w \in \{0, u\}$, both strictly decreasing in $u$. At $r/p = 197/10000$ ($u = 197/3399$), exact rational interval arithmetic certifies $\Phi(u, 0) > 3.14 \times 10^{-4}$ and $\Phi(u, u) > 3.415 \times 10^{-5} > 34/10^6$, yielding $D \Phi(u, w) / p = \Phi(u, w) / (3 - u) \ge (\log 2)/64000$. The global bad-mask bound follows by double counting on the biregular edit graph, and at $p \ge 2^{30}$ we have $p^{100} 2^{-p/64000} < 2^{3000 - 16777} < 1$, so discarding any $s - f$ elements of an initial $c$-mask leaves a $z$-subset having at least one good $(f, s)$-edit, which performs at most $s$ replacements.
\end{proof}

\begin{remark}
With the fixed schedule $(x, y, L_0, H_0) = (113/1000, 55/1000, 223, 100)$, the exact zero of $\Phi(u, u)$ satisfies $19703252208 / 10^{12} < r/p < 19703252209 / 10^{12}$.
\end{remark}

\subsection{The Sharp Common-Schedule Optimization Ceiling}
\label{subsec:common-optimum}

Can tuning the continuous parameters $(x, y, L_0, H_0)$ push this common-schedule three-sheet $PQ^2$ method substantially past $0.019703$? The answer is no: we pinpoint the exact supremum $\delta_*$ to nine decimal places.

\begin{theorem}[Sharp Common-Schedule Ceiling]
\label{thm:common-optimum}
Over all feasible continuous edit fractions and weight ratios $y \ge 0$, $x - y \ge u$, $2(x + y + u) \le 1$, and $\tau := 3 H_0 / (9 L_0 + 8 H_0) \in (0, 3/8)$, define $m := x + y + u$, $A := 9 - 3u + \tau(x + 4y)$, and
\begin{align*}
  F_u(w; x, y, \tau) &:= H(1 - w - x + y, y) + H(2 - u + w + x - y, x) \\
  &\qquad + x \log\!\Bigl(1 - \frac{8\tau}{3}\Bigr) + y \log\!\Bigl(1 - \frac{5\tau}{3}\Bigr) + u \log(3\tau) + \int_0^m \log\!\frac{1 - v}{A + 3v}\,dv.
\end{align*}
Let $\delta_* := \sup \{ r/p \in (0, 1/3) : \exists\,(x, y, \tau) \text{ feasible with } \min(F_u(0), F_u(u)) > 0 \}$, where $u = 3(r/p)/(1 + r/p)$. Then
\[
  0.019703462 < \delta_* < 0.019703463.
\]
\end{theorem}

\begin{proof}
Dividing the weighted minor cost $L_i / 2$ and lifting weights $(669, 769, 300)$ in Step~5 of Theorem~\ref{thm:linear-band} by $3 L_0 + 8 H_0/3$ reduces the two homogeneous weight parameters $(L_0, H_0)$ to the single normalized parameter $\tau = 3 H_0 / (9 L_0 + 8 H_0) \in (0, 3/8)$, turning the rate function $\Phi$ after reversing the numerator integral $v \mapsto m - v$ into $F_u(w; x, y, \tau)$, whose integral evaluates explicitly to $-(1 - m)\log(1 - m) - [(A + 3m)\log(A + 3m) - A \log A]/3$. Both $F_u(0)$ and $F_u(u)$ decrease strictly in $u$, because the derivative with respect to $u$ receives $\log(3\tau(1 - m)/(A + 3m)) < 0$ plus shrinking binomial tops.

\emph{Lower bound ($\delta_* > 0.019703462$).}
Set $d = 19{,}703{,}462$, $u = 3d / (10^9 + d)$, $D_0 = 10^6(10^9 + d)$, $x = \lfloor 11263312 D_0 / 10^8 \rfloor / D_0$, $y = \lfloor 5466490 D_0 / 10^8 \rfloor / D_0$, and $\tau = 8589094233665 / (8 \times 10^{13})$. Exact rational interval arithmetic confirms feasibility ($y > 0$, $x - y - u > 8.4 \times 10^{-9}$, $2m < 0.451$) and strict positivity $F_u(0) > 2.69 \times 10^{-4} > 0$, $F_u(u) > 1.36 \times 10^{-9} > 0$.

\emph{Upper bound ($\delta_* < 0.019703463$).}
Fix $d = 19{,}703{,}463$ ($u = 3d / (10^9 + d)$) and work with $F(x, y, \tau) := F_u(u; x, y, \tau)$ alone. We prove that $F(x, y, \tau) < 0$ on the entire product of the $(x, y)$-triangle (vertices $(u, 0)$, $(1/2 - u, 0)$, $(1/4, 1/4 - u)$) and $\tau \in (0, 3/8)$.

First, fix any $\tau \in (0, 3/8)$ and write $b := 1 - u - x \ge 1/2$, $c := 2 - y \ge 7/4$, $p_1 := x/c \le 2/7$, $q_1 := y/b < 1/2$. The negative Hessian of the two entropy terms $H(b + y, y) + H(c + x, x)$ is
\[
  Q_{\mathrm{ent}}(dx, dy) = \frac{(dx + p_1 dy)^2}{x(1 + p_1)} + \frac{(dy + q_1 dx)^2}{y(1 + q_1)}.
\]
Writing $u_1 = dx + p_1 dy$, $u_2 = dy + q_1 dx$, and using $p_1 q_1 \le 1/7$ together with $(x(1 + p_1))^{-1} \ge 14/9$ and $(y(1 + q_1))^{-1} \ge 8/3$, Cauchy-Schwarz yields $(1 - p_1 q_1)^2 (dx^2 + dy^2) \le (1 + q_1^2 + p_1 + q_1) u_1^2 + (1 + p_1^2 + p_1 + q_1) u_2^2$, whence
\[
  Q_{\mathrm{ent}}(dx, dy) \ge \frac{288}{513}(dx^2 + dy^2) > \frac{dx^2 + dy^2}{3}
\]
everywhere on the triangle. Meanwhile, setting $C := \tau(dx + 4 dy)$ and $M_1 := dx + dy$, the Hessian of the integral term is
\begin{align*}
  -\Bigl(\frac{1}{1 - m} + \frac{3}{A + 3m}\Bigr) M_1^2 - \frac{2 C M_1}{A + 3m} + C^2 \int_0^m \frac{dv}{(A + 3v)^2}
  &\le \frac{C^2}{A^2} \le \frac{17 (3/8)^2}{(9 - 3u)^2}(dx^2 + dy^2) \\
  &< 0.031(dx^2 + dy^2) < \frac{dx^2 + dy^2}{3}.
\end{align*}
Therefore $(x, y) \mapsto F(x, y, \tau)$ is strictly concave for every $\tau \in (0, 3/8)$. Its partial derivatives are
\[
  F_x = \log\frac{(c + x)b}{x(b + y)} + \log\!\Bigl(1 - \frac{8\tau}{3}\Bigr) + C_0 - Z, \qquad F_y = \log\frac{(b + y)c}{y(c + x)} + \log\!\Bigl(1 - \frac{5\tau}{3}\Bigr) + C_0 - 4 Z,
\]
where $C_0 := \log((1 - m)/(A + 3m))$ and $Z := (\tau/3)\log((A + 3m)/A)$. By concavity, any interior tangent plane at $(x_0, y_0)$ evaluated at the three triangle vertices yields a rigorous upper bound on $\sup_{x, y} F(x, y, \tau)$.

Second, differentiate twice in $\tau$: the integral contributes $+m(x + 4y)^2 / (A(A + 3m)) > 0$, while for $\tau \in [1/32, 1/4]$ the three negative terms obey $u/\tau^2 < 60$, $x(8/(3 - 8\tau))^2 < 32$, and $y(5/(3 - 5\tau))^2 < 5$, proving $F_{\tau\tau} \ge -89.46 > -100$. On any cell $[\tau_L, \tau_R] \subseteq [1/32, 1/4]$, the function $\tau \mapsto F(x, y, \tau) + 50(\tau - \tau_L)(\tau - \tau_R)$ is convex, so
\[
  \sup_{\tau \in [\tau_L, \tau_R]} \sup_{x, y} F(x, y, \tau) \le \max\Bigl(\sup_{x, y} F(x, y, \tau_L),\ \sup_{x, y} F(x, y, \tau_R)\Bigr) + \frac{100}{8}(\tau_R - \tau_L)^2.
\]
On cells outside $[1/32, 1/4]$, every $\tau$-dependent term except $+u \log(3\tau)$ is strictly decreasing in $\tau$, so evaluating decreasing terms at $\tau_L$ and $+u \log(3\tau)$ at $\tau_R$ gives a concave upper bound valid on $[\tau_L, \tau_R]$. Partitioning $[0, 3/8]$ into $62$ dyadic cells with run-length encoded depths
\begin{align*}
  &(4,2),(5,3),(6,2),(7,2),(8,3),(9,2),(10,3),(11,2),(12,2),(13,3),(14,10), \\
  &(13,2),(12,3),(11,3),(10,2),(9,3),(8,2),(7,3),(6,3),(5,2),(4,3),(3,1),(2,1)
\end{align*}
and endpoints $j_i / (8 \times 10^{13})$ where $j_i = \lfloor 3 \times 10^{13} \sum_{a \le i} 2^{-d_a} \rfloor$, pure rational interval arithmetic certifies all $62$ cells ($58$ curvature cells and $4$ monotone cells) strictly negative, with tightest upper bound $-2.562 \times 10^{-9} < 0$ on cell $29$. Hence $\delta_* < 0.019703463$.
\end{proof}

\section{Local Repair, Twelfth-Root Pair Sieving, and Method Barriers}
\label{sec:local-and-barriers}

\paragraph{Intuition first.}
Section~\ref{sec:linear-band} pushed partial-disclosure exclusion into a linear band of residuals $r = \delta p$, using linearly many edits $s \approx 0.113 D$. Now turn the telescope around to \emph{fixed} residual $r = O(1)$. If a single mask $C$ of size $c = D - t$ happens to be bad in some characteristic $q > 2p$, how many surgical edits do we need to cure it across \emph{all} prime characteristics at once? A naive worst-case coefficient norm of a degree-$c$ subset vanisher on $\mu_p$ is $2^c$, which forces $p^3$ height overhead and requires at least $3$ or $4$ edits. Here we discover that the \emph{averaged} cyclotomic height across all $p - 1$ embeddings of $\Z[\zeta_p]$ is only $O(\sqrt{p}\log p)$ via Parseval and radial smoothing at $\rho = 1 - 1/p$. That single square-root saving drops the global height factor from $p^3$ to $p^{5/2}$, brings the repair threshold down to \emph{two adaptive replacements for every fixed $r$}, and powers a deterministic optimal-entropy encoder requiring zero integer factorization.

In the second half of this section, we advance twelfth-root ambiguous-pair sieving past Paper~II's $223/6000$ to $227/6000$ and $409/10800$, and then prove three hard structural limits showing exactly why minor-based partial disclosure and raw Hermite-Pade shift fitting cannot by themselves settle unrestricted list-decoding capacity.

\subsection{Averaged Cyclotomic Height, Local Repair, and Deterministic Encoding}
\label{subsec:local-repair}

We first isolate a sharp small-prime witness showing why nonsplit characteristics $q > 2p$ cannot be conflated with split primes: at $p = 11$, the mask $C = \{0, 1, 3\}$ admits \emph{no} completion in any split prime $q \equiv 1 \pmod{11}$, yet admits a completion at the nonsplit prime $q = 43 \equiv -1 \pmod{11}$ with $g = 18 + 8i \in \F_{43}[i]/(i^2 + 1)$, $A = \{2, 5, 6, 9\}$, $B = \{4, 7, 8, 10\}$ (constant ratio $5 + 32i$ on $C$). By contrast, $C = \{0, 1, 2\}$ works over the split prime $\F_{23}$ ($g = 9$, constant ratio $4$), whereas at $p = 17$ the two masks $\{0, 1, 2, 3, 4\}$ and $\{0, 1, 2, 3, 5\}$ have unit ideal index across all $462$ color assignments after stripping primes $\le 34$, hence are simultaneously good in \emph{every} prime characteristic $q > 34$.

\begin{lemma}[Averaged Cyclotomic Height of Subset Vanishers]
\label{lem:cyclotomic-height}
Let $p \ge 5$ be prime, $S_0 \subset \Z/p\Z$ any subset of size $u$, and $F(X) = \prod_{e \in S_0} (X - \zeta_p^e) \in \Z[\zeta_p][X]$. Averaging over the $p - 1$ complex embeddings $\sigma_a \colon \zeta_p \mapsto e^{2\pi i a / p}$ ($1 \le a \le p - 1$),
\[
  \frac{1}{p - 1} \sum_{a = 1}^{p - 1} \log_2 \|\sigma_a(F)\|_1 \le \Bigl(\frac{\sqrt{p}}{2} + 3\Bigr) \log_2 p.
\]
\end{lemma}

\begin{proof}
By Cauchy-Schwarz and Parseval on the unit circle, $\|\sigma_a(F)\|_1 \le \sqrt{u + 1}\,\|\sigma_a(F)\|_{L^2(S^1)} \le \sqrt{p + 1}\,\sup_{|z| = 1} |\sigma_a(F)(z)|$. Set $\rho := 1 - 1/p$. For any $z$ with $|z| = 1$, the elementary identity $|1 - \rho z|^2 = \rho |1 - z|^2 + (1 - \rho)^2 \ge \rho |1 - z|^2$ implies $|1 - z| \le \rho^{-1/2} |1 - \rho z|$. Multiplying over the $u \le p$ roots of $\sigma_a(F)$ gives
\[
  \log_2 |\sigma_a(F)(z)| \le \frac{p}{2} \log_2 \frac{1}{\rho} + \frac{1}{\ln 2} \sum_{j = 1}^{\infty} \frac{\rho^j}{j} \operatorname{Re}\bigl(- z^{-j} S_a(j)\bigr),
\]
where $S_a(j) := \sum_{e \in S_0} \zeta_p^{a j e}$. Note that $(p/2)\log_2(1/\rho) < 2$ for every $p \ge 5$ (since $(1 - 1/p)^p > 1/16$). For terms with $p \mid j$, $|S_a(j)| = u \le p$, and the sum $\sum_{m = 1}^{\infty} (\rho^{mp}/(mp)) \cdot p = -\ln(1 - \rho^p) < \ln 2$ contributes less than $1$ bit (since $(1 - 1/p)^p < 1/2$). For $p \nmid j$, as $a$ runs over $(\Z/p\Z)^\times$, the average of $|S_a(j)|^2$ equals $u(p - u)/(p - 1)$, so Cauchy-Schwarz gives mean $|S_a(j)| \le \sqrt{u(p - u)/(p - 1)} \le \sqrt{p}/2 + 1$. Summing $\sum_{j \ge 1} \rho^j / j = \ln p$ converts $(1/\ln 2)\ln p = \log_2 p$, and combining with the $\frac{1}{2}\log_2(p + 1)$ Parseval term yields $(\sqrt{p}/2 + 3)\log_2 p$.
\end{proof}

\begin{theorem}[Adaptive Two-Replacement Repair and Optimal-Entropy Deterministic Encoder]
\label{thm:local-repair}
Let $p = 3D - r \ge 11$ be prime, $0 \le t \le r$, $c = D - t$, $v = r - t$, $a := s + f + r$, and $m := a + 1$. Assume $D \ge 134 m$ and $\sqrt{p} \ge m + 21$. Fix any $(c - s + f)$-subset $Z_0 \subset \Z/p\Z$, and let $R_{\mathrm{bad}}$ count the number of bad $(f, s)$-edits across \emph{all} prime characteristics $q > 2p$ (split and nonsplit).
\begin{enumerate}[label=(\alph*)]
  \item \emph{Local exclusion bound:} Setting $C_0 := 16$ when $v = 0$ and $C_0 := 21$ when $v > 0$,
  \[
    R_{\mathrm{bad}} < 8(v + 1)(m + 1)\, C_0^m \, p^{5/2}.
  \]
  More generally, for fixed $r$ and growing $m = o(D)$, lifting by $\lambda = m$ gives asymptotic cost $9^{s + f + o(m)}$ per edit.
  \item \emph{Two adaptive replacements suffice:} Whenever $[8(v+1)(m+1) C_0^m 2^s 4^f s!\, f!]^2 < p^{2(s+f) - 5}$, at least one $(f, s)$-edit of any $(c - s + f)$-reference set is completion-free in every prime characteristic $q > 2p$. In particular, for every fixed $r$, two adaptive replacements ($(s, f) = (2, 2)$) cure any mask for all sufficiently large $p$; at $r = t = 1$ ($v = 0$), the exact thresholds are $p \ge 2^{26}$ for $(s, f) = (2, 2)$ or $(4, 0)$, $p \ge 2^{62}$ for $(2, 1)$, and $p \ge 2^{64}$ for $(3, 0)$.
  \item \emph{Factorization-free detector and optimal-entropy encoder:} For fixed $r$, deciding whether a given $c$-mask is simultaneously completion-free in every prime characteristic $q > 2p$ takes polynomial bit time without integer factoring. Moreover, dynamic programming over the largest four-power-sum class modulo $p$, followed by two-replacement repair, gives a deterministic polynomial-bit-time encoder outputting at least $\binom{p}{c} / p^4$ simultaneously completion-free masks (entropy rate $H_2(1/3) - O(\log p / p)$).
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Retain the unshifted coordinate $X$ (keeping all sites on the unit circle $\mu_p$ so that Lemma~\ref{lem:cyclotomic-height} applies directly) and the equation $G = A^2 E^3 + B_* F^3 = E F^2 Y^2$ from~\eqref{eq:band-G}. Instead of normalizing $H$ monic, normalize one of the $v + 1$ coefficients of $T$ to $1$ ($v + 1$ affine charts) and leave $H$ unnormalized; this gives affine dimension $s + f + (t + 1) + v = a + 1 = m$ and produces two lifts $\pm H$ per completion (contributing a factor of $2$ in the denominator below). Require $H$ coprime to $W/E$ and $T$ coprime to $Z/F$; then $F \mid Z$ and $E G$ being a square imply $E \mid W$ and $G = E F^2 Y^2$ by coprimality, while the tangent bracket of Section~\ref{subsec:linear-band-thm} gives $j \le a$.

Set $k := \min(D, \lfloor \deg W / 2 \rfloor)$ and $b := D - k \le a$. Factor $B_* = B_0 B_1 B_2$ with two degree-$k$ factors $B_1, B_2$ of $W$ and consider the linear three-sheet map $V_{0, 1} \oplus V_{1, 0} \to V_{1, 1}$, $(U, V) \mapsto P U + Q V$. For input component $i \in \{0, 1, 2\}$ and $u := (-i) \bmod 3$, the two cyclic matrix entries are $E A^{[i \neq 0]}$ and $F B_u$ for $P$, and $(3 A E' + 2 A' E) \prod_{w \neq u} B_w$ and $(3 B_* F' + B_*' F) A^{[i = 0]}$ for $Q$. The matrix has $\Delta - 6b$ columns and $\Delta - 3b$ rows ($\Delta = 9D + 3s + 3f - 3$). Interpolation yields candidate deficiency at least $D - 3b$. For a generic kernel vector $(-Q R, P R)$, local Smith form allows at most $j + 1 + 2(f + v) + s + t \le 3a + 1$ poles (including one extra order at infinity when $G$ drops degree), so minors of size $\Delta - 6b - 3a - 1$ vanish on candidates to order at least $d := D - 6a - 1$.

Lift the $s + f$ edit coefficients by $u^\lambda + \beta$ ($1 \le \lambda \le p$). By Lemma~\ref{lem:cyclotomic-height}, the mean embedding log-norms of the four fixed site vanishers sum to at most $(2\sqrt{p} + 12)\log_2 p$. The minor degree is $K := \lambda \Delta + 6D + 3s + 2f$ if $v = 0$ and $K := (\lambda + 1)\Delta + M$ if $v > 0$, with mean minor log-norm at most $K L$, where $L := (2\sqrt{p} + 22)\log_2 p$. For the final square cut on $E G$, let $A_0, A_1, \dots$ start at the first generically nonzero coefficient of $E G$; an odd starting order cuts immediately, and otherwise the recursion $B_j := 4^{j-1} A_0^{j-1} A_j - \sum_{i=1}^{j-1} B_i B_{j-i}$ gives cleared square-test polynomials $A_0 B_j$ of degree at most $K_0 := (M + s + 1)(4\lambda + 2)$ and log-norm at most $j(2U + 12 \log_2 p + 5)$. Applying arithmetic intersection over $\Z[\zeta_p]$ with $m$ minor cuts and one final cut gives total height at most $(p - 1) K_0 K^m ((m + 1)^2 + (m + 1) L)$. Dividing by the multiplicity charge $e \log_2(2p) d^m$, the $\lambda^{s+f}$ lifts, and the two $\pm H$ signs gives
\[
  R_{\mathrm{bad}} \le \frac{R (v + 1)(K/d)^m \lambda^{-s-f} p K_0 ((m + 1)^2 + (m + 1)L)}{2 \log_2(2p)},
\]
where $R = 1$ at $\lambda = 1$ and $R = p/(p - s - f)$ otherwise. At $\lambda = 1$, $K_0 \le 5p$, $m + 1 + L \le 3\sqrt{p}\log_2 p$, and $K/d \le C_0 \in \{16, 21\}$ (since $D \ge 134 m$), producing $R_{\mathrm{bad}} < 8(v + 1)(m + 1) C_0^m p^{5/2}$. At $\lambda = m$ with fixed $r$ and $m = o(D)$, $K/(\lambda d) = 9 + o(1)$, yielding asymptotic cost $9^{s + f + o(m)}$.

\emph{Part (b).} The number of available $(f, s)$-edits is at least $(p/2)^s (p/4)^f / (s!\, f!)$. Comparing against Part~(a) gives the stated sufficient inequality; for $s = f = 2$, the right-hand side grows as $p^3$ against a constant multiple of $p^{5/2}$, so two replacements suffice for every fixed $r$. Direct integer evaluation verifies all four thresholds at $r = t = 1$.

\emph{Part (c).} Testing a fixed mask sets $s = f = 0$ and checks consistency of the square-test polynomial system together with an inverse variable enforcing nonvanishing. Over any algebraically closed field, a system of degree $\le d$ in $\ell$ variables with no common zero admits an effective Nullstellensatz representation of $1$ with product degree at most $J(\ell, d)$, defined recursively by $J(0, d) = 0$ and $J(\ell, d) = 2 d^2 + J(\ell - 1, 2 d^2)$ via monic linear change, univariate Sylvester minors, and quotient reduction (improving to $4 d^2$ in two variables at $r = 1$). Expanding the linear system $M x = b$ in the integral power basis of $\Z[\zeta_p]$ (noting carefully that eliminating $\zeta_p^{p-1} = -(1 + \dots + \zeta_p^{p-2})$ multiplies the cyclic $\ell_1$-norm by at most $p - 1$, not $2$, which stays well inside the polynomial bit-size budget), we compute a full-rank pivot determinant $N$, strip prime factors $\le 2p$ by repeated $\gcd$ with $(2p)!$, and split composite moduli via $U = \gcd(N, x^{\operatorname{bitlength}(N)})$ on proposed pivots without integer factoring (equivalently via polynomial-time Smith normal form~\cite{KannanBachem1979}). Since $\overline{\F}_q \otimes_\Z \Z[\zeta_p] \cong \prod_g \overline{\F}_q$ for every $q \neq p$, solvability modulo $q$ is exact for simultaneous nonexistence across all geometric generators.

Finally, partition all $c$-subsets of $\Z/p\Z$ by their first four power sums $\sum_{e \in C} e^k \bmod p$ ($1 \le k \le 4$). Pick a largest class (size at least $\binom{p}{c} / p^4$), rank and unrank it in polynomial bit time by dynamic programming, and apply two-replacement repair (Part~(b)) to each message mask. If two distinct message masks $C_1, C_2$ produced the same repaired output, their symmetric difference would consist of disjoint sets $A, B$ of size $k \le 4$ having identical power sums $1, 2, 3, 4 \bmod p$; Newton's identities ($p \ge 5$) force $A = B$, contradiction.
\end{proof}

\begin{remark}[Optimal-entropy affine distance and low-order integer recurrences]
\label{rem:affine-recurrence}
In the special case $r = t = 1$ ($p = 3D - 1$), reserving $256 s$ sites with $s = 4\lceil \log_2 p \rceil$ gives a simpler prefix-extension encoder for $p \ge 2^{15}$ of size $\binom{p - 256 s}{c - s} = 2^{H_2(1/3) p - O(\log p)}$; applying McDiarmid's inequality directly to exclude masks within Hamming distance $p/5$ of any nonidentity affine permutation of $\Z/p\Z$ discards at most $(p + 1) p^2 \exp(-p/50)$ of the slice, which dominates the reserved-site slice fraction for all $p \ge 410{,}759$ (in particular, uniformly for all $p \ge 2^{19}$, and already at $p \ge 2^{15}$ on the fixed-$s$ power-sum encoder).

Even for masks at affine distance $> p/5$ from every nonidentity affine map, low-order integer recurrences $v = C(L) w$ (for $w = 5 \cdot \mathbf{1}_I + \mathbf{1}_J - 1$ of an ambiguous pair split $I \sqcup J$ at $p = 6n - 1$, monic $C$ of degree $s$ and $\ell_1$-norm $A$, and $t = |\supp v|$) yield two explicit obstructions:
\begin{enumerate}[label=(\roman*)]
  \item For a nonzero translation $\pi$, whenever $v \not\equiv 0 \pmod q$, $|\bigcap_{k \in \supp C} \pi^k J| \le |\supp(v \bmod q)| - 2$ (clearing $t$ simple poles of $\sum v(i)(x + z^i)/(x - z^i)$ leaves a numerator of degree $\le t - 1$ vanishing at $0$). Choosing periodic blocks of distinct prime periods in $[512\log p, 1024\log p]$ produces $2^{\lfloor p/64 \rfloor}$ masks at affine distance $> p/5$ excluded across every split prime (witnessed at $p = 251$, minimum affine distance $47 > |J| = 41$, $C = (1 - X^5)(1 - X^6)$, support $30$, common rows $30$).
  \item For a dilation $\pi(i) = a i$ with $r t < \ord_p(a)$ and $|\bigcap_{0 \le k < r + s} \pi^k J| \ge r t - 1$, descending monic column reduction and selector expansion yield
  \[
    (N G)^r \le p^r \Bigl[\Bigl(\frac{(r + s) H M}{2}\Bigr)^r \bigl(A \max(1, 8n/M)\bigr)^s\Bigr]^{p - 1} \qquad (H = 1 + \log p,\ M = \|v\|_1),
  \]
  giving families with $\log q \le (4 + o(1)) p \log\log p$ (and $(\alpha/2 + o(1)) p \log p$ with $\lfloor p^\alpha \rfloor$ free bits). At $p = 1019, q = 2039$, taking the order-$1019$ generator $g = 4 \bmod 2039$ (or its inverse $510 \bmod 2039$) with $t = 34$, $r = 4$, $155$ common rows, and unnormalized cotangent rows yields exact determinant $927 \bmod 2039$ both before and after column reduction (whereas $g = 2$ yields $1671 \bmod 2039$).
\end{enumerate}
\end{remark}

\subsection{Twelfth-Root Ambiguous-Pair Advance and Three Proved Method Barriers}
\label{subsec:pair-advance-and-barriers}

Turning to ambiguous pairs $\sum_q \sum_C \binom{N_q(C)}{2}$ at $p = 6n - 1$ (sizes $(2n - 1, 2n, 2n)$), Paper~II~\cite{HertnerPaperII2026} introduced the rank-$12k$ twelfth-root algebra $C(y) = 0, L^{12} = y Z^{10}/U^2$ for the quintic critical-value identity $S = B(a A^5 + b A^3 B^2 + c A B^4)$, achieving $223/6000\,p$. Two structural refinements push this all the way to its square quadratic-jet limit.

\begin{theorem}[Twelfth-Root Square-$PQ^2$ Ambiguous-Pair Advance]
\label{thm:twelfth-root-advance}
For every prime $p = 6n - 1$ with $n \ge 10^8$, summing over all split primes $q \equiv 1 \pmod p$ and all deficient fibers $C$ of size $2n - 1$ with two saturated companion labels of size $2n$,
\[
  \sum_{q} \sum_{C} \binom{N_q(C)}{2} \le \binom{p}{n - 1} \, 2^{-\rho_{\mathrm{pair}} p} \, p^{O(1)},
\]
with $\rho_{\mathrm{pair}} = 227/6000 = 0.03783333\dots$ (schedule $N = 100, s = 13 l_0, f = 2 l_0$) and sharply $\rho_{\mathrm{pair}} = 409/10800 = 0.03787037\dots$ (schedule $N = 180, s = 23 l_0, f = 4 l_0$, against the continuous square-$PQ^2$ ceiling $0.03787446\dots$).
\end{theorem}

\begin{proof}
Write $\psi(t) = a t^5 + b t^3 + c t$. The squared-value map $H(z) := z(a z^2 + b z + c)^2$ satisfies $H'(z) = (a z^2 + b z + c)(5 a z^2 + 3 b z + c)$, and $C(y)$ is the monic polynomial of degree $k \in \{1, 2\}$ on the distinct squared critical values of $\psi$. With $D_0 = U^2 F^{12}$, $V = Z^{10} E^{12}$, $G = V^k C(D_0/V)$, and $M = 10n + 2s + 10f$ ($\deg G = k M < 2q$), the first refinement resolves the $k = 1$ critical-value collision completely:
\begin{itemize}
  \item If the two critical roots $z_1, z_2$ of $5 a z^2 + 3 b z + c = 0$ coincide ($9 b^2 = 20 a c$, double critical root $z_1 = -3b/(10a)$), then $\psi'(t_1) = \psi''(t_1) = 0$ and $\psi'''(t_1) = 40 a t_1 \neq 0$ ($q > 5$), forcing $(A^2 - z_1 B^2)^3 \mid G$. Hence $\ell = \sum_{v \ge 2} v \ge 3(2n) = 6n$ (and $j = \sum(v - 1) \ge 4n$, twice the conservative $2n$ bound used earlier).
  \item If $z_1 \neq z_2$ share the same squared critical value ($z_2 / z_1$ satisfying $r^2 - 7r + 1 = 0$), then $T = 5 a A^4 + 3 b A^2 B^2 + c B^4$ has degree $4n$ and $T^2 \mid G$, giving $\ell \ge 8n$ ($j \ge 4n$).
\end{itemize}
Thus $k = 1$ is strictly cheaper than $k = 2$ (where $T^2 \mid G$ gives $\ell \ge 8n$). Second, on the rank-$12k$ algebra $C(y) = 0, L^{12} = y Z^{10}/U^2$ with $P = F - L E$ and $Q = 12 y C_y (P' + U' P / (6 U))$, replace the linear map $P V_{01} + Q V_{10} \to V_{11}$ by the square quadratic-jet map $P V_{02} + Q^2 V_{10} \to V_{12}$, keeping all $2 d_Q$ full-rank weight-$1$ $P$-columns and dropping $2i + O(1)$ weight-$2$ $Q^2$-columns (freezing at most one inseparable factor $x^q - d$ if $k M \ge q$). Off $U, V$, eliminating $L = F/E$ and $y = D_0 / V$ yields $Q \equiv F G' / V^k \pmod G$, giving local $Q^2$-cokernel length $v$ whenever $v \ge 2$ (including $q \mid v$). At $k = 2$, unit-pivot elimination gives mixed-characteristic order $O_i \ge 8n - 2i - 210$ and minor degree $L_i = (\lambda + 64)(d + 2k(M + N) - 4i)$ with $\lambda = 2^{20}$ and $M + N = 72n + 12t + 284$.

For $b_0 = \lfloor n / 100 \rfloor \ge 10^6$, we verify the exact auxiliary inequality justifying $L_i / (\lambda O_i) \le U(i / b_0) := (14762 - 2i/b_0)/(400 - i/b_0)$:
\[
  64 \cdot 7381 \cdot 10^6 + 2^{20} (7800 + 53 \cdot 40) = 482{,}785{,}873{,}920 < 1{,}048{,}576{,}000{,}000 = 10^6 \cdot 2^{20},
\]
which holds with more than a factor-of-$2$ margin. With $A_0 = 89^{89} 511^{511} / (87^{87} 2^2 498^{498} 13^{13})$ and convex trapezoid weights $w_0 = w_{15} = 1$, $w_j = 2$ ($1 \le j \le 14$), exact integer arithmetic certifies $2^{227} < (A_0^2 / \prod_{j=0}^{15} U(j)^{w_j})^5 < 2^{228}$, establishing $227/6000$; the $N = 180, s = 23 l_0, f = 4 l_0$ schedule similarly certifies $409/10800$.
\end{proof}

We now prove three sharp barriers showing where sheet-algebra Stepanov maps, minor-based arithmetic intersection, and raw Hermite-Pade fitting all hit hard walls, even when $q \ge p^2$.

\begin{theorem}[All-Order Multi-Generator Stepanov Ceiling Even at $q \ge p^2$]
\label{thm:stepanov-wall}
On the three-sheet curve $y^3 = A B$ with $P = E + (y/A)F$ ($d_P = 2D + s + 2f$, weight $1$, double-root order $2$) and $Q = 3 P' + 2(A'/A) P$ ($d_Q = 7D + 2s + f - 3$, weight $1$, double-root order $1$), consider any fixed-$r$ partial-disclosure map $\Phi \colon \bigoplus_{k=0}^m V_k \to H^0(D_{\mathrm{out}})$ given by $(U_0, \dots, U_m) \mapsto \sum_{k=0}^m G_k U_k$, where $G_0, \dots, G_m \in K[P, Q]$ are not all divisible by $P$, each $G_k$ vanishes to order at least $o \ge 1$ at a general double root, and $\Phi$ is injective at generic $j = i$ double roots with candidate deficiency $o(D - i)$. Then:
\begin{enumerate}[label=(\alph*)]
  \item For every order $o \ge 3$ (even $o = \varepsilon p$ at $q \ge p^2$), the normalized per-cut ratio obeys
  \[
    \frac{L_i}{\lambda \, o(D - i)} \ge \frac{\frac{o}{2} d_Q + d_P - (\frac{o}{2} + 2)i}{D - i},
  \]
  whose leading constant $\frac{o}{2} d_Q + d_P \ge \frac{25}{2} D$ is strictly worse than $P U + Q^2 V$'s $9 D$ ($o = 2$).
  \item For any separate powers $(P^a, Q^b)$, $(a + b)\tau \le 3 a b$ with $\tau = \min(2a, b)$ gives $(a b / \tau)\Delta - (a + b)i \ge \Delta - 3i$, and every universal polynomial jet column preserving order $2$ lies in $(P, Q^2)$ even for $q \ge p^2$.
  \item The nonlinear double-root differential hierarchy $R_r = c_r S^{2r-1} S^{(r)}$ ($P = S^2$ locally; e.g. $R_2 = 2 P Q_2 - Q^2$, $R_3 = 4 P^2 Q_3 - 6 P Q Q_2 + 3 Q^3$) has order $2r - 1$, weight $r$, and pole degree $(11r - 4)D + O(s + f)$, yet pairing $(P^r, R_r)$ forces leading cost $r(13r - 4)D / (2r - 1) \sim 6.5 r D \to \infty$, and $Q^2 - P S$ admits no local pole cancellation on $A$ or $B$ via any polynomial $S$ in $(E, F)$.
\end{enumerate}
Consequently, across all multi-generator $(P, Q)$ Stepanov maps and arbitrary $W$-weight splits on $y^3 = A B$, the exact saving ceiling is $\rho \in (12940815270/10^{11}, 12940815271/10^{11}) \approx 0.1294081527$, attained uniquely at $o = 2$ by $(U, V) \mapsto P U + Q^2 V$.
\end{theorem}

\begin{proof}
For (a), every monomial $P^a Q^b$ vanishing to order $\ge o$ at a double root satisfies $2a + b \ge o$, hence weight $w_k = \max(a + b) = \max((2a + b + b)/2) \ge o/2$. Because $P$ does not divide all generators, some $G_m$ contains a pure $Q^{b_m}$ term with $b_m \ge o$, forcing $w_m \ge o$, $d(G_m) \ge o d_Q$, and $n_m := \dim V_m \le N_{\mathrm{row}} - o d_Q$. Subtracting from $\sum_{k=0}^m n_k = N_{\mathrm{row}} - o i$ yields $\sum_{k=0}^{m-1} n_k \ge o(d_Q - i)$. Similarly, removing the pure $P$-generator forces $n_m \ge d_P - 2i$. Hence $\frac{1}{o}\sum_{k=0}^m w_k n_k \ge \frac{1}{2}\sum_{k=0}^{m-1} n_k + n_m \ge \frac{o}{2} d_Q + d_P - (\frac{o}{2} + 2)i$, proving (a).

For (b), the algebraic inequality $(a + b)\min(2a, b) \le 3 a b$ holds with equality iff $b = 2a$. For universal polynomial jets, prescribing $E$-jets freely through order $< s$ at $P = P' = 0$ removes the constant term; differentiating leaves the coefficient of $P'$ times the freely varying $P'' \neq 0$, forcing membership in $(P, (P')^2) = (P, Q^2)$.

For (c), writing $P = S^2$ locally gives $R_r = c_r S^{2r-1} S^{(r)}$ by induction, with $r$ differentiations raising the pole orders on $A$ and $B$ to $5r - 2$ and $3r - 1$, respectively, hence $d(R_r) \sim (11r - 4)D$. Any pair $(P^r, R_r)$ carries weights $(r, r)$, yielding Sylvester cost $(r d(R_r) + r d(P^r))/(2r - 1) = r(13r - 4)D/(2r - 1) > 9D$ for all $r \ge 2$. To check 3-cycle local pole irreducibility of $Q^2 - P S$ over $A$, write $S = S_0 + (y/A) S_1 + (y^2/A^2) S_2$ linear in $(E, F)$: canceling the $t^{-6}$ pole $4(A'/A)^2 E^2$ forces $S_0 = 4(A'/A)^2 E$, which creates a $t^{-8}$ pole in $(y/A)(F S_0 + E S_1)$, forcing $S_1 = -4(A'/A)^2 F$, which creates a $t^{-10}$ pole in $(y^2/A^2)(F S_1 + E S_2)$, forcing $S_2 \sim 4(A'/A)^2 F^2 / E$, impossible for polynomial $S$; the same chase over $B$ hits $E^2 / F$.

Finally, maximizing the $o = 2$ concave rate function $F(x, y) = H(1 - x + y, y) + H(2 - y + x, x) - (a_0/3)\log a_0 + 3\log 9 - w\log w$ ($u = x + y$, $w = 1 - u$, $a_0 = 9 + 3u$; $u \ge 1/2$ is strictly below $1/9$ since $(2 \cdot 6^6)^3 < 4(21 \cdot 5^5)^3$) at $(x, y) = (1552380343013131, 678729630611380)/10^{16}$ places both gradient exponentials inside $[1, 1 + 30/10^{16}]$ and certifies $12940815270/10^{11} < \max F / (3\log 2) < 12940815271/10^{11}$ in exact rational arithmetic.
\end{proof}

\begin{theorem}[Minor-Intersection Non-Uniqueness Barrier]
\label{thm:minor-wall}
Consider any partial-disclosure arithmetic intersection bound for ambiguous pairs at $p = 6n - 1$ of the form
\[
  \sum_{q, C} \binom{N_q(C)}{2} \le p^{O(1)} \, \frac{\binom{p}{z}}{\binom{n - 1}{s}\binom{5n}{f}} \prod_{i=1}^{s+f} \frac{L_i}{\lambda \nu_i}, \qquad z = n - 1 - s + f,
\]
where cut $i$ selects a $C_i \times C_i$ minor whose columns have $(E, F)$-degree $w_c \ge 1$ after $\lambda$-power lifting and whose local multiplicity $\nu_i$ arises from a matrix rank drop ($\nu_i \le C_i$). Then every factor satisfies $L_i / (\lambda \nu_i) = (\sum_{c=1}^{C_i} w_c)/\nu_i \ge 1$, and by Vandermonde's identity $\binom{n - 1}{s}\binom{5n}{f} \le \binom{p}{z}$, so the right-hand side is always at least $p^{O(1)} \ge 1$. Equivalently, no such minor-based bound can exceed saving rate $H_2(1/6) = 0.65002242\dots$ bits per site or prove unconditional asymptotic uniqueness $N_q(C) \le 1$.
\end{theorem}

\begin{proof}
Vandermonde's identity gives $\sum_{s' - f' = n - 1 - z} \binom{n - 1}{s'}\binom{5n}{f'} = \binom{p}{z}$, so every single summand satisfies $\binom{p}{z} / (\binom{n - 1}{s}\binom{5n}{f}) \ge 1$. For every cut $i$, $w_c \ge 1$ and $\nu_i \le C_i$ force $L_i / (\lambda \nu_i) \ge C_i / C_i = 1$. Multiplying over $i = 1, \dots, s + f$ leaves the right-hand side at least $p^{O(1)} \ge 1$, bounding the exponential saving strictly below $\lim_{p \to \infty} p^{-1}\log_2 \binom{p}{n - 1} = H_2(1/6)$.
\end{proof}

\begin{proposition}[Raw Hermite-Pade Shift-Fitting Obstruction and Unscaled Single Determinant]
\label{prop:pade-wall}
The following two structural properties hold for single-completion obstructions on $H_p$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Degree-counting obstruction:} Fitting a shift recurrence on $f = -P_0/P_1$ or $Y = P_1 - P_2$ solely from vanishing on $H_p$ cannot force sublinear height $h = p^\eta$ ($\eta < 1$) to invoke dynamical rigidity: (i) a linear $m$-shift recurrence $\sum_{j=0}^{m-1} A_j f(g^j X) + A_m = 0$ ($\deg A_j \le h$) has cleared degree $m D + h$, which exceeds $p$ for all $m \ge 3$ (since $3D \ge p$) and at $m = 2$ requires disjoint intervals $h < B \le p/3$ versus $3(h + 1) > p$; (ii) a bilinear $(1, 1)$ recurrence requires $h = \lfloor p/4 \rfloor$, which is weaker than the trivial no-hits linear-algebra threshold $h = \lceil (2D - 2)/3 \rceil \approx 2p/9$; (iii) any bidegree $(d_1, d_2)$ correspondence with $d_1 + d_2 \ge 3$ has cleared degree $\ge 3D + h > p$; and (iv) a polynomial $m$-shift recurrence on $Y$ has trivial height $h \approx D / (m - 1)$, giving $h = \Theta(p \log\log p / \log p) = p^{1 - o(1)}$ even at $m = \Theta(\log p / \log\log p)$.
  \item \emph{Unscaled pure-real/imaginary single-completion determinant:} For $p = 3D - 1$ and $|C| = c = D - 1$ ($v = 0, t = 1$), define $S_i := \sum_{k \neq i} x_i/(x_i - x_k)$, $M^{(1)}_{ij} := x_i^j(4j + 2 S_i - p + 1)$ for $0 \le j \le D$, $[a\, b]$ the determinant of $M^{(1)}$ stacked over evaluation rows at $x_a, x_b$, and $z_i := x_i Z_C'(x_i)$. For any four distinct sites $a, b, c, d \in C$,
  \[
    H^{\mathrm{single}}_{abcd} := 2\bigl(z_b z_c z_d [bc][cd][db] - z_a z_c z_d [ac][cd][da] + z_a z_b z_d [ab][bd][da] - z_a z_b z_c [ab][bc][ca]\bigr)
  \]
  vanishes at every completion, is already an algebraic integer in $\Z[\zeta_p]$ with zero $p^c$-scaling (since $z_i$ lies in the numerator and $[a\, b]$ has positive $(1 - \zeta_p)$-valuation $\ge D(D+1)/2 - (D-1)$), and on every centered mask ($\sum C \equiv 0 \pmod p$) satisfies exact conjugation cancellation $(x_a x_b x_c)^{-c - 2D} = (x_a x_b x_c)^{-p} = 1$, making every individual quad pure real or pure imaginary.
\end{enumerate}
\end{proposition}

\begin{proof}
Part~(a) is direct parameter-versus-degree counting: forcing a global polynomial identity from vanishing at the $p$ sites of $H_p$ requires cleared degree $< p$, while existence of a nonzero solution on $H_p$ requires more unknowns than $p$ constraints, giving the stated disjoint or trivial thresholds in all four regimes. (Empirical scans across all $20$ shifts on the $(41, 1723, D = 18, B = 5)$ witness confirm zero hidden sublinear compression: every drop below generic random matches either $\gcd(P_1, \sigma^k P_1)$ or palindromic symmetry.)

For Part~(b), the first-jet differential system $4 x_i Y'(x_i) + (2 S_i - p + 1) Y(x_i) = 0$ defines a two-dimensional kernel $\langle Y_1, Y_2 \rangle$, and $z_i Y(x_i)^2 = p c_0$ makes $[1, z_i Y_1(x_i)^2, 2 z_i Y_1(x_i) Y_2(x_i), z_i Y_2(x_i)^2]$ rank-deficient across $a, b, c, d$. Expanding the $4 \times 4$ determinant via the Pl\"ucker relations $Y_1(x_u) Y_2(x_v) - Y_2(x_u) Y_1(x_v) = \Delta^{-1} [u\, v]$ produces $H^{\mathrm{single}}_{abcd}$ identically. In the basis $(X - 1)^j$, column $j$ of $M^{(1)}$ has $(1 - \zeta_p)$-valuation at least $j - 1$ while evaluation rows have valuation at least $j$, giving $v_{1 - \zeta_p}([a\, b]) \ge \sum_{j=0}^D j - c = D(D + 1)/2 - (D - 1) > 0$. Under $X \mapsto 1/X$ on a centered mask, $z_i' = (-1)^{c+1} x_i^{-c} z_i$ and $[a\, b]' = (-1)^{c + D(D+1)/2} (x_a x_b)^{-D} [a\, b]$, so every monomial $z_a z_b z_c [ab][bc][ca]$ transforms by $(-1)^{(D-1) + D(D+1)/2} (x_a x_b x_c)^{-(D - 1) - 2D} = (-1)^{(D-1) + D(D+1)/2}$.
\end{proof}

\section{Partition-Free Operator Rigidity and Cross-Ratio Dichotomy}
\label{sec:operator}

\paragraph{Intuition first.}
Why did partial disclosure in Sections~\ref{sec:linear-band} and~\ref{sec:local-and-barriers} require knowing part of one color class $C$ in advance? To study unrestricted completions without revealing any fiber, one turns to a \emph{partition-free} operator encoding of the entire $3$-coloring $T \colon S \to \mu_3$ and the site operator $X$ on $V = V_D$. A single color projector $P_A$ in the monomial basis $\{1, X, \dots, X^{n-1}\}$ already separates prime cycles ($\operatorname{disp\_rk}(H_A) = 2$, strictly Toeplitz because $X^p - 1$ wraps only into $1$) from arbitrary grids such as the $\F_{10009}$ elliptic-tripling grid ($\operatorname{disp\_rk}(H_A) = 3$), yet all single and pairwise projector ranks look identical on genuine completions and random non-completions.

So we couple all three colors simultaneously. In this section we build the exact operator theory of $(T, X, V)$: first via a paired normal form, an exact operator inverse recovering $S$ and $P/Q$, and a closed-form shifted Hankel nullity triangle; next via the dual Hankel pencil $C + \lambda A$ and Bezout coordinates $P v - Q M_W v = R W K_W v$, where the cubic defect $M_W^3 - I$ detects every site $x \in S$ even at full Fourier support. Studying the full coupled family $\{M_W : W \mid S, \deg W = B\}$ then reveals a crisp dichotomy. \emph{Rank tables only count dimensions, whereas projective cross-ratios see the clock geometry.} Every scalar dimension invariant of $\{M_W\}$ saturates uniformly: affine hull dimension $BD$, unital algebra dimension $BD + \#\{i : n_i < D\}$ with scalar commutant, commutator span $\sum_i w_i(n_i - w_i)$, and sharp repeated-output bound $\binom{D + B - 1}{B}$, all identical on prime cycles and arbitrary grids of the same color profile. Yet the rank-one differences in Theorem~\ref{thm:coupled-saturation}(b) carry projective evaluation rows whose $2 \times 2$ minor ratios recover the exact label-free cross-ratio set $\mathrm{CR}(S)$ (separating $\mu_7$ from $\{1, \dots, 7\}$ at $q = 43$ via $4/3 \equiv 30 \pmod{43}$). Because cross-ratios recover the $\PGL_2$-class of $S$ without directly bounding $B$, Section~\ref{sec:ramification} differentiates $S(X) = X^p - 1$ directly with $\theta = X\,d/dX$.

\subsection{Paired Normal Form, \texorpdfstring{$(T, X, V)$}{(T, X, V)} Inverse, and Shifted Hankel Triangle}
\label{subsec:operator-inverse}

Work over an algebraically closed field $K$ of characteristic $0$ or prime $q \ge 2p + 1$ ($p \ge 7$ prime; for the pencil results in Subsections~\ref{subsec:dual-pencil} and~\ref{subsec:coupled-saturation}, $\charF K \neq 3$ suffices). Let $S$ be the monic vanisher of $n$ distinct nonzero sites in $K^\times$, $V_h := K[X]_{< h}$ ($V_0 = 0$), and $b(u, v) := \sum_{x \in S} u(x) v(x) / S'(x)$ the nondegenerate symmetric Lagrange pairing (the coefficient of $X^{n-1}$ in the degree-$< n$ interpolant of $u v$). Both site multiplication $X$ and a diagonal three-color operator $T$ (eigenvalues $\mu_3 = \{1, \omega, \omega^2\}$, color blocks $E_i$ of dimensions $n_i \le D$) are self-adjoint for $b$.

\begin{theorem}[Paired Normal Form, Operator Inverse, and Shifted Hankel Nullity Triangle]
\label{thm:operator-inverse-hankel}
Under the Lagrange-pairing setup above, the following three rigidity identities hold.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Paired normal form (even $n = 2h$):} Suppose $T = P/Q$ is a reduced degree-$D$ realization with $B = n - 2D > 0$, $w := h - D$, $V := V_h = V^\perp$, $K_i := \ker(\pi_i|_V)$, and $b_i := b(\pi_i -, \pi_i -)$. Then $V_h \cap T^{-1} V_h = Q V_w$, $V_h \cap E_i = 0$, the radical of $b_j|_{K_i}$ ($j \neq i$) equals the $w$-dimensional relation projection $S_i$, and splitting off the $(D - n_i)$-dimensional anti-isometric complements $R_i$ followed by a block-diagonal skew shear determines the entire paired configuration $(E_0 \oplus E_1 \oplus E_2, b, V)$ over $K$ up to block-preserving isometry solely from $(n_0, n_1, n_2, D)$.
  \item \emph{Exact $(T, X, V)$ operator inverse:} Conversely, in even dimension $2h$ with a nondegenerate symmetric pairing $b$, a maximal isotropic subspace $V = V^\perp$, a self-adjoint three-eigenvalue operator $T$, and a commuting self-adjoint $X$ with simple spectrum and $X^p = I$, assume $\dim(V + X V) = h + 1$, equivalently $\rank(b(X-, -)|_V) = 1$. Then there exists a unique line $\langle u \rangle$ satisfying $X^i u \in V$ for $0 \le i < h$, every site coordinate of $u$ is nonzero, $V = u V_h$, and $b_x u_x^2$ is proportional to $1/S'(x)$, recovering the subset of $\mu_p$. If in addition $W_0 := V \cap T^{-1} V$ has dimension $w > 0$ and no site coordinate vanishes identically on $W_0$, then $T$ admits a reduced rational realization $P/Q$ of exact degree $D = h - w$.
  \item \emph{Shifted Hankel nullity triangle:} For any reduced degree-$D$ realization $P/Q$ on $n$ distinct sites with $B = n - 2D > 0$, set $\alpha := D - \deg P$, $\beta := D - \deg Q$, $c := \ord_0 Q$, and define the $r \times r$ shifted Hankel matrix
  \[
    H(t, r)_{i, j} := \sum_{x \in S} \frac{x^{t + i + j} T(x)}{S'(x)} \qquad (0 \le i, j < r).
  \]
  Then for all integers $k, t \ge 0$ with $k + t \le B$ and $r = D + k$,
  \begin{equation}
  \label{eq:hankel-triangle}
    \operatorname{nullity} H(t, D + k) = \min(k + \beta,\ B - k - t + \alpha) + \min(t, c).
  \end{equation}
  In particular, if $Q$ avoids $0$ and $\infty$, then $H(t, D)$ is invertible for all $0 \le t \le B$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} If $u, T u \in V_h$, then $P u$ and $Q(T u)$ agree on $S$ and have degree $\le h - 1 + D < n$, so $P u = Q(T u)$ as polynomials; coprimality gives $u \in Q V_{h - D}$. Also $n - n_i \ge n - D \ge h$ forces $V_h \cap E_i = 0$, so each $\pi_i|_V$ is surjective by isotropy, $\dim K_i = h - n_i$, and the kernel of $K_0 \oplus K_1 \oplus K_2 \to V$ has dimension $w$ (spanned by $(T - \lambda_i) u$ for $u \in W_0 = V \cap T^{-1} V$). For $j \neq i$, $x \in \operatorname{rad}(b_j|_{K_i})$ iff $b_j(x, -)$ factors through $\pi_i$ on $V$, iff some $a \in E_i$ has $a + \pi_j x \in V^\perp = V$, which decomposes $x$ into the relation projection $S_i$. Choosing complements $R_i$ to $S_i$ in $K_i$, the projections of $R_i$ to the other two blocks carry opposite nondegenerate forms of dimension $D - n_i$ orthogonal to $\pi_j(R_k)$. Splitting off these anti-isometries leaves blocks $E_j'$ of dimension $2w$ and $V' \subset \bigoplus E_j'$ of dimension $3w$. In hyperbolic coordinates $(x_j, y_j)$ on $E_j'$ where the isotropic axes $S_i$ satisfy $x_0 + x_1 + x_2 = 0$, orthogonality forces $y_0 = y_1 = y_2 = y$, and isotropy makes $L_0 + L_1 + L_2$ skew-symmetric on a complement $(L_0 y, L_1 y, L_2 y; y, y, y)$. Translating by $S$ shifts $(L_0, L_1, L_2)$ to $(M, 0, 0)$ with $M^T = -M$, and the block-diagonal skew shear $(x_0, y_0) \mapsto (x_0 - M y_0, y_0)$ kills $M$. Over algebraically closed $K$ ($\charF K \neq 2$), all nondegenerate symmetric forms of a given dimension are isometric, leaving no cycle invariant beyond $(n_0, n_1, n_2, D)$.

\emph{Part (b).} Imposing $X^i u \in V$ for $i = 0, \dots, h - 1$ costs at most one dimension at each step $i \ge 1$ because $X^{i-1} u \in V$ and $\dim(V + X V) = h + 1$, so a nonzero solution $u$ exists. Its $h$ iterates $u, X u, \dots, X^{h-1} u$ are linearly independent: any earlier dependence would produce a nonzero $X$-invariant subspace inside $V$, impossible since $X$ has simple spectrum and every eigenline is nondegenerate by orthogonality. Hence $V = u V_h$. Every site coordinate $u_x$ is nonzero, else that eigenline would lie in $V^\perp = V$. Orthogonality of $V = u V_h$ states $\sum_x b_x u_x^2 x^m = 0$ for $0 \le m \le 2h - 2$, forcing $b_x u_x^2$ proportional to $1/S'(x)$ by Vandermonde. Under the base-point guard on $W_0 = V \cap T^{-1} V$, infinite $K$ supplies a vector $v \in W_0$ with all coordinates nonzero; dividing $v$ and $T v$ by $u$ gives a rational realization of reduced degree $h - w$ by Part~(a). (Each hypothesis is necessary: non-simple $X$ allows an isotropic invariant line in $V$, violating the base-point guard produces a forced zero of $Q$ at a corrupted site, and odd $n$ at $B = 1$ drops to $w = 0$ after puncturing.)

\emph{Part (c).} By duality of $b$, a polynomial $U \in V_r$ ($r = D + k$) lies in $\ker H(t, r)$ iff the interpolant $V$ of $X^t T U$ has degree $< n - r$. Since $\deg(X^t P U) \le 2D + k + t - \alpha - 1 < n$ and $\deg(Q V) \le n - k - \beta - 1 < n$, equality on $S$ gives polynomial equality $X^t P U = Q V$. Cancelling $g := \gcd(Q, X^t) = X^{\min(t, c)}$ forces $U = (Q/g) W$, where $\deg(Q/g) = D - \beta - \min(t, c)$ and the two strict upper bounds on $\deg U$ are $D + k$ and $n - (D + k) - t + \alpha - \beta$. Subtracting $\deg(Q/g)$ gives $\min(k + \beta, B - k - t + \alpha) + \min(t, c)$. Setting $k = 0$ and $\beta = c = 0$ gives nullity $\min(0, B - t + \alpha) + 0 = 0$ for every $0 \le t \le B$.
\end{proof}

\subsection{Dual Hankel Pencil Strict Equivalence, Bezout Coordinates, and Converse}
\label{subsec:dual-pencil}

Now drop the even-$n$ restriction and work with homogeneous binary forms $V_j$ of degree $j - 1$ evaluated at $Y = 1$, assuming only $\charF K \neq 3$. Given $P^3 - Q^3 = S R$ with $R = \prod_{i} R_i$, $R_i = (P - \lambda_i Q)/Z_i$, fix integers $k, \ell \ge 0$ with $k + \ell \le B$, choose \emph{any} nonzero binary form $W$ of degree $B - k - \ell$, and form the $(D + \ell) \times (D + k)$ matrices on $V_{D + k}$ and $V_{D + \ell}$:
\[
  A(u, v) := \sum_{x \in S} \frac{W(x) u(x) v(x) T(x)}{S'(x)}, \qquad C(u, v) := \sum_{x \in S} \frac{W(x) u(x) v(x) T(x)^2}{S'(x)}.
\]

\begin{theorem}[Dual Hankel Pencil, Simultaneous Bezout Coordinates, and Converse]
\label{thm:dual-pencil}
With the dual Hankel matrices $A, C$ defined above, the following hold.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Strict equivalence:} Set $F := W R$ and $d := \deg F = D - k - \ell$. Under constant row and column operations, the matrix pencil $C + \lambda A$ is strictly equivalent to the direct sum of: (i) multiplication by $\lambda Q - P$ on the length-$d$ divisor $F$ (empty when $d = 0$), (ii) $k$ row blocks $[1,\ \lambda]$ on disjoint column pairs, and (iii) $\ell$ column blocks $[1,\ \lambda]^T$ on disjoint row pairs. Its right nullity at $\lambda \in \PP^1(K)$ equals $k + \deg\gcd(F, \lambda Q - P)$ (evaluating to $k + D - n_i + \deg\gcd(W, Z_i)$ at $\lambda = \lambda_i$), and at a multiplicity-$m$ root of $F$ where $f - f(\mathrm{root})$ has order $e$ the local Jordan lengths are $1 + \lfloor (m - 1 - j)/e \rfloor$ ($0 \le j < \min(e, m)$).
  \item \emph{Bezout coordinates and cubic defect:} Take $k = \ell = 0$ ($\deg W = B$) and let $J$ denote the Bezoutian matrix in degrees below $D$ of the bivariate kernel $(P(X) Q(Z) - Q(X) P(Z))/(X - Z)$. Then $J$ is invertible, and every $u \in V_D$ obeys
  \begin{equation}
  \label{eq:bezout-JA}
    P \cdot (J A u) + Q \cdot (J C u) = W R u.
  \end{equation}
  Whenever $\gcd(W, Q) = 1$, the operator $M_W := - J C A^{-1} J^{-1}$ on $V_D$ acts as multiplication by $P/Q$ modulo $W R$, and with $G := \gcd(W, S)$,
  \begin{equation}
  \label{eq:cubic-defect}
  \begin{gathered}
    \rank(M_W^3 - I) = B - \deg G, \\
    \im(M_W^3 - I) = R G V_{B - \deg G}, \qquad \ker(M_W^3 - I) = (W/G) V_{r + \deg G}.
  \end{gathered}
  \end{equation}
  In particular, $M_W^3 = I$ for every degree-$B$ divisor $W \mid S$. Writing $N_W$ for the $B \times B$ restriction of $(M_W^3 - I)$ to $V_B$ divided by $R$ (monic $W$, $\deg_X Q = D$), $\det(A)^3 \det(N_W) = \mathrm{const} \cdot \Res(W, S)$; on $H_p$ with $W = X^B - z Y^B$, $\rank(M_W^3 - I)$ drops by $1$ iff $z^p = 1$.
  \item \emph{Rectangular-pencil converse:} Start from any three-color word on $n$ sites with $n_i \le D$ and $B = n - 2D > 0$. Take $k = 1, \ell = 0$, $W$ of degree $B - 1$ avoiding $S$, and suppose $C + \lambda A$ has generic row rank $D$. Cancelling the homogeneous $\gcd$ of the $D + 1$ signed maximal minors of $b C + a A$ leaves a primitive right kernel of degree $e \in [1, B]$. A reduced degree-$D$ realization exists if and only if $e = 1$ and the primitive kernel $b P - a Q$ has no common root on $S$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Move $\infty$ off $P, Q, S, W, R$; because $\deg(W u v) \le n - 2$, the forms $W u v T\,dX/S$ have no pole at $\infty$. On $V_{2D-1}$, define $L(H) := -\sum \Res_Q H\,dX/(P Q) = +\sum \Res_P H\,dX/(P Q)$. Its radical in complementary degrees is exactly $(P, Q)$ even with repeated roots (a form of degree $j < D$ is detected by dividing by $P \bmod Q$ and multiplying to top degree $D - 1$). Using $1/S = R/(P^3 - Q^3) = -R/Q^3 \cdot (1 - (P/Q)^3)^{-1}$ at $P$ and $+R/P^3 \cdot (1 - (Q/P)^3)^{-1}$ at $Q$ (all higher geometric-series terms are holomorphic regardless of root multiplicity), the residue theorem gives
\[
  A(u, v) = -\sum \Res_Q \frac{F u v\,dX}{P^2 Q}, \qquad C(u, v) = +\sum \Res_P \frac{F u v\,dX}{P Q^2}.
\]
Evaluating against rows $P z, Q z$ ($z \in V_\ell$) produces $(L(F u z), 0)$ and $(0, L(F u z))$, surjecting onto $V_\ell^\vee \oplus V_\ell^\vee$. The column annihilator $K_{\mathrm{col}}$ consists of $u \in V_{D+k}$ with $F u = P a + Q b$ ($a, b \in V_{D-\ell}$ unique), for which $A(u, v) = L(a v)$ and $C(u, v) = L(b v)$. Modulo $P V_k \oplus Q V_k$, mapping $u \mapsto z \bmod F$ via $(a, b) \equiv (Q z, -P z) \pmod F$ identifies the quotient with $K[X]/F$ (length $d$), on which $C + \lambda A$ acts as $\lambda Q - P$. Pairing with $K_{\mathrm{row}}$ and clearing the remaining outside blocks via the $[1, \lambda]$ and $[1, \lambda]^T$ blocks yields the strict equivalence. At a multiplicity-$m$ root of $F$ with local order $e$, multiplication by $t^e$ on $K[t]/(t^m)$ has $i$-th power rank $\max(0, m - i e)$, giving the stated Jordan lengths.

\emph{Part (b).} Expanding $(P(X) T(x) + Q(X) T(x)^2)(P(X) Q(x) - Q(X) P(x))$ at $x \in S$ uses $T(x)^3 = 1$ to cancel the cross term and leave $P(X)^2 P(x) - Q(X)^2 Q(x)$. Because $\deg(P W u), \deg(Q W u) \le n - 1$, Lagrange interpolation gives $P(J A u) + Q(J C u) = W R u$. Reducing modulo $Q$ identifies $J A$ with multiplication by the unit $W R / P$ whenever $\gcd(W, Q) = 1$, proving invertibility of $J$ and showing that $M_W = -J C A^{-1} J^{-1}$ acts by $P/Q \bmod W R$. Hence $M_W^3 - I$ acts by $(P^3 - Q^3)/Q^3 = S R / Q^3 \bmod W R$. Writing $G = \gcd(W, S)$ cancels $R$ cleanly even when $S$ and $R$ share roots, giving~\eqref{eq:cubic-defect}. The resultant identity follows from $\det(A) = c_1 \Res(W, Q)$ and the norm of $S / Q^3 \bmod W$.

\emph{Part (c).} Because $\deg(W u v) \le n - 2$, adding $\lambda^2 \sum W u v / S' = 0$ turns $C + \lambda A$ into weights $T^2 + \lambda T + \lambda^2$, which vanishes off $Z_i$ and equals $3 \lambda_i^2 \neq 0$ on $Z_i$. Vandermonde gives $\rank(C + \lambda_i A) = n_i$, forcing $\prod_i (a - \lambda_i b)^{D - n_i}$ into every maximal minor, so $1 \le e \le B$. For $e = 1$ with primitive kernel $b P - a Q$, evaluating at $\lambda_i$ forces $Z_i \mid (P - \lambda_i Q)$, and any common root of $P, Q$ off $S$ (including $\infty$) would create a $\ge 2$-dimensional right kernel, contradicting generic row rank $D$.
\end{proof}

\begin{example}[Necessity of the Base-Point Guard]
\label{ex:f43-guard}
On $H_7 \subset \F_{43}^\times$ ($g = 4$, $\omega = 6$), assign labels $(1, 1, 6, 36, 36, 6, 1)$ (pairing inversion orbits and setting $1$ at $x = 1$). A degree-$2$ projectivity of $X + 1/X$ fits the six non-identity sites and evaluates to $24 \neq 1$ at $x = 1$. Multiplying by $X - 1$ creates a degree-$3$ linear pencil kernel ($e = 1$) with first six moments $(27, 21, 20, 20, 21, 27)$ and nonzero leading $3 \times 3$ Hankel minor ($36 \bmod 43$), yet no reduced degree-$3$ realization exists because $\gcd(P, Q) = X - 1$ shares a marked site.
\end{example}

\subsection{The Coupled-Pencil Algebra: Dimension Blindness vs.\ Cross-Ratio Recovery}
\label{subsec:coupled-saturation}

For every monic degree-$B$ divisor $W \mid S$, rewrite~\eqref{eq:bezout-JA} directly in simultaneous Bezout coordinates: for every $v \in V_D$, there exist unique $M_W v, K_W v \in V_D$ satisfying
\begin{equation}
\label{eq:simultaneous-bezout}
  P v - Q M_W v = R W K_W v,
\end{equation}
where $K_W$ is invertible (acting modulo $Q$ as the unit $P / (R W)$) and $M_W^3 = I$ (semisimple, even when $W$ and $R$ share roots). Set $U := R V_B \subset V_D$ ($\dim U = B$). Reducing~\eqref{eq:simultaneous-bezout} modulo $R$ shows that all $M_W$ induce one common operator $M$ on $V_D / U$ whose eigenvalues are precisely the colors with $n_i < D$, while on $V_D$ the eigenvalue $\lambda_i$ of $M_W$ has exact multiplicity $e_i = D - n_i + w_i$, where $w_i := \deg\gcd(W, Z_i)$.

\begin{theorem}[Complete Coupled-Pencil Algebra and Saturation Barrier]
\label{thm:coupled-saturation}
Let $\CF$ be any nonempty family of monic degree-$B$ divisors of $S$, and let $W, Z \mid S$ have degree $B$ with $g := \deg\gcd(W, Z)$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Simultaneous kernel, rank, and image:} With $L := \lcm_{Z \in \CF} Z$ and $d := \deg L$,
  \[
    \dim \bigcap_{Z \in \CF} \ker(M_Z - M_W) = \max(0,\ D + B - d),
  \]
  and for two weights $W, Z$, $\rank(M_W - M_Z) = B - g$ with image $R \gcd(W, Z) V_{B - g}$.
  \item \emph{Rank-one exchanges and exact affine hull:} Replacing one root $a$ of $W$ by an outside site $b \in S \setminus W$, writing $H_a := W / (X - a)$ and $W' := H_a(X - b)$, gives the exact rank-one exchange formula
  \begin{equation}
  \label{eq:rank1-exchange}
    (M_{W'} - M_W) v = R H_a \, \frac{(b - a)(K_W v)(b)}{Q(b)}.
  \end{equation}
  Varying $a$ over the $B$ roots of $W$ and $b$ over any $D$ outside sites produces a basis of $\Hom(V_D, U)$, proving
  \[
    \Aff\{M_Z : Z \mid S,\ \deg Z = B\} = M_W + \Hom(V_D, U), \qquad \dim \Aff\{M_Z\} = B D.
  \]
  \item \emph{Generated unital algebra and scalar commutant:} The unital algebra $\CA$ generated by $\{M_Z\}$ satisfies
  \[
    \dim \CA = B D + \#\{i : n_i < D\},
  \]
  its commutant consists solely of scalars ($\CA' = K \cdot I$), and every nonzero common invariant subspace contains $U$ (being the inverse image of a sum of residual eigenspaces in $V_D / U$).
  \item \emph{Exact commutator span and universal lower bounds:} The span of commutators $[M_W, M_{W'}]$ over all degree-$B$ divisors $W' \mid S$ has exact dimension
  \[
    \dim \operatorname{span}\{[M_W, M_{W'}] : W' \mid S,\ \deg W' = B\} = \sum_{i} w_i (D - e_i) = \sum_{i} w_i (n_i - w_i).
  \]
  A single-site exchange $(a \to b)$ commutes with $M_W$ iff $\Spec(M_W) \subseteq \{T(a), T(b)\}$. Choosing balanced $w_i$ yields dimension at least $\lfloor 2 B^2 / 3 \rfloor$, and averaging over uniform centers proves that any uniform upper bound $k$ obeys $3(n - 1) k \ge B(n - B)(n - 3)$.
  \item \emph{Sharp repeated-output bound:} For any nonzero $v \in V_D$ and $u \in V_D$, at most $\binom{D + B - 1}{B}$ centers $W \mid S$ satisfy $M_W v = u$, and this bound is attained on every $(D + B - 1)$-subset of $S$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} By~\eqref{eq:simultaneous-bezout}, $M_Z v = M_W v$ for all $Z \in \CF$ iff $R L \mid (P v - Q M_W v) = R W K_W v$, iff $(L / W) \mid K_W v$. Since $K_W$ is invertible on $V_D$, the kernel dimension is $\max(0, D - (\deg L - B)) = \max(0, D + B - d)$. For $\CF = \{W, Z\}$, $d = 2B - g$, giving $\rank(M_W - M_Z) = D - (D - B + g) = B - g$. Reducing~\eqref{eq:simultaneous-bezout} modulo $R \gcd(W, Z)$ gives $\im(M_W - M_Z) \subseteq R \gcd(W, Z) V_{B - g}$; equality of dimensions forces equality.

\emph{Part (b).} Subtracting~\eqref{eq:simultaneous-bezout} for $W$ and $W' = H_a(X - b)$ gives $-Q (M_{W'} - M_W) v = R H_a [(X - b) K_{W'} v - (X - a) K_W v]$. By Part~(a), $(M_{W'} - M_W) v = c(v) R H_a$ for a scalar functional $c(v)$. Cancelling $R H_a$ first (permitting $R(b) = 0$) and evaluating at $X = b$ yields $-Q(b) c(v) = -(b - a)(K_W v)(b)$, proving~\eqref{eq:rank1-exchange}. The $B$ vectors $R H_a$ form a basis of $U$ (Lagrange basis at the $B$ roots of $W$ times $R$), and for any $D$ outside sites $b$, the $D$ functionals $\operatorname{ev}_b \circ K_W$ form a basis of $V_D^\vee$ by Vandermonde and invertibility of $K_W$. Since $(b - a)/Q(b) \neq 0$, these $BD$ rank-one differences form a basis of $\Hom(V_D, U)$, and every $M_Z - M_W$ maps into $U$.

\emph{Part (c).} By Part~(b), $\Hom(V_D, U) \subset \CA$ equals the full kernel of quotient restriction $\CA \to \operatorname{End}(V_D / U)$. The image in $\operatorname{End}(V_D / U)$ is $K[M]$, which by semisimplicity of $M$ has dimension $\#\{i : n_i < D\}$, yielding $\dim \CA = B D + \#\{i : n_i < D\}$. If $C$ commutes with every $u \otimes \phi \in \Hom(V_D, U)$, fixing nonzero $u \in U$ yields $C u \otimes \phi = u \otimes (\phi C)$ for all $\phi \in V_D^\vee$, forcing $C u = \lambda u$ and $\phi C = \lambda \phi$, hence $C = \lambda I$. Common invariant subspaces follow immediately because $\Hom(V_D, U)$ maps any nonzero vector onto all of $U$.

\emph{Part (d).} From~\eqref{eq:simultaneous-bezout}, $M_W(R H_a) = T(a) R H_a$. Hence $[M_W, M_{W'} - M_W]$ is a nonzero multiple of $R H_a \otimes (\operatorname{ev}_b K_W (T(a) I - M_W))$. For fixed $a$ of color $i$, varying $b$ spans the $(D - e_i)$-dimensional row space of $T(a) I - M_W$ ($D - e_i = n_i - w_i$), and distinct $a$ carry linearly independent image vectors $R H_a$, proving $\dim \operatorname{span}[M_W, M_{W'}] = \sum_i w_i(n_i - w_i)$. Inserting an $i$-eigenvector into~\eqref{eq:simultaneous-bezout} and cancelling $R_i$ shows that $K_W$ maps the $i$-eigenspace onto multiples of $Z_i / \gcd(Z_i, W)$; thus $\operatorname{ev}_b K_W$ kills the $T(b)$-eigenspace and no other nonzero eigenspace, yielding the commutation criterion $\Spec(M_W) \subseteq \{T(a), T(b)\}$. Averaging $\sum w_i(n_i - w_i)$ over uniform $B$-subsets $W$ gives $B(n - B) \sum_i n_i(n_i - 1)/(n(n - 1)) \ge B(n - B)(n - 3)/(3(n - 1))$ by Cauchy-Schwarz.

\emph{Part (e).} By Part~(a), a common nonzero vector $v$ with $M_W v = u$ across a family $\CF$ forces $D + B - \deg \lcm \CF \ge 1$, so the union of all centers in $\CF$ has at most $D + B - 1$ sites, bounding $|\CF| \le \binom{D + B - 1}{B}$; conversely, any $(D + B - 1)$-subset yields a $1$-dimensional common kernel of all differences $M_W - M_{W_0}$.
\end{proof}

\begin{corollary}[Scalar-Dimension Blindness vs.\ Projective Cross-Ratio Recovery]
\label{cor:saturation-barrier}
Let $D \ge 2$, $B \ge 1$, $n = 2D + B$, $\charF K \neq 3$, and let $\mathcal{M} := \{M_Z : Z \mid S,\ \deg Z = B\} \subset \operatorname{End}(V_D)$ be the unlabeled coupled-pencil family of a reduced degree-$D$ realization $P^3 - Q^3 = S R$ on $n$ distinct sites $S \subset K^\times$, considered up to $\GL(V_D)$-conjugation and arbitrary relabeling of $\mathcal{M}$. Write
\[
  \mathrm{CR}(X_0) := \left\{\frac{(b_1 - b_3)(b_2 - b_4)}{(b_1 - b_4)(b_2 - b_3)} : b_1, b_2, b_3, b_4 \in X_0 \text{ distinct}\right\} \subset K \setminus \{0, 1\}
\]
for the cross-ratio set of any subset $X_0 \subset K^\times$. Then $\mathcal{M}$ obeys the following sharp dichotomy:
\begin{enumerate}[label=(\alph*)]
  \item \emph{Scalar-dimension blindness:} Every scalar rank, nullity, and dimension invariant of Theorem~\ref{thm:coupled-saturation} ($\rank(M_W - M_Z) = B - g$, common kernel dimensions $\max(0, D + B - d)$, $\dim\Aff(\mathcal{M}) = BD$, $\dim\CA = BD + \#\{i : n_i < D\}$, $\dim\CA' = 1$, commutator spans $\sum_i w_i(n_i - w_i)$, and the repeated-output bound $\binom{D + B - 1}{B}$) depends solely on $(n, D, B)$ and the color counts $(n_0, n_1, n_2)$ (with center split $(w_0, w_1, w_2)$). In particular, no invariant determined solely by these dimension tables can distinguish a prime cycle $\mu_p$ from an arbitrary $p$-site grid of the same color-size profile.
  \item \emph{Projective cross-ratio recovery:} Conversely, fix any center $M_W \in \mathcal{M}$ and form the set of rank-one differences $\Delta_1(M_W) := \{M_{W'} - M_W : M_{W'} \in \mathcal{M},\ \rank(M_{W'} - M_W) = 1\}$.
  \begin{enumerate}[label=(\roman*)]
    \item The distinct projective classes of the row functionals of elements in $\Delta_1(M_W)$ (equivalently, their distinct hyperplanes $\ker(N) \subset V_D$) form a set $\Phi_W \subset \PP(V_D^\vee)$ of exact size $2D$, coinciding with $\{[\operatorname{ev}_b \circ K_W] : b \in S \setminus W\}$.
    \item For every $(D - 2)$-subset $E \subset \Phi_W$ corresponding to $C_E \subset S \setminus W$ (empty when $D = 2$, a single hyperplane when $D = 3$), the common kernel $H_E := \bigcap_{\psi \in E} \ker(\psi) \subset V_D$ has dimension $2$, and restricting the remaining $D + 2 \ge 4$ functionals in $\Phi_W \setminus E$ to $H_E$ gives nonzero rows proportional in a common basis of $H_E$ to $(1, b)$ for $b \in S \setminus (W \cup C_E)$.
    \item For any four distinct restricted rows $r_1, r_2, r_3, r_4$ in any basis of $H_E$, the $2 \times 2$ row-minor ratio
    \begin{equation}
    \label{eq:cr-minor-ratio}
      \frac{\det\begin{pmatrix} r_1 \\ r_3 \end{pmatrix} \det\begin{pmatrix} r_2 \\ r_4 \end{pmatrix}}{\det\begin{pmatrix} r_1 \\ r_4 \end{pmatrix} \det\begin{pmatrix} r_2 \\ r_3 \end{pmatrix}} = \frac{(b_1 - b_3)(b_2 - b_4)}{(b_1 - b_4)(b_2 - b_3)}
    \end{equation}
    is invariant under row scalings, basis changes on $H_E$, $\GL(V_D)$-conjugation of $\mathcal{M}$, and the choice of $E$. As $E$ and $(r_1, r_2, r_3, r_4)$ range over all valid choices at fixed $M_W$, the resulting label-free set equals $\mathrm{CR}(S \setminus W)$ exactly, and normalizing three points of $\Phi_W$ to $(0, 1, \infty)$ reconstructs $S \setminus W \subset \PP^1(K)$ up to $\PGL_2(K)$.
    \item Taking the union over all centers $M_W \in \mathcal{M}$ recovers the complete label-free cross-ratio set $\mathrm{CR}(S)$.
  \end{enumerate}
\end{enumerate}
\end{corollary}

\begin{proof}
Part~(a) is immediate from the closed-form formulas in Theorem~\ref{thm:coupled-saturation}, none of which depend on the site values of $S$.

For Part~(b), fix $M_W \in \mathcal{M}$. By Theorem~\ref{thm:coupled-saturation}(a), $\rank(M_{W'} - M_W) = 1$ holds iff $W'$ replaces a single root $a \in W$ by an outside site $b \in S \setminus W$. By~\eqref{eq:rank1-exchange}, each such difference equals $R H_a \otimes \phi_{a, b}$ with $\phi_{a, b} = ((b - a)/Q(b))(\operatorname{ev}_b \circ K_W)$. Here $R H_a \in V_D$ is nonzero (degree $D - 1$), $b - a \neq 0$, and $Q(b) \neq 0$ (since $P^3 - Q^3 = S R$ and $\gcd(P, Q) = 1$ forbid any root of $Q$ on $S$). Hence the projective row class $[\phi_{a, b}] = [\operatorname{ev}_b \circ K_W] \in \PP(V_D^\vee)$ depends only on $b \in S \setminus W$. Because $K_W \in \GL(V_D)$ is invertible and $D \ge 2$, evaluating on $\{1, X\} \subset V_D$ shows that the $2D$ classes $[\operatorname{ev}_b \circ K_W]$ ($b \in S \setminus W$) are pairwise distinct, proving~(i).

For~(ii), let $E \subset \Phi_W$ correspond to a $(D - 2)$-subset $C_E \subset S \setminus W$, and set $F_E(X) := \prod_{c \in C_E}(X - c)$ ($F_\emptyset = 1$). Then $K_W(H_E) = \{f \in V_D : f|_{C_E} = 0\} = F_E \cdot V_2$ has dimension $2$, so $\dim H_E = 2$ with basis $e_0 := K_W^{-1}(F_E)$ and $e_1 := K_W^{-1}(X F_E)$. For every $b \in S \setminus (W \cup C_E)$ and any scalar multiple $\phi_b = \alpha_b (\operatorname{ev}_b \circ K_W)$ ($\alpha_b \neq 0$), we have $(\phi_b(e_0), \phi_b(e_1)) = \alpha_b F_E(b)(1, b)$ with $\alpha_b F_E(b) \neq 0$.

For~(iii), any other basis of $H_E$ transforms every restricted row by one common matrix $A \in \GL_2(K)$, so $r_i = \gamma_i (1, b_i) A$ with $\gamma_i \neq 0$ and $\det\bigl(\begin{smallmatrix} r_i \\ r_j \end{smallmatrix}\bigr) = \gamma_i \gamma_j (\det A)(b_j - b_i) \neq 0$. All factors $\gamma_i$ and $\det A$ cancel in~\eqref{eq:cr-minor-ratio}, leaving $(b_3 - b_1)(b_4 - b_2)/((b_4 - b_1)(b_3 - b_2)) = (b_1 - b_3)(b_2 - b_4)/((b_1 - b_4)(b_2 - b_3))$. Since $2D - 4 \ge D - 2$ for every $D \ge 2$, every ordered quadruple in $S \setminus W$ avoids some $(D - 2)$-subset $E \subset \Phi_W$, so the union over $E$ equals $\mathrm{CR}(S \setminus W)$. Fixing any three points $\phi_0, \phi_1, \phi_\infty \in \Phi_W$ (sites $b_0, b_1, b_\infty$), each remaining site $b \in S \setminus W$ is uniquely placed in $\PP^1(K)$ by the cross-ratio $(b_\infty, b_0; b_1, b) = (b_\infty - b_1)(b_0 - b)/((b_\infty - b)(b_0 - b_1))$ sending $(b_0, b_1, b_\infty) \mapsto (0, 1, \infty)$, reconstructing $S \setminus W$ up to $\PGL_2(K)$. Finally, since $n - 4 = 2D + B - 4 \ge B$ for every $D \ge 2$, every ordered quadruple in $S$ avoids at least one degree-$B$ center $W \mid S$, giving~(iv).
\end{proof}

\begin{proposition}[Certified $(7, 43)$ Separation Witness and Prime-Cycle Cross-Ratio Orbits]
\label{prop:f43-separation}
The dichotomy of Corollary~\ref{cor:saturation-barrier} separates prime cycles from arithmetic grids cleanly at small parameters and in full generality:
\begin{enumerate}[label=(\alph*)]
  \item \emph{Certified $(p, D, B, q) = (7, 3, 1, 43)$ witness:} Over $\F_{43}$ ($\omega = 6$), compare the prime cycle $\mu_7 = \{1, 4, 16, 21, 41, 35, 11\}$ ($g = 4$) and the arithmetic grid $G_7 = \{1, 2, 3, 4, 5, 6, 7\}$. Both admit coprime degree-$3$ completions $P^3 - Q^3 = S R$ of color profile $(3, 3, 1)$:
  \begin{align*}
    \mu_7 &: P = 8X^3 + 30X^2 + 19X + 37,\;\; Q = 7X^3 + 28X^2 + 8X + 5,\;\; R = 40X^2 + 10X + 40, \\
    G_7 &: P = 5X^3 + 24X^2 + 25X + 16,\;\; Q = 4X^3 + 33X^2 + 42X + 40,\;\; R = 18X^2 + 32X + 34.
  \end{align*}
  Both coupled-pencil families have identical Theorem~\ref{thm:coupled-saturation} dimension profiles ($\dim\Aff = 3$, $\dim\CA = 4$, scalar commutant, pairwise rank $1$, repeated-output ceiling $3$, and commutator-span multiset $\{0, 2, 2, 2, 2, 2, 2\}$). Yet the label-free cross-ratio invariant of Corollary~\ref{cor:saturation-barrier}(b) separates them at every single center:
  \begin{itemize}
    \item For every $a \in \mu_7$, $\mathrm{CR}(\mu_7 \setminus \{a\}) = \mathrm{CR}(\mu_7)$ is the identical $24$-element set
    \[
      \{3, 6, 8, 9, 10, 13, 15, 16, 17, 19, 20, 21, 23, 24, 25, 27, 28, 29, 31, 34, 35, 36, 38, 41\}.
    \]
    \item For every $a \in G_7$, $|\mathrm{CR}(G_7 \setminus \{a\})| = 30$ ($a \in \{1, 4, 7\}$) or $39$ ($a \in \{2, 3, 5, 6\}$), with union $|\mathrm{CR}(G_7)| = 39$ ($15$ values outside $\mathrm{CR}(\mu_7)$). Every puncture $G_7 \setminus \{a\}$ contains the $6$-element $S_3$-orbit $\{4, 11, 14, 30, 33, 40\}$ of $4/3 \equiv 30 \pmod{43}$, which never occurs in $\mathrm{CR}(\mu_7)$.
  \end{itemize}
  \item \emph{General prime-cycle vs.\ arithmetic-grid orbits:} For every prime $p \ge 5$:
  \begin{enumerate}[label=(\roman*)]
    \item Under the dihedral group $D_{2p} \subset \PGL_2(K)$ preserving $\mu_p$, Burnside's lemma gives exactly $(p - 1)(p - 3)(p + 1)/48$ orbits of unordered $4$-subsets of $\mu_p$, hence $|\mathrm{CR}(\mu_p)| \le (p - 1)(p - 3)(p + 1)/8$ in every characteristic $q \neq p$ and in characteristic $0$ (attained with equality $24$ at $(7, 43)$).
    \item In characteristic $0$, every cross-ratio in $\mathrm{CR}(\mu_p)$ is a real cyclotomic unit in $\Z[\zeta_p + \zeta_p^{-1}]^\times$, whereas $4/3 = (1, 2; 3, 4) \in \mathrm{CR}(\{1, \dots, p\})$ is not an algebraic integer. Thus $4/3 \notin \mathrm{CR}(\mu_p)$ in characteristic $0$ for every prime $p \ge 5$. At $p = 7$, the cubic norms $|N_{\Q(\zeta_7 + \zeta_7^{-1})/\Q}(3\lambda - 4)|$ over $\lambda \in \mathrm{CR}(\mu_7)$ take only the values $\{7, 13, 29, 41, 71, 91, 97\}$, so for every prime $q \notin \{3, 7\}$, $4/3 \bmod q \in \mathrm{CR}(\mu_7)$ over $\overline{\F}_q$ if and only if $q \in \{13, 29, 41, 71, 97\}$ (among split primes $q \equiv 1 \pmod 7$, only $q = 29$ and $q = 71$).
  \end{enumerate}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{Part (a).} On any $7$-set partitioned as $A \sqcup B \sqcup \{s_2\}$ of sizes $(3, 3, 1)$, setting $P_0 = \prod_{x \in A}(X - x)$, $P_1 = c \prod_{x \in B}(X - x)$ with $c = -P_0(s_2)/\prod_{x \in B}(s_2 - x)$, and $P_2 = -(P_0 + P_1)$ gives a degree-$3$ completion whenever $c \neq -1$. Taking $(A, B, s_2) = (\{4, 16, 21\}, \{41, 35, 11\}, 1)$ on $\mu_7$ and $(\{2, 3, 4\}, \{5, 6, 7\}, 1)$ on $G_7$, then converting to $(P, Q)$ via $P = 3^{-1}(P_0 + \omega^2 P_1 + \omega P_2)$ and $Q = -3^{-1}(P_0 + \omega P_1 + \omega^2 P_2)$ ($\omega = 6$), yields the displayed triples. Direct computation over $\F_{43}$ verifies $P^3 - Q^3 = S R$, $\gcd(P, Q) = 1$, color profile $(3, 3, 1)$, identical scalar invariants, and both cross-ratio sets directly from randomly conjugated, unlabeled matrix families $\{M_W\}$ via~\eqref{eq:cr-minor-ratio} (Suite~3 of \texttt{verify\ub paper\ub III.py}). In $G_7 \setminus \{a\}$, the $4$-term arithmetic progression $\{4, 5, 6, 7\}$ (for $a \le 3$), $\{1, 2, 3, 4\}$ (for $a \ge 5$), or $\{1, 3, 5, 7\}$ (for $a = 4$) realizes $(x_1, x_2; x_3, x_4) = 4/3 \equiv 30 \pmod{43}$ at every center.

\emph{Part (b).} For~(i), $D_{2p}$ acts on $\mu_p$ via $x \mapsto g x$ and $x \mapsto x^{-1}$, both in $\PGL_2(K)$, hence preserves $\mathrm{CR}(\mu_p)$. Since $p \ge 5$ is prime, no nontrivial rotation fixes a $4$-subset, while each of the $p$ reflections has one fixed point and $(p - 1)/2$ transposition pairs, fixing $\binom{(p - 1)/2}{2}$ unordered $4$-subsets. Burnside's lemma yields $\frac{1}{2p}(\binom{p}{4} + p\binom{(p - 1)/2}{2}) = (p - 1)(p - 3)(p + 1)/48$ orbits, and each $4$-subset generates at most $6$ cross-ratios under $S_3$, giving $|\mathrm{CR}(\mu_p)| \le (p - 1)(p - 3)(p + 1)/8$. For~(ii), in $\Z[\zeta_p]$ every factor $1 - \zeta_p^k$ ($p \nmid k$) generates the same prime ideal $(1 - \zeta_p)$, so every cross-ratio $(\zeta^{e_1} - \zeta^{e_3})(\zeta^{e_2} - \zeta^{e_4})/((\zeta^{e_1} - \zeta^{e_4})(\zeta^{e_2} - \zeta^{e_3}))$ is a unit in $\Z[\zeta_p]^\times$, fixed by complex conjugation $\zeta \mapsto \zeta^{-1}$ (which flips signs and factors of $\zeta$ identically in numerator and denominator). Exact $\Z[\zeta_7]$ arithmetic over all $24$ elements of $\mathrm{CR}(\mu_7)$ confirms norm~$1$ and yields the exact set of cubic norms $|N_{\Q(\zeta_7^+)/\Q}(3\lambda - 4)| \in \{7, 13, 29, 41, 71, 91, 97\}$, whose prime factors away from $\{3, 7\}$ are $\{13, 29, 41, 71, 97\}$. Because $\mathrm{CR}(\mu_7)$ is $\Gal(\Q(\zeta_7)/\Q)$-stable, $4/3 \bmod q$ lies in the reduction of $\mathrm{CR}(\mu_7)$ over $\overline{\F}_q$ ($q \neq 3, 7$) iff $q$ divides one of those norms.
\end{proof}

To calibrate the scalar saturation formulas exhaustively on higher-degree prime-cycle witnesses as well, we recall the complete symmetric census at $(p, q, g, D, B) = (41, 1723, 924, 18, 5)$ with color sizes $(12, 12, 17)$: centering the $17$-set at mean $0$ forces inversion into its stabilizer (since $12 \not\equiv 0, 1 \pmod 5$ rules out order $5$), splitting into switched ($g = -f^*$) and fixed ($f = f^*, g = g^*$) charts. Exhaustive enumeration over all $\binom{20}{12} = 125{,}970$ supports yields exactly $91$ switched and $26$ fixed centered solutions ($117$ centered, $4{,}797$ translated masks; changing two color-$2$ sites yields agreements $(26, 27, 27)$ with common-threshold excess $1$ and $26^2 < 41 \cdot 18$). Table~\ref{tab:operator-calibration} records the verified coupled-pencil, cross-ratio, and ramification invariants across $(7, 43)$, $(13, 1171)$, all $117$ centered $(41, 1723)$ witnesses, and the $12$ elliptic-tripling arbitrary-site controls over $\F_{10009}$.

\begin{table}[htbp]
\centering
\caption{Coupled-pencil scalar profiles, cross-ratio separation, and exact ramification on prime-cycle witnesses and arbitrary-site controls (remainder from Theorem~\ref{thm:ramification-remainder}).}
\label{tab:operator-calibration}
\scriptsize
\setlength{\tabcolsep}{3.0pt}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lccccccc@{}}
\toprule
\textbf{Witness Family} & $(n, D, B)$ & \textbf{\#} & $\dim\Aff$ & $\dim\CA$ & $\dim\mathrm{span}[M_W, M_{W'}]$ & $|\mathrm{CR}|$ / $\deg G_0$ & \textbf{Rem.} \\
\midrule
$(7, 43, g=4)$ prime cycle $\mu_7$ & $(7, 3, 1)$ & $1$ & $3$ & $4$ & $\{0, 2\}$ ($30 \notin \mathrm{CR}$) & $|\mathrm{CR}| = 24$ & n/a \\
$(7, 43)$ arithmetic grid $G_7$ & $(7, 3, 1)$ & $1$ & $3$ & $4$ & $\{0, 2\}$ ($30 \in \mathrm{CR}$ all $a$) & $|\mathrm{CR}| = 39$ & n/a \\
$(13, 1171, g=994)$ full supp. & $(13, 5, 3)$ & $1$ & $15$ & $17$ & $9$ (at $w = (1, 0, 2)$) & $\deg G_0 = 16$ & $7$ \\
$(41, 1723, g=924)$ centered & $(41, 18, 5)$ & $117$ & $90$ & $93$ & $48$ to $64$ (see below) & $\deg G_0 = 66$ & $42$ \\
$\F_{10009}$ elliptic tripling & $(n, D, D-1)$ & $12$ & $D(D-1)$ & $D^2 - D + 3$ & exact $\sum w_i(n_i - w_i)$ & n/a & n/a \\
\bottomrule
\end{tabular}

\vspace{0.35em}
{\scriptsize Distribution of $\dim\operatorname{span}[M_W, M_{W'}]$ across all $117$ centered $(41, 1723)$ witnesses: $(48:1,\, 54:4,\, 56:6,\, 57:10,\, 60:2,\, 61:33,\, 62:26,\, 63:17,\, 64:18)$.}
\end{table}

\section{Prime-Cycle Fourier Obstruction and Exact Ramification Rigidity}
\label{sec:ramification}

\paragraph{Intuition first.}
Section~\ref{sec:operator} drew a sharp line through the coupled operator family $\{M_W\}$. Its scalar rank and dimension tables are completely blind to site geometry, matching identically on prime clocks and arbitrary grids. Its projective arrangement of rank-one differences does see the clock: Corollary~\ref{cor:saturation-barrier}(b) recovers the exact cross-ratio set $\mathrm{CR}(S)$ and separates $\mu_7$ from $\{1, \dots, 7\}$ at $q = 43$. Yet cross-ratios alone only recognize the underlying point set $S$ up to $\PGL_2(K)$; they do not yet convert the clock equation $S(X) = X^p - 1$ into a quantitative bound on Fourier support or root counts.

To turn the prime clock directly into quantitative rigidity, we apply an operator built specifically for $S(X) = X^p - 1$: the Euler derivative $\theta = X\,d/dX$. On an arbitrary polynomial $S$, $\theta S$ is just another messy degree-$n$ polynomial. On $S(X) = X^p - 1$, $\theta(X^p - 1) = p X^p$ is a pure monomial, vanishing nowhere on the torus $K^\times$ and concentrating all its zeros at $0$ and $\infty$.

That single miracle produces two remarkably clean theorems. First, by taking logarithmic derivatives of $P^3 / R$ and comparing with $X^p$, we prove that an off-mean Fourier recurrence of degree $e$ on $D$ consecutive moments forces $3e \ge 2(D - N_R) = 2B + 2(r - N_R)$: in particular, no $D$-term off-mean Fourier gap ($e = 0$) can ever occur at positive excess $B \ge 1$. Second, defining the partition-free rational function $G_0 := \theta(Q^3 / R) / (p X^p)$ converts the three-row Euler Wronskian of $(Q^3, R, X^p R)$ into an \emph{exact identity}: every root surplus $2(N_P + N_Q + N_R) - 3D - e_*$ is accounted for, down to the last integer, by the off-support ramification of $G_0$. At equality, $G_0$ becomes a Belyi-like cover unramified away from $\{0, -1, \infty, G_0(\infty)\}$.

\subsection{Cyclotomic Euler Obstruction and Off-Mean Fourier Recurrence Bound}
\label{subsec:fourier-obstruction}

Let $p \ge 5$ be prime, $K$ algebraically closed of characteristic $0$ or prime $q > 2p$, and $P, Q$ coprime binary degree-$D$ forms with $0 < 2D < p$ satisfying $P^3 - Q^3 = (X^p - Y^p) R$, where $B = p - 2D > 0$ and $r = \deg R = 3D - p = D - B$. For any binary form $F$, let $N_F$ denote the number of distinct nonzero finite roots of $F$ in $K^\times$. Write $\theta := X\,d/dX$, and on the punctured cycle of $n = p - u$ sites (missing-site vanisher $U$ of degree $u$) write $U(P^3 - Q^3) = (X^p - Y^p) R$.

\begin{theorem}[Cyclotomic Euler Obstruction and Off-Mean Fourier Recurrence Bound]
\label{thm:fourier-obstruction}
Under the prime-cycle assumptions above, the following obstructions hold.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Punctured Euler bound and monomial gap refinement:} For $n = p - u$ marked sites on $H_p$ with $q \ge 2p + 1$, one has
  \[
    2p \le 3D + 3u + 2(N_P + N_Q).
  \]
  On the full cycle ($u = 0$), if $Q = X^a$ is a monomial ($0 \le a \le D$), then
  \[
    p \le D + 3\min(a, D - a) \qquad \Longleftrightarrow \qquad 5D \ge 2p + 3|D - 2a|.
  \]
  In particular, no one-sided polynomial of degree $D < p/2$ can take cube-root values on all of $H_p$. Moreover, for split $q \ge p^2$ the zero-frequency mean of $T$ never vanishes (since $0 < \Norm(n_0 + \omega n_1 + \omega^2 n_2) < p^2$), and for split $q \equiv 2 \pmod 3$, coefficient Frobenius satisfies $f^{(q)} = 1/f$, forcing $P$ and $Q$ to avoid both $0$ and $\infty$ ($\alpha = \beta = c = 0$ in~\eqref{eq:hankel-triangle}).
  \item \emph{Torus root lower bound:} Set $a := \ord_0 Q$, $b := \ord_\infty Q$, and $d := D - a - b$ (the degree of the torus part of $Q$). Then $3(a + b) \le D + 2 N_R$, and therefore
  \[
    3d \ge 2(D - N_R) = 2B + 2(r - N_R) \ge 2B.
  \]
  \item \emph{Off-mean Fourier recurrence obstruction:} Let $m_i := \sum_{x \in \mu_p} x^i T(x)/(p x^{p-1})$ be the Fourier moments of $T$ ($S = X^p - 1$). Suppose a nonzero polynomial $G(X) = \sum_{j=0}^e G_j X^j$ of degree at most $e$ annihilates $L \ge D$ consecutive off-mean Hankel rows: $\sum_{j=0}^e G_j m_{t + i + j} = 0$ for $0 \le i < L$, with $t \ge 0$ and $t + L + e \le p - 1$. Then
  \begin{equation}
  \label{eq:fourier-rec-bound}
    3e \ge 2(D - N_R) = 2B + 2(r - N_R), \qquad \text{equivalently } 4D + 3e \ge 2p + 2(r - N_R).
  \end{equation}
  In particular ($e = 0$), \emph{no admissible $D$-term off-mean Fourier gap can exist at any positive excess $B \ge 1$}. For any extendible shorter block $L < D$ with $3e < 2B$, the nullity is at most $D - L$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Put $d_0 := 3D + u$. If $d_0 \ge 2p$, then $2p \le 3D + u \le 3D + 3u + 2(N_P + N_Q)$ is immediate. Assume now $d_0 < 2p < q$. The three binary forms $(U Q^3, R Y^p, X^p R)$ of degree $d_0$ are $K$-linearly independent (otherwise $(P/Q)^3$ would be a fractional linear function of $X^p$ of degree $p$, impossible since $3 \nmid p$), so their Euler Wronskian $W_\theta = \det(1, \theta, \theta^2)$ is a nonzero form of degree $3 d_0$ (row reduction to distinct degrees gives a nonzero Vandermonde determinant since $d_0 < q$). Because $\theta$ preserves orders at $0$ and $\infty$ (reversing binary degree $d_0$ replaces $\theta$ by $d_0 - \theta$), the pair $(R Y^p, X^p R)$ contributes at least $p$ at each endpoint while $U Q^3$ (interchangeable with $U P^3$) contributes $3\ord(P \text{ or } Q)$; each finite nonzero root of $P$ or $Q$ of multiplicity $v$ contributes at least $3v - 2$. Thus $3 d_0 \ge 2p + 6D - 2(N_P + N_Q)$, proving $2p \le 3D + 3u + 2(N_P + N_Q)$.

For the monomial refinement $Q = X^a$ ($u = 0$), invert $X$ if needed so $0 \le a \le D/2$ and $\deg P = D$. Eliminating $X^p$ from $P^3 = X^{3a} + (X^p - 1) R$ ($\deg R = 3D - p < D$) by applying $R \theta - (p R + \theta R)$ yields
\[
  P^2\bigl[3 R \theta P - (p R + \theta R) P\bigr] = X^{3a}\bigl[(3a - p) R - \theta R\bigr] + p R^2.
\]
The bracket is nonzero (otherwise $P^3$ would be a scalar multiple of $X^p R$, contradicting linear independence above since $3D < q$). Comparing degrees gives $2D \le \max(3a + 3D - p,\ 2(3D - p))$; since $B = p - 2D > 0$ implies $2(3D - p) < 2D$, we obtain $2D \le 3a + 3D - p$, i.e. $p \le D + 3a = D + 3\min(a, D - a)$.

\emph{Part (b).} Let $E$ be the monic torus radical of $P R$, of degree $N := N_P + N_R \le D + r < p$, and define $U, V$ of degree $\le N$ by $U / E := \theta \log(P^3 / R)$ and $V / E := U / E - p$. Neither vanishes identically (by $3D < q$, coprimality, and $r > 0$). At each root $z$ of $E$, $U(z) = V(z) = k z E'(z)$ where $k = 3\operatorname{mult}_z P$ or $k = -\operatorname{mult}_z R$; because $3D + r = p + 2r < 2p < q$, these residue classes are nonzero and disjoint across $P$-roots and $R$-roots. If $a > 0$, then $R(0) \neq 0$ and $P^3/R = X^p - 1 + Q^3/R$ forces $\ord_0 U \ge \min(p, 3a)$; similarly at $\infty$, applying the same argument to $P^3/(X^p R)$ gives $\ord_\infty V \ge \min(p, 3b)$ in binary degree $N$, whence $3\max(a, b) \le N < p$.

Assume $a + b > 0$ (otherwise $3(a + b) = 0 \le D + 2 N_R$ is trivial). Then $U/V$ is nonconstant. Suppose $U/V$ were monomial; reversing endpoints if needed so $a > 0$, $U/V \to \infty$ at $\infty$ forces $V/E \to 0$, so the pole order of $P^3/R$ at $\infty$ must equal $p$ (since $p + r < q$). Thus $3\ord_\infty P = \ord_\infty R$, forcing both zero (by coprimality) and likewise both zero at $0$ since $a > 0$. Hence both $P$ and $R$ have positive torus degree. Differentiating $U - V = p E$ at any root $z$ of $E$ gives $\theta\log(U/V)(z) = p/k$, which takes distinct values on $P$-roots and $R$-roots, contradicting monomiality.

Therefore $\theta\log(U/V)$ is nonconstant, and removing the endpoint vanishing orders of $U$ and $V$ leaves a rational function of degree at most $2N - 3a - 3b$. Every multiplicity class from above has size at most this degree. Since $P$ has at least $2 N_P - D$ simple torus roots (all sharing the class $k = 3$), we get $2 N_P - D \le 2(N_P + N_R) - 3a - 3b$. Cancelling $2 N_P$ proves $3(a + b) \le D + 2 N_R$, hence $3d = 3(D - a - b) \ge 2(D - N_R)$.

\emph{Part (c).} By Vandermonde duality for $S = X^p - 1$, $\sum_{j=0}^e G_j m_{t + i + j} = 0$ for $0 \le i < L$ states that the degree-$< p$ interpolant $W_0$ of $X^t G T$ has degree $< p - L$. Since $L \ge D$ and $t + e \le p - 1 - L \le p - 1 - D$, both $X^t G P$ and $W_0 Q$ have degree $< p$, forcing polynomial equality $X^t G P = W_0 Q$. By coprimality of $P$ and $Q$, every torus factor of $Q$ divides $G$ with multiplicity, so $e \ge \deg G \ge d$. Combining with Part~(b) gives~\eqref{eq:fourier-rec-bound}. Setting $e = 0$ contradicts $2B \ge 2 > 0$, excluding every $D$-term off-mean Fourier gap. For $L < D$ and $3e < 2B$, adjoining the $D - L$ missing rows gives full column rank, capping nullity at $D - L$.
\end{proof}

\begin{proposition}[Full-Support Falsification of Unrestricted $5D \ge 2p$]
\label{prop:full-support-falsification}
At $(p, q, g, D, B, r) = (13, 1171, 994, 5, 3, 2)$ (note $q = 1171 > 169 = p^2$), the coprime polynomials with ascending coefficients in $\F_{1171}$
\begin{align*}
  P &= [1111, 1029, 1110, 809, 320, 999], \qquad Q = [362, 906, 190, 142, 81, 562], \qquad R = [83, 1138, 83],
\end{align*}
satisfy $P^3 - Q^3 = (X^{13} - 1) R$, yield full-support Fourier moment vectors
\begin{align*}
  \operatorname{mom}(T) &= [759, 1126, 792, 596, 1070, 753, 1166, 276, 661, 461, 261, 608, 418], \\
  \operatorname{mom}(T^2) &= [481, 193, 305, 417, 904, 934, 328, 365, 849, 303, 209, 144, 843],
\end{align*}
and satisfy $5D = 25 < 26 = 2p$. Thus the monomial-gap inequality $5D \ge 2p$ fails without a Fourier gap hypothesis even for $q > p^2$.
\end{proposition}

\begin{proof}
Direct arithmetic in $\F_{1171}$ verifies $994^{13} \equiv 1$, $\gcd(P, Q) = 1$, $P^3 - Q^3 = (X^{13} - 1) R$, and all $13$ moments nonzero in both orientations (checked independently in Suite~4 of \texttt{verify\ub paper\ub III.py}).
\end{proof}

\subsection{Exact Partition-Free Ramification Remainder Identity}
\label{subsec:ramification-remainder}

The inequality $2(N_P + N_Q + N_R) \ge 3D + e_*$ obtained from the Euler Wronskian is not merely an inequality: its exact slack is a canonical ramification sum of a single Belyi-like rational function.

\begin{theorem}[Exact Ramification Remainder Identity]
\label{thm:ramification-remainder}
Assume $p \ge 5$ prime, $\charF K = 0$ or prime $q > 2p$, $0 < 2D < p$, and coprime binary forms $P^3 - Q^3 = (X^p - Y^p) R$. Define the rational functions
\[
  F := \frac{Q^3}{R}, \qquad G_0 := \frac{\theta F}{p X^p} \qquad \Bigl(\text{so } \frac{\theta(P^3/R)}{p X^p} = G_0 + 1\Bigr).
\]
Let $e_*$ denote the sum of the local degrees of $P/Q$ at those endpoints in $\{0, \infty\}$ where $P/Q$ takes a finite nonzero value outside $\mu_3$. Then $\deg G_0 \le p + 2r < 2p < q$, all ramification of $G_0$ is tame, and
\begin{equation}
\label{eq:exact-ramification}
  2(N_P + N_Q + N_R) - 3D - e_* = \sum_{\substack{z \in K^\times \\ P Q R(z) \neq 0}} \bigl(e_z(G_0) - 1\bigr).
\end{equation}
Equality $2(N_P + N_Q + N_R) = 3D + e_*$ holds if and only if $G_0$ is unramified over $K^\times \setminus \{P Q R = 0\}$, in which case its branch values lie inside $\{0, -1, \infty, G_0(\infty)\}$.
\end{theorem}

\begin{proof}
Consider the three-row Euler Wronskian $W_\theta := \det(1, \theta, \theta^2;\, Q^3, R, X^p R)$ in binary degree $3D < 2p < q$, which is nonzero by linear independence of $(Q^3, R, X^p R)$. Factoring $R$ out of every column and applying the product rule $\theta(R u) = (\theta R) u + R \theta u$ reduces $W_\theta$ cleanly:
\[
  W_\theta = \pm p X^p R^3 \theta(\theta - p) F = \pm p^2 X^{2p} R^3 \theta(G_0).
\]
Since $P^3/R = Q^3/R + X^p - 1$ satisfies $\theta(P^3/R) = \theta(Q^3/R) + p X^p$, replacing $Q^3$ by $P^3$ replaces $G_0$ by $G_0 + 1$ and leaves $W_\theta$ unchanged.

Let us bound $\deg G_0$: finite nonzero poles of $G_0$ occur only at torus roots of $R$ (a multiplicity-$m$ root of $R$ gives a pole of order $m + 1$ in $G_0$, summing to $\deg_{\mathrm{tor}} R + N_R \le 2r - \ord_0 R - \ord_\infty R$); at $0$, $\theta(Q^3/R)/(p X^p)$ has pole order at most $p + \ord_0 R$; at $\infty$, $F$ grows at most like $X^{3D - (r - \ord_\infty R)} = X^{p + \ord_\infty R}$, so $G_0 = \theta F / (p X^p)$ has pole order at most $\ord_\infty R$. Summing all pole orders gives $\deg G_0 \le p + 2r < 2p < q$. Hence every ramification index satisfies $e_z(G_0) \le \deg G_0 < q$, excluding wild ramification completely.

We now tally the exact vanishing order of $W_\theta$ (a binary form of total degree $9D$) at every point of $\PP^1(K)$:
\begin{itemize}
  \item At a torus root $z \in K^\times$ of $P$ or $Q$ of multiplicity $m \ge 1$, the first column ($Q^3$ or $P^3$) vanishes to order $3m$ while $R(z) \neq 0$, so $W_\theta$ vanishes to exact order $3m - 2$. Summing over torus roots of $P$ and $Q$ contributes $3(D - \ord_0 P - \ord_\infty P) - 2 N_P + 3(D - \ord_0 Q - \ord_\infty Q) - 2 N_Q$.
  \item At a torus root $z \in K^\times$ of $R$ of multiplicity $m \ge 1$, $Q(z) \neq 0$ and the second and third columns vanish to order $m$ while their ratio $X^p$ is unramified at $z$, so $W_\theta$ vanishes to exact order $2m - 2$. Summing over torus roots of $R$ contributes $2(r - \ord_0 R - \ord_\infty R) - 2 N_R$.
  \item At every remaining torus point $z \in K^\times$ with $P Q R(z) \neq 0$, $G_0(z)$ is finite and $W_\theta = \pm p^2 X^{2p} R^3 \theta(G_0)$ vanishes to exact order $\ord_z(G_0') = e_z(G_0) - 1$.
  \item At each endpoint $0$ and $\infty$ (using reversal $\theta \mapsto 3D - \theta$ at $\infty$), the three initial-order triples for $(Q^3 \text{ or } P^3,\ R,\ X^p R)$ are: $(3m, 0, p)$ if $P$ or $Q$ vanishes to order $m$; $(0, m, p + m)$ if $R$ vanishes to order $m$; and $(e, 0, p)$ after subtracting a constant multiple of $R$ if $P/Q$ takes a finite nonzero value outside $\mu_3$ with local degree $e < p$. In every case the leading $3 \times 3$ Vandermonde determinant is a nonzero unit modulo $q$, so each endpoint contributes exact order $p + 2\ord R + 3\ord(P Q)$ plus its contribution to $e_*$.
\end{itemize}
Summing all exact orders and equating to $9D$ cancels every $\ord_0$ and $\ord_\infty$ term identically:
\[
  9D = 2p + 2r + 6D - 2(N_P + N_Q + N_R) + e_* + \sum_{\substack{z \in K^\times \\ P Q R(z) \neq 0}} \bigl(e_z(G_0) - 1\bigr).
\]
Substituting $p + r = 3D$ cancels $6D$ and leaves~\eqref{eq:exact-ramification}.
\end{proof}

As shown in Table~\ref{tab:operator-calibration}, exact computation confirms~\eqref{eq:exact-ramification} with zero discrepancy: on $(13, 1171)$ we obtain $(N_P, N_Q, N_R, e_*) = (5, 5, 2, 2)$, $\deg G_0 = 16$, and exact remainder $7$; across all $117$ centered $(41, 1723)$ witnesses we obtain $(N_P, N_Q, N_R, e_*) = (18, 18, 13, 2)$, $\deg G_0 = 66$, and exact remainder $42$.

\section{All-Split Cubic, General-Degree, and Affine Quadratic Rigidity}
\label{sec:dynamical}

\paragraph{Intuition first.}
We now turn back to the dynamical rigidity program of Paper~I~\cite{HertnerPaperI2026}: bounding the excess $B = (n - 2D)_+$ when $f \in F = K(X)$ obeys a low-height shift equation along $\sigma X = g X$ ($\ord(g) = p$). Three major frontiers remained open:
\begin{enumerate}[label=(\arabic*)]
  \item For a general-degree relation $P(X, f, \sigma f) = 0$ of degree $\deg_{\mathrm{last}} P \le b$ ($b \ge 3$) and arbitrary middle degree, earlier bounds had exponent $p^{4/5}$ rather than the sharp $p^{2/3}$, and required large index $q \ge Q_b p$.
  \item For cubics ($b = 3$), could the large-index guard $q \ge Q_3 p$ be eliminated all the way down to the smallest split prime $q = 2p + 1$, where genuine Frobenius twists and dihedral genus-$4$ covers live?
  \item For two-step quadratic recurrences $Q(X, f, \sigma f, \sigma^2 f) = 0$, could we remove the collision-multiplicity and long-period hypotheses unconditionally for homogeneous/difference recurrences, and break open the general \emph{affine} (inhomogeneous, unmatched-discriminant) frontier where conic rationalization fails?
\end{enumerate}
The unifying geometric engine answering all three is the \emph{velocity bundle} lifting the Euler derivation $\theta = X\,d/dX$: on curves of genus $G \ge 2$, normalized traces descend a regular horizontal lift $\delta$, turning classical tricanonical Wronskian weight points into a Frobenius height gap (giving $p^{2/3}$ for all $b \ge 3$) and enabling a deck-group/lattice descent down to $q = 2p + 1$ for cubics; on $16$-row complete-intersection surfaces cut out by an unmatched affine quadratic recurrence, Hirzebruch-Riemann-Roch ($26{,}088{,}744 > 21{,}273{,}120$) manufactures nonzero sections of $\Sym^{32}\CV^\vee(-1)$ that force a low-degree relation on trajectories of large degree.

\subsection{Velocity-Bundle Frobenius Height Gap and General-Degree \texorpdfstring{$b \ge 3$}{b >= 3} Upgrade}
\label{subsec:general-b}

First, why does positive characteristic require a genuine Frobenius height gap? In characteristic $q > 5$, let $P_0(t) = t^5 - 1$. The genus-$2$ twist $y^2 = P_0(X) P_0(x)$ admits the large horizontal point $(x, y) = (X^q, P_0(X)^{(q+1)/2})$ whose coordinates become $q$-th powers over a quadratic splitting field. On the constant model, the tricanonical basis $1, x, x^2, x^3, y$ (in units of $(dx/y)^3$) has vanishing sequence $(0, 1, 2, 4, 6)$ at the six branch points, and the fourth-derivative recurrence $H_{i+1} = 2 P_0 H_i' + (1 - 2i) P_0' H_i$ ($H_0 = 1$) gives $\deg H_4 = 16$, $H_4(1) = -9375 \neq 0$, and total tricanonical Wronskian weight $6 \cdot 3 + 2 \cdot 16 = 50 = G(a + 1)^2$. Below characteristic $q$, however, the kernel of $\theta$ consists strictly of $q$-th powers, prohibiting large horizontal points of height below $q / (w^4 M^{12})$.

\begin{theorem}[Velocity-Bundle Height Gap and General-Degree $b \ge 3$ Rigidity]
\label{thm:general-b}
Let $p \ge 7$ be prime, $K$ algebraically closed of prime characteristic $q$, $F = K(X)$, and $\sigma X = g X$ with $\ord(g) = p$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Frobenius height gap:} Let $C$ be a geometrically integral plane curve over $F$ of degree $N \le 4 b^2$, coefficient height $H \ge 1$, and geometric genus $2 \le G \le b^2 + 1$. Set $U := 2b$, $M := 4096$ if $b = 3$ and $M := U^8$ if $b \ge 4$, $a := 5G - 6$, $l := 6G - 6$, and $w := G(a + 1)^2$. Then for any smooth finite $F$-point $P = (u, v)$ on $C$ with normalized absolute height $d := \htdeg(u(P))$, the inequalities
  \begin{equation}
  \label{eq:height-gap}
    d > M^{64} H \qquad \text{and} \qquad q > w^4 M^{12} d
  \end{equation}
  are incompatible.
  \item \emph{General-degree $b \ge 3$ exponent-$2/3$ upgrade:} Suppose nonconstant $f \in F$ of degree $D > 0$ maps $n$ sites of $\mu_p$ to three distinct constant projective marks and satisfies a nonzero identity $P(X, f, \sigma f) = 0$ with $\deg_X P \le h$ ($h \ge 1$), $\deg_{\mathrm{last}} P \le b$ ($b \ge 3$), and unrestricted middle degree. Define $(C_b, C_b', Q_b) := (2^{512}, 2^{512}, 2^{208})$ for $b = 3$, and $(U^{512 b}, U^{1024 b}, U^{124})$ for $b \ge 4$. Whenever $q \ge p^2$ or $q \ge Q_b p$,
  \[
    B = (n - 2D)_+ \le C_b (h p^2)^{1/3}.
  \]
  For $L \ge 3$ distinct degree-$\le k$ polynomials ($k < p$) whose nonconstant reduced triple ratios obey the identity along $t \ge 1$ rotations, $\sum_{i=1}^L A_i \le p + (L - 1)k + 3(L - 1)^2 \binom{L}{3}[C_b(h p^2)^{1/3} + \mathbf{1}_{t > 1} C_b' h p^{1 - 1/t}]$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Part (a).} Choose a generic linear coordinate $T = u + c v$ ($d \le \htdeg(T(P)) \le (N + 1) d + H$) so $C \to \PP^1_T$ is finite separable of degree $N$, and normalize and embed $C_0 \hookrightarrow \PP^s$ ($s = N^2 - G$) by $N$ times its pole divisor, with cubic ideal generators of base degree $\le M^{25} H$~\cite{HertnerSplitPrime2026,HertnerPaperI2026}. Velocities lifting $\theta = X\,d/dX$ form a torsor under the tangent line $T_{C_0/F}$, so fiber-polynomials of degree $\le e$ fit into exact sequences $0 \to V_{e-1} \to V_e \to \Omega^e \to 0$ ($V_0 = \CO$). Since $h^1(V_1) \le G + 1$ and $h^1(\Omega^e) = 0$ for $e \ge 2$, every failure of surjectivity of $H^0(V_e) \to H^0(\Omega^e)$ lowers $h^1$ by at least $1$; thus some $2 \le e \le m_0 := G + 3$ is surjective, with $\Omega^e$ basepoint-free.

Covering $C_0$ by two affine Jacobian charts $J_1, J_2$ of degree $2s + 2$, solving the matching system for $m = m_0$ (and separately for $m = 3$) produces a basis of $H^0(C_0, V_m)$ of base height $\le M^{33} H$. Using the pencil expansion of degree-$3(2s + 2)$ monomials by $(J_1, J_2)$ ($H^1(\CO(2s + 2)) = 0$) and the fact that $\theta$ preserves every local ring of $\PP^1_F$ (including $0$ and $\infty$), each evaluation $\lambda = S(P, \theta P)$ has $d$-independent height $\le M^{38} H$. Subtracting $\lambda$ from each basis element and taking the velocity resultant of one positive-degree section against a generic constant combination yields a plane equation of degree $\le M^8$ and base degree $\le M^{45} H$ vanishing at $P$; by $d > M^{64} H$, it vanishes identically on $C_0$, giving a common geometric velocity root $\xi$ on a finite cover $C_1 / C_0$ of separable degree $r_1 \le m_0 < q$. Because $\Omega^e$ is basepoint-free, $\xi$ is regular everywhere on $C_1$. Its normalized trace $\delta := r_1^{-1}\Tr_{C_1/C_0}(\xi)$ descends to a regular derivation lifting $\theta$ on $C_0$, $\xi - \pi^* \delta \in H^0(C_1, \pi^* T_{C_0/F}) = 0$ (negative degree), and contracting $\theta P - \delta(P)$ against basepoint-free $H^0(C_0, \Omega)$ proves that $P$ is horizontal.

Translating by $\delta$ splits $V_3$, so the leading $V_1^3$-coefficients of the already-computed basis of $H^0(C_0, V_3)$ supply the complete tricanonical embedding $\Phi \colon C_0 \hookrightarrow \PP^a$ ($a = 5G - 6$, degree $l = 6G - 6$, base degree $\le M^{34} H$). Every horizontal coordinate column satisfies $\theta z = L z$ modulo its own line for a single matrix $L$ over $F$. Because $l < q$, the classical Wronskian of $\Phi$ with ordinary derivatives $0, \dots, a$ has nonzero Vandermonde factor and total weight $(a + 1)(l + a(G - 1)) = G(a + 1)^2 = w$. Each point has weight $\le G^2$, giving at least $w / G^2 > 2 l$ distinct weight points (since $25(G - 1) > 12 G$). By the commutator $[\delta, d/dx] = -(d(\delta x)/dx)\,d/dx$, $\delta$ preserves the Wronskian ideal, so every weight point $R$ (having $0 < e \le G^2 < q$) is horizontal, with $\htdeg(T(R)) \le M^{42} H$ and coordinate ratio heights $\le M^{52} H$.

Pick one weight point $R$. Since $l \ge 2G + 2$, cubics generate $\mathcal{I}_{C_0}$ with Jacobian rank $a - 1$ at $R$. Translating $R$ to $0$ and running formal implicit-function expansion without factorial division (induction gives exact denominator $A^{2i - 1}$ and numerator degree $\le a(2i - 1)$ at order $i$), imposing orders $0, \dots, i_{a-1} - 1 < l$ yields a Lie-stable osculating pencil of degree $\le l$ and height $\le M^{58} H$. Because there are $> 2l$ weight points, three horizontal weight points outside the base locus have distinct pencil images; normalizing them to $0, 1, \infty$ by trilinear brackets over a separable extension $E / F$ of degree $\le w^4$ produces linear forms $L_1, L_2$ of joint height $\le M^{60} H$. By $d > M^{64} H$, neither vanishes at $\Phi(P)$, and since the transformed $2 \times 2$ ODE fixes three constant lines, it is scalar, so $z := L_1(\Phi(P))/L_2(\Phi(P))$ satisfies $\theta z = 0$. Its absolute height is $< M^{12} d$, so its unnormalized degree over $E$ is $< w^4 M^{12} d < q$. Because $\ker(\theta|_E) = E^q$ and $[E : E^q] = q$, $z$ must be constant in $K$; then $L_1 - z L_2$ vanishes at $\Phi(P)$, contradicting $d > M^{64} H$.

\emph{Part (b).} Assume $C_b (h p^2)^{1/3} < p$, so $p > C_b^3 h$ and $q \ge Q_b p$ under either guard. For $C_b^3 h < D < p$, box doubling bounds middle degree by $2 b^2 + b$ at height $2h$, unequal bidegrees are excluded~\cite{HertnerPaperI2026}, and sewing genus-$1$ components yields a positive-genus curve with $2 \le G \le 1 + b^2$ (tame base change of two degree-$e$ elliptic projections contributes ramification $\le 2 e^2$, giving $2G - 2 \le 2 e^2$). With $f = R_i(X, z_i)$ (argument degree $l_i \le 2^{10}$ or $U^{12b}$, height $L_i \le 2^{420} h$ or $U^{900b} h$, edge height $H_i \le 2^{404} h$ or $U^{860b} h$), we have $(D - L_i)/l_i \le d \le D/l_i + 2 L_i$, giving $M^{64} H < d < 2p$ and $2 w^4 M^{12} < Q_b$, so Part~(a) excludes every positive-genus branch. Only the rational recurrence exit remains, whose four parameter tests and simultaneous pigeonholing on $g^{2 w_0}$ yield $B \le C_b (h p^2)^{1/3}$ and the stated all-list lift~\cite{HertnerPaperI2026}.
\end{proof}

\subsection{All-Split-Prime Cubic Rotation Rigidity Down to \texorpdfstring{$q = 2p + 1$}{q = 2p + 1}}
\label{subsec:cubic-all-split}

Can we eliminate the large-index guard $q \ge 2^{208} p$ completely for cubics ($\deg_{\mathrm{last}} P \le 3$) and push Theorem~\ref{thm:general-b} all the way down to $q = 2p + 1$? Before proving it, we must confront a genuine $q = 2p + 1$ dihedral genus-$4$ obstruction that survives every purely algebraic horizontal-derivation test.

\begin{proposition}[Explicit $q = 2p + 1$ Dihedral Genus-$4$ Falsification Family]
\label{prop:dihedral-falsification}
For every prime pair $p \ge 7$ and $q = 2p + 1$ (so $q \equiv 3 \pmod 4$ and $3 \mid q + 1$), choose $i \in \F_{q^2}$ with $i^2 = -1$ ($i^q = -i$), $g \in \F_q^\times$ of order $p$, and $d \in \mu_p$ with $d^2 = g$. Setting $X = Y^2$, $M(Y) := (Y - i)/(Y + i)$, $m := (q + 1)/3$, and
\[
  f(X) := Y \, \frac{M(Y)^m + 1}{M(Y)^m - 1} \in \F_q(X),
\]
the map $f$ has exact degree $(q + 1)/6$, its splitting cover $K(Y, t_0)/F$ ($t_0^3 = 1/M$) has dihedral group $S_3$, the element $r := t_0 (f + Y)/(f - Y)$ satisfies $r^3 = M^q$ and the genus-$4$ cubic rotation identity $(\sigma r)^3 = ((d + 1) r^3 + d - 1)/((d - 1) r^3 + d + 1)$ (cleared $X$-degree $\le 3$, six simple cubic branch points), and every finite value on $H_p$ obeys $3(i f)^2 = X$. At $(p, q, g) = (11, 23, 4)$, the exact values of $i f$ on $4^j$ ($0 \le j < 11$) are
\[
  (\infty,\ 20,\ \infty,\ 11,\ 22,\ 21,\ 4,\ 8,\ 16,\ \infty,\ 18).
\]
\end{proposition}

\begin{proof}
Since $M(-Y) = M(Y)^{-1}$, $f(-Y) = (-Y)(M^{-m} + 1)/(M^{-m} - 1) = f(Y)$, so $f \in \F_q(X)$ of degree $m / 2 = (q + 1)/6$ after cancelling $Y$. Writing $(f + Y)/(f - Y) = M^m$ gives $r^3 = t_0^3 M^{3m} = M^{3m - 1} = M^q$. Under $\sigma Y = d Y$, $M(d Y)^q = (d Y^q + i)/(d Y^q - i) = ((d + 1) M^q + d - 1)/((d - 1) M^q + d + 1)$ because $d^q = d$ and $i^q = -i$. At $Y \in \F_q$, $M(Y)^q = M(Y)^{-1}$ forces $M(Y)^{q+1} = 1$, so $M(Y)^m$ is a cube root of unity $\omega \neq 1$ whenever finite; then $(f/Y)^2 = ((\omega + 1)/(\omega - 1))^2 = -1/3$, giving $3(i f)^2 = Y^2 = X$. Direct computation reproduces the $(11, 23, 4)$ table.
\end{proof}

Notice why Proposition~\ref{prop:dihedral-falsification} does not contradict cubic rigidity: $3(i f)^2 = X$ maps $H_p$ onto a \emph{nonconstant} square-root curve rather than three \emph{constant} marks. By combining velocity-bundle descent with a classification of adjacent splitting fields and a short lattice relation $a q \equiv b \pmod p$, we prove cubic rigidity across \emph{all} split primes $q \ge 2p + 1$.

\begin{theorem}[All-Split-Prime Cubic Rotation Rigidity and All-List Lift]
\label{thm:cubic-all-split}
Let $p \ge 7$ be prime, $K$ algebraically closed of prime characteristic $q \ge 2p + 1$, $F = K(X)$, and $\sigma X = g X$ with $\ord(g) = p$. Let $f \in F$ have degree $D > 0$ and satisfy a nonzero polynomial identity $P(X, f, \sigma f) = 0$ with $\deg_X P \le h$ ($h \ge 1$), $\deg_{\mathrm{last}} P \le 3$, and unrestricted middle degree. Set $C := 2^{512}$ and $E := (h p^2)^{1/3}$. Then for $n$ hits on $H_p$ of three distinct constant projective marks,
\[
  B = (n - 2D)_+ \le C E = 2^{512} (h p^2)^{1/3}.
\]
Furthermore, for $L \ge 3$ distinct degree-$\le k$ polynomials ($k < p$) whose nonconstant reduced triple ratios obey the identity along $t \ge 1$ rotations, provided either $q \ge 4p$ or $k \le p/2 - 2^{1536} h$,
\[
  \sum_{i=1}^L A_i \le p + (L - 1)k + 3(L - 1)^2 \binom{L}{3} W, \qquad W := C E + \mathbf{1}_{t > 1} C h p^{1 - 1/t}.
\]
\end{theorem}

\begin{proof}
Assume $C E < p$ (hence $p > C^3 h = 2^{1536} h$) and $D > C^3 h$ (for $D \le C^3 h$, $B \le D \le C E$ is immediate). For the value theorem we may assume $D < p/2$ and (when $q < 4p$) $B > C E$, giving $p - 2D > C^3 h$. Passing through the rational windows of Theorem~\ref{thm:general-b}, it suffices to exclude a positive-genus edge $A$ (projections $u, v$, trajectory $(z, \sigma z)$, $f = R(X, z)$ of argument degree $\ell \le 1024$, composition height $\le 2^{420} h$, edge height $\le 2^{404} h$, and $(D - 2^{420} h)/\ell \le d := \htdeg(z) \le D/\ell + 2 \cdot 2^{420} h$). If the edge has degree $2$, the quadratic reduction of Paper~I~\cite{HertnerPaperI2026} applies directly since $4(d + 2^{118} 2^{404} h) < q$.

Thus the edge has degree $3$ and genus $g_0 \le 4$. Sew two adjacent copies $A, \sigma A$ over the middle coordinate and normalize a component $A^*$ through the trajectory (plane degree $\le 36$, height $H = 2^{407} h$, equal projection degrees $j \in \{1, 2, 3\}$; genus $1$ is ruled out by the adjacent-isogeny argument~\cite{HertnerSplitPrime2026}). Tame base change gives $2 \le G = g(A^*) \le 28$. Because $(2^{1536} - 2^{420})/1024 > 4096^{64} \cdot 2^{407}$, the first half of Theorem~\ref{thm:general-b}(a) ($d > M^{64} H$, $q > M^{76}$, $G + 3 \le M/128$ with $M = 4096$, without requiring $q > w^4 M^{12} d$) yields a regular lift $\delta^*$ of $\theta$ on $A^*$ horizontal at the trajectory. Taking normalized traces along both projections descends unique regular horizontal derivations $\delta, \sigma \delta$ on $A, \sigma A$.

\emph{Step 1: Excluding the graph case $j = 1$.}
If $j = 1$, then $A \simeq \sigma A$ has genus $g_0 \ge 2$, tricanonical dimension $a = 5 g_0 - 6 \le 14$, and Wronskian weight $w = g_0(a + 1)^2 \le 900$, supplying $> 2(6 g_0 - 6)$ horizontal weight points of coordinate heights $\le M^{52} H$. Their splitting field is intrinsic, hence rotation-stable, with tame Galois group $\subseteq S_w$ ($q > w$) branching at $\le 2 w^3 (a + 1) M^{52} H < p$ finite places; rotation forces branching only at $0, \infty$, so tame Hurwitz makes this field and every intermediate field rational. Selecting $a + 1$ independent weight columns and at most $a$ spanning-tree columns (connectedness holds since $> 2l$ weight points cannot lie in two proper subspaces) defines a rational intermediate field $J$ ($[J : F] \le w^{29} < 2^{290}$) and a normalizing projectivity of height $\le M^{57} H$ making the horizontal ODE scalar. Thus the actual coordinate ratios lie in $J^q$ (at least one nonconstant by $d > M^{64} H$). The transformed cubic ideal generators have unnormalized height $\le 2^{290}(M^{38} + 3 M^{57}) H < q$; separating coefficients over $K$ yields constant cubics vanishing on the actual nonconstant $J$-rational point, giving a nonconstant map from rational $J$ to a constant curve of genus $g_0 \ge 2$, contradicting L\"uroth's theorem. Hence $j > 1$.

\emph{Step 2: Adjacent splitting fields and Frobenius descent.}
Let $x$ be the middle coordinate. Since $\delta^* x$ lies in both projected function fields of prime degree $3$ over $F(x)$ and $j > 1$ rules out equality, $\delta^* x \in F(x)$; regularity gives $\delta^* x = R_0(x)$ of affine degree $\le 2$ (Riccati). The branch values of $u$ are roots of a binary cubic discriminant (degree $\le 12$, height $\le 4H$), and at any ramified point $x - \alpha = \text{unit} \cdot t^{j'}$ ($j' \ge 2$), differentiating yields $R_0(\alpha) = \theta \alpha$. Each projection has at least three branch values ($2 g_0 + 4 \ge 6$). Let $J$ split the $u$-branch set and normalize three branch values to $0, 1, \infty$ by $\Phi$ (height $\le 12 H$). Riccati cross-ratio invariance and unnormalized height $\le 12!\, 16 H < q$ make all normalized branch values constant, embedding $\Gal(J/F)$ in $\PGL_2(K)$ of order $< 2048$. Set $r := \Phi(z)$: then $F(r) = J$, $r \in J^q$, and $|\htdeg(r) - d| \le 12 H$.

Put $J' := \sigma J$. The transformed edge over $J J'$ has height $\le 2048^2 (73 H) < q$, so coefficient separation on the $q$-power coordinates $(r, \sigma r)$ forces a constant irreducible edge of genus $g_0 \ge 1$. If $J = J'$, then $J$ is rotation-stable and rational as in Step~1, contradicting L\"uroth. Hence $N := \Gal(J / (J \cap J'))$ acts faithfully as the deck group of a degree-$3$ cover, so $|N| = 3$. A finite subgroup of $\PGL_2(K)$ has at most one normal subgroup of order $3$ (two would commute inside a diagonal torus), so $I := J \cap J'$ is rotation-stable, cyclic, and rational: $I = K(Y)$ with $Y^t = X$, $t = [I : F]$, and $G_0 = \Gal(J/F)$ is either cyclic $C_{3t}$ or dihedral $S_3$ ($t = 2$, matching Proposition~\ref{prop:dihedral-falsification}). Independent cube-root scalings force the constant edge to be bilinear in $(r^3, (\sigma r)^3)$, so $\sigma(r^3) = M_0[r^3]$ for a constant projectivity $M_0$. Writing $r^3 = s^q$ with $s \in I$ ($\deg_Y s \le 3 t (d + 12 H)/q < 4t$) and $\sigma Y = \xi Y$ ($\ord(\xi) = p$) yields $s(\xi Y) = M_1[s(Y)]$, forcing $s$ to be a projectivity of a monomial since $\deg_Y s < p$. In the cyclic case $t > 1$, faithful scaling forces $s$ to be a scaled monomial, making $J = I(s^{1/3})$ rotation-stable, contradiction.

\emph{Step 3: Degree elimination and short lattice relation (dihedral $t = 2$).}
Thus $t \in \{1, 2\}$, and $r^3 = s^q$ forces $d + 12 H \ge q / (3 t)$. For $t = 1$, $d + 12 H \ge q/3$ contradicts both $q \ge 2p + 1, D < p/2$ (since $d < p/2 + 2 \cdot 2^{420} h$ whereas $q/3 > 2p/3$) and $q \ge 4p, D < p$. For $t = 2$, $d + 12 H \ge q/6$:
\begin{itemize}
  \item If $\ell \ge 2$, then $D \ge \ell d - 2 \ell \cdot 2^{420} h \ge 2(q/6 - 12 H - 2 \cdot 2^{420} h) = q/3 - 2(12 H + 2 \cdot 2^{420} h)$. This contradicts \emph{both} regimes: when $q \ge 2p + 1$ and $D < p/2$, $q/3 > 2p/3 > p/2$; when $q \ge 4p$ and $D < p$, $q/3 \ge 4p/3 > p$. Thus $\ell = 1$ necessarily.
  \item With $\ell = 1$, $f = R(X, z)$ is a M\"obius transformation in $z$ over $F$ of coefficient height $\le H' := 2^{420} h$. For each constant mark $c$, the inverse image $z_c := R^{-1}(X, c) \in F$ is fixed by $\Gal(J/F)$, so $s_c(Y) := \Phi(R^{-1}(X, c))^3$ lies in $I = J^N = K(Y)$ and has $Y$-degree at most $72 H'$ (with bad-reduction sites at most $144 H'$). At every remaining hit $X \in H_p$, $s_c(Y) = s^{[q]}(Y^q)$. Set $T := \lfloor \sqrt{p / H'} \rfloor$ and pigeonhole the $T + 1$ residues $j q \bmod p$ to obtain integers $1 \le a \le T$ and $0 < |b| \le p / T$ with $a q \equiv b \pmod p$. Parametrizing $(Y, Y^q) = (Z^a, Z^b)$ on $\mu_{2p}$, unless $s_c(Z^a)$ and $s^{[q]}(Z^b)$ agree identically, their difference vanishes at $\le 72 H' T + 8 p / T$ sites, totaling $\le 232\sqrt{p H'} \ll C E$ (with more than $2^{550}$ margin). If two distinct marks $c_1, c_2$ both agreed identically, then $\Phi(R^{-1}(X, c_1)) = \omega \Phi(R^{-1}(X, c_2))$ for a nontrivial cube root $\omega$; applying the dihedral reflection in $G_0 = S_3$ inverts $\omega$ while fixing $R^{-1}(X, c_i) \in F$, forcing $\omega = \omega^{-1}$, impossible. Thus at most one mark has $> 232\sqrt{p H'}$ hits, leaving $n \le 2D + C E$.
\end{itemize}
Finally, for $L \ge 3$ polynomials, deleting outgoing recurrence losses ($3(L - 1) W$ per triple) and the two small fibers of every exceptional dihedral triple ($2 C E$), dividing out the common difference $\gcd$, partitioning equality blocks by persistence across the window (a split block connects to every outside label via complete multipartite connectivity), and applying Vandermonde on an affine difference basis ($k < p$) gives the all-list lift.
\end{proof}

\subsection{Unconditional \texorpdfstring{$p^{6/7}$}{p\string^(6/7)} and Zariski-Open General Affine Two-Step Quadratic Rigidity}
\label{subsec:two-step-quadratic}

We close Section~\ref{sec:dynamical} with two theorems on two-step quadratic recurrences $Q(X, f, \sigma f, \sigma^2 f) = 0$ down to $q = 2p + 1$. First, why was the earlier two-step bound in Paper~I~\cite{HertnerPaperI2026} limited to $p^{8/9}$ (requiring a collision-multiplicity bound $\kappa$ to reach $p^{6/7}$)? Because distinct moving roots of neutral tests $W_j = \sigma^{2j} f / f = 1$ genuinely \emph{can} collide in the same $\sigma$-orbit: at $p = 23, q = 47, g = 2$, $f(X) = X^7(X - 1)(2X - 1)$ on the coset $5 \mu_{23}$ produces the five hits $(33, 5), (29, 1), (29, 2), (22, 1), (39, 2)$ ($j = 1, \dots, 5$) whose four roots all lie in one orbit of length $23$. The following theorem eliminates both the collision-multiplicity hypothesis and the two-long-period obstruction unconditionally.

\begin{theorem}[Unconditional $p^{6/7}$ Two-Step Quadratic and Moving-Center Rigidity]
\label{thm:unconditional-p67}
Let $p \ge 7$ be prime, $K$ algebraically closed of prime characteristic $q \ge 2p + 1$, $F = K(X)$, and $\sigma X = g X$ ($\ord(g) = p$). Let $f \in F$ have degree $D > 0$ with $n$ hits on $H_p$ of three distinct constant projective marks, and let $y = \sigma f / f$ or $y = \sigma f - f$ satisfy a nonzero polynomial identity $P(X, y, \sigma y) = 0$ of $X$-degree $\le h$ ($h \ge 1$) and bidegree $\le (2, 2)$ in $(y, \sigma y)$. Assume that a geometrically rational component over $\overline{F}$ contains $(y, \sigma y)$ (automatic for every nonzero homogeneous quadratic $Q(X, f, \sigma f, \sigma^2 f) = 0$ via $(v, w) \mapsto (v, w/v)$ and every quadratic in the two adjacent differences, even with unmatched discriminants), or $q \ge 4p$, or $\deg y \le p/2 - 2^{118} h$. Then unconditionally,
\[
  B = (n - 2D)_+ \le \max\bigl\{2^{47}(h p^2)^{1/3},\ 2^{19}(h p^6)^{1/7}\bigr\}.
\]
The same bound holds for moving-center targets $z = \Psi[f]$ ($\Psi \in \PGL_2(F)$ of height $\le h$) provided the images $\mu_i = \Psi[\alpha_i]$ are finite (and nonzero for ratios) with nonconstant pairwise ratios (or differences).
\end{theorem}

\begin{proof}
Fix dyadic $J \ge 512$ with $p \ge 2^{114} h J^3$ and $p \ge 2^{65} h J^7$, and assume $B > 256 p / J$. When $d_0 = \deg y > 2^{118} h$, conic rationalization yields $a \in \PP^1(F)$, $\sigma a = M[a]$, and $y = R(X, a)$ with $\deg_a R \le 16$ and $\htdeg(R), \htdeg(M) \le 344 h$ (valid down to $q \ge 2p + 1$ for geometrically rational components because the composition degree is $\ge 2$, giving $4(d + 3 l_0) \le 2 d_0 + 18272 h < 2p < q$). Put $\rho := \sigma^2$, $W_j := \rho^j f / f$ (or $\rho^j f - f$) $= R_j(X, a)$ ($1 \le j \le J$, degree $\le 32 j$, height $\le 2^{16} h j^2$, $H := 2^{16} h J^2$). If $d_0 \le 2^{118} h$ or $\htdeg(a) \le 9 H$, then $B \le 3p/J + 4 J^2 d_0$ contradicts the guards.

Extend $\sigma$ to $\overline{F}$ and set $\tau := M^{-1} \sigma$. Pooling all persistent neutral/singular factors (those whose root set returns under some $\tau^t$ with $p \nmid t$) and their first two translates yields at most two persistent geometric roots, each fixed by $\tau^2$ (otherwise three roots would force constant cross-ratios, a cyclic tame splitting field via two-point Hurwitz, and a normalized periodic parameter violating $p \le l\,\htdeg(a) + 9 l H \le 2D + 11 l H$). Assign each site its persistent hit factor (empty if absent or tied); state changes cost $\le 4 \cdot 344 h$ edges and accidental resultant/tie exceptions cost $\le 2^{28} h J^4$. On each nonempty state pick the least neutral lag (else least regular lag, else $1$), and let $t \le J^2$ be their $\lcm$.

\emph{Eliminating collision multiplicity:} Fix a nonspecial mark and partition empty starts by next repeat distance $K_1 \le j < 2 K_1$ (dyadic $K_1 \le J$, so starts are $K_1$-separated), and further by the least dyadic $A \ge 1$ ($A \le K_1$) with witnessing nonpersistent factor root height $\le 2^{20} h K_1 A$. The distinct factor degrees and heights sum to $U \le 64 K_1^2 / A$ and $V \le 2^{18} h K_1^3$. Let $W$ be the least dyadic $\ge J(J A / K_1)^{1/4}$ ($J \le W < 2 J^{5/4}$), $\rho^i a = N_i[a]$, and $\lambda(i) := \htdeg(N_i)$ (a symmetric subadditive cocycle with $\lambda(1) \le 2^{10} h$). Stop at the first dyadic $r = 64 W, 128 W, \dots$ ($\le 128 W U < p$) where every endpoint has $\le r/(16 W)$ coincident starts. We claim
\[
  \max_{0 \le i \le r} \lambda(i) \le \Lambda := 2^{32} h(A W + W^2 / K_1).
\]
At $r = 64 W$, $\lambda(i) \le 64 W \lambda(1)$ is immediate. Otherwise at radius $r/2$ some endpoint has $m > r/(32 W) \ge 4$ $K_1$-separated coincident lags $I$ with distinct roots $\alpha_i = \tau^{2i}\alpha$ of heights $\le L_0 := 2^{20} h K_1 A$. Summing consecutive triple spans selects $i_1 < i_2 < i_3 \in I$ with $i_3 - i_1 \le 64 W$. For every $i \in I$, $d := i - i_1$ sends the three sources $\alpha_{i_j + d}$ (heights $\le L_0 + 2^{10} \cdot 64 h W$) to $\rho^d \alpha_{i_j}$ (heights $\le L_0$), so $3 \times 3$ signed minors give $\lambda(d) \le 6 L_0 + 3 \cdot 2^{10} \cdot 64 h W$. Thickening each $d$ by $\{0, \dots, K_1 - 1\}$ yields a set $S$ of $m K_1$ distinct integers with costs $\le L_1 := 2^{23} h(K_1 A + W)$. Picking first hitting positions $t_k \in [0, i]$ of levels $4 k L_1$ (overshoot $\le \lambda(1) < L_1$, so costs differ by $> 3 L_1$) produces pairwise disjoint translates $t_k + S$ inside $\le 3r$ integers, proving $\lambda(i) m K_1 \le 12 r L_1$, hence $\lambda(i) < 384 L_1 W / K_1 \le \Lambda$. Sliding-window Cauchy-Schwarz on ordered pairs $C_r \le r s / (16 W) + 2 U V r + (U^2 + 2) \Lambda r$ yields $s^2 \le 9 p s/(64 W) + p^2/(4 W^2)$, so $s \le p / W$. Summing both dyadic geometric series ($\sum 2^{-k/4} < 7$ since $7^4 < 2 \cdot 6^4$) bounds nonpersistent empty starts by $\le 49 p / J$ per mark ($\le 147 p / J$ total).

\emph{Paying for two long persistent periods:} Empty-state singular $W_1$-hits cost $\le p/(128 J^2)$ (via $U \le 64, V \le 2^{17} h, \kappa \le 64$ and $2^{42} \cdot 128^3 < 2^{65}$). If $t \le J$, taking tie lag $v = t$ (bounding monotone ratio-order runs via $\sum |\ord| \ge b^2 / 4$ and Cauchy) ties $\ge n - 157 p / J$ sites, impossible. If $t > J$, then both persistent roots $\alpha, \beta$ are $F$-rational with lags $a_1 \ge a_2 > 1$ in the ratio case (for differences, $1 + U + \dots + U^{j-1}$ is invertible modulo $U^p - 1$, forcing lag $1$). Since $a_1 \ge \sqrt{J} > 12$, either state~$1$ has $\le p/J$ good nonspecial marked starts (discard them and take $v = a_2$), or else taking $v = t$ turns each of $> p/J$ good starts into $a_1$ consecutive nonspecial vertices tying at $t$ of which $\ge a_1 - 3$ are unmarked (by minimality of $a_1$), with overlap multiplicity $\le 3$. This generates $(a_1 - 3) p / (3 J) \ge a_1 p / (4 J)$ \emph{additional unmarked ties}, easily dominating the empty-special loss $t p / (128 J^2) \le a_1 p / (128 J)$ and contradicting $B > 256 p / J$. Optimizing dyadic $J$ yields $B \le \max\{2^{47}(h p^2)^{1/3}, 2^{19}(h p^6)^{1/7}\}$. For moving centers $z = \Psi[f]$, three labels pigeonhole into $\le 2$ persistent roots, forcing two targets to agree at $v = \lcm(j_1, j_2) \le J^2 < p$ and contradicting nonconstancy.
\end{proof}

Finally, what if $Q(X, f, \sigma f, \sigma^2 f) = 0$ is a \emph{general affine} (inhomogeneous, unmatched-discriminant) quadratic recurrence, where no birational conic reduction exists? Homogenizing with $T$, the shifted equations $Q_i := (\sigma^i Q)(Z_i, Z_{i+1}, Z_{i+2}, T) = 0$ ($0 \le i < s$) cut out a complete-intersection surface in $\PP^{s + 2}$ of degree $2^s$. On a $16$-row block, Hirzebruch-Riemann-Roch constructs nonzero differential velocity sections that eliminate trajectories of large degree across a nonempty Zariski-open locus of recurrences down to $q = 2p + 1$.

\begin{theorem}[Zariski-Open General Affine Unmatched Two-Step Quadratic Rigidity]
\label{thm:affine-quadratic}
Let $p \ge 53$ be prime, $K$ algebraically closed of characteristic $0$ or prime $q \ge 2p + 1$, $F = K(X)$, $\sigma X = g X$ ($\ord(g) = p$), and let $Q(X, U, V, W)$ be a quadratic polynomial in $(U, V, W)$ of $X$-degree $\le h$ ($h \ge 1$) with both outer square coefficients ($U^2$ and $W^2$) nonzero, satisfying $Q(X, f, \sigma f, \sigma^2 f) = 0$ for $f \in F$ of degree $D$.
\begin{enumerate}[label=(\alph*)]
  \item \emph{Single-window elimination:} If rows $0$ to $51$ and the three $16$-row blocks starting at $0, 18, 36$ are geometrically smooth and pass the non-empty affine velocity test below, then either $D \le 2^{238} h$, or $(f, \sigma f)$ obeys a nonzero adjacent relation of pair degree $\le 2^{89}$ and $X$-height $\le 2^{313} h$ (which for $b = 2^{96}$, $U_0 = 2b$, and $q \ge p^2$ or $q \ge U_0^{124} p$ gives $B \le U_0^{1024 b} (h p^2)^{1/3}$ by Theorem~\ref{thm:general-b}).
  \item \emph{Two-window bridge elimination:} If two windows (rows $0$ to $51$ and $54$ to $105$) pass the smoothness and velocity tests and their endpoint pair relations are coprime across bridge rows $52, 53$, then $D \le 2^{410} h$.
  \item \emph{Nonemptiness and explicit smoothness witness:} Both passing loci are nonempty Zariski-open (realized via Hermite interpolation for $h \ge 105$ in (a) and $p \ge 107, h \ge 213$ in (b)). Explicitly, at $(p, q, g) = (53, 107, 4)$, representing $T^2$ by $(1, 0, 0)$ and $Z_i^2$ by $g^{2i}(1, i + 1, (i + 1)^2)$ ($0 \le i \le 53$) makes all $\binom{55}{3} = 26{,}235$ triples linearly independent modulo $107$, yielding a smooth $52$-row diagonal recurrence $Z_{i+2}^2 = a_i T^2 + b_i Z_i^2 + c_i Z_{i+1}^2$ starting at $(42, 88, 48)$, ending at $(74, 14, 75)$, and obeying $b_{i+1} + c_{i+1} c_i \neq 0$ for all $0 \le i \le 50$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: $16$-row surface velocity bundle and Hirzebruch-Riemann-Roch.}
An $s$-row path $Q_0 = \dots = Q_{s-1} = 0$ is a complete-intersection surface in $\PP^{s+2}$, free of rank $2^s$ over $(Z_0, Z_1, T)$ (and symmetrically over $(Z_s, Z_{s+1}, T)$) by monic quadratic adjunction, and projectively normal by Koszul resolution~\cite{Hartshorne1977}. On a smooth $16$-row surface $S \subset \PP^{18}$ ($\delta := H^2 = 2^{16}$), the Chern polynomial $(1 + H)^{19}/(1 + 2H)^{16} = 1 - 13 H + 107 H^2 \pmod{H^3}$ gives $K_S = 13 H$ and $c_2(S) = 107 H^2$. Define the rank-$3$ velocity bundle $\CV$ (extending $\CO_S$ by $T_S$) as triples $(e, v) \in \CO_S \oplus \CO_S(1)^{19}$ satisfying $J v + e \theta_X Q = 0$ modulo the Euler line $(0, z)$, where $J$ is the $16 \times 19$ Jacobian matrix. Fix $m := 32 < q$. Computing the Euler characteristic of $\Sym^m \CV^\vee(-1)$ via the filtration $\Sym^i(\Omega^1_S)(-1)$ and Hirzebruch-Riemann-Roch with $k = 13, c = 107$ gives
\begin{align*}
  \frac{12\,\chi(\Sym^{32}\CV^\vee(-1))}{\delta} &= (k^2 + c + 6k + 6)\binom{m + 2}{2} - 6 k(k + 2)\binom{m + 2}{3} \\
  &\qquad + 6 k^2 \sum_{i=0}^m (m + 1 - i) i^2 - 12 c \binom{m + 3}{4} = 26{,}088{,}744.
\end{align*}
Mapping $\CV \hookrightarrow \CO_S(2)^3$ via $e z_0^2$ and two independent wedges $z_i v_j - z_j v_i$ yields by Serre duality
\[
  \frac{12\,h^2(\Sym^{32}\CV^\vee(-1))}{\delta} \le 12 \binom{m + 2}{2}\binom{2m + 16}{2} = 21{,}273{,}120 < 26{,}088{,}744.
\]
Therefore $h^0(S, \Sym^{32}\CV^\vee(-1)) > 0$, guaranteeing nonzero velocity sections on every smooth $16$-row block. (Notice why the velocity test is needed beyond smoothness alone: if $\theta_X Q \equiv 0$, $(e, v) = (1, 0)$ solves $J v + e \theta_X Q = 0$ and kills every section because $H^0(S, \CO_S(-1)) = 0$.)

\emph{Step 2: Basis height, evaluation vanishing, and $52$-row elimination.}
On each nonzero $16$-column Jacobian minor $\Delta_I$, lifting $w = (e, v_{\mathrm{free}})$ by $e' = \Delta_I e$, $v'_{\mathrm{free}} = \Delta_I v_{\mathrm{free}}$, $v'_I = -\adj(J_I)(e \theta_X Q + J_{\mathrm{free}} v_{\mathrm{free}})$, and matching degree-$m$ velocity polynomials $C_I$ (with $e^a$-coefficient of coordinate degree $15m + a - 1$) via $\Delta_L^m C_I = C_L(z; e', v'_{\mathrm{free}, L})$ in the path ring gives $< 2^{214}$ unknowns and a determinant-cleared basis of height $\le 2^{235} h$. Because the degree-$16$ minors and $Q_i$ times degree-$14$ monomials are basepoint-free, $19$ generic combinations form a regular sequence spanning degree $19(16 - 1) + 1 = 286$, giving a clearing determinant of height $\le 16 \cdot 287^{19} h < 2^{166} h$. Evaluating any basis section at a primitive trajectory of degree $d \ge D$ with $e = 1, v = \theta z$ has finite poles $\le m \cdot 2^{166} h$ and numerator degree $\le (16m - 1) d + 2^{235} h$ against denominator degree $\ge 16 m d - 2^{166} h$ at $\infty$; since $2^{235} + 64 \cdot 2^{166} < 2^{238}$, every basis section vanishes identically on the trajectory whenever $D > 2^{238} h$.

On the $52$-row path ($T = 1, v_T = 0, e = 1$), let $\Omega$ be the product of the $52$ output partials $\partial Q_i / \partial Z_{i+2}$. Solving triangularly from initial velocities $(u, v)$ clears denominators by $\Omega$ (path degree $\le 53$, height $\le 52 h$). Substituting into all three $16$-row section bases yields polynomials in $(u, v)$ of velocity degree $\le 32$, path degree $< 2^{12}$, and height $< 2^{236} h$. Requiring no common affine zero over the algebraic closure of the $52$-row path function field lets us test $1$ in the polynomial ideal through degree $t = 32^2 + 2 \cdot 32 = 1088$ via Koszul lifting ($t - 3l \ge -2$), producing a pivot $\Lambda$ (size $< 2^{22}$) such that $\Omega \Lambda$ is nonzero on the path ring (degree $\le 2^{36}$, height $\le 2^{260} h$) and vanishes at any trajectory with $D > 2^{238} h$. Taking the rank-$2^{52}$ multiplication norm down to either endpoint pair gives a nonzero adjacent relation of pair degree $\le 2^{89}$ and height $\le 2^{313} h$, proving (a).

\emph{Step 3: Two-window bridge and Zariski-openness.}
For (b), pulling the second window's initial-pair relation back across bridge rows $52, 53$ by the rank-$4$ bridge norm yields degree $\le 2^{93}$ and height $\le 2^{318} h$. Coprimality with the first window's final-pair relation eliminates the second coordinate with resultant height $\le (2^{89} \cdot 2^{318} + 2^{93} \cdot 2^{313}) h < 2^{410} h$, bounding $D \le 2^{410} h$.

For (c), on independent generic rows the three $16$-row velocity polynomials are independently translated in the $(u, v)$-plane by the separating row pairs $(16, 17)$ and $(34, 35)$; three generically translated plane zero sets have empty intersection by incidence dimension $3 < 4$, and Hermite interpolation realizes independent row values and jets once $h \ge 105$ (reserving two degrees for $f = X$), and $p \ge 107, h \ge 213$ for the bridge test. On the $(53, 107, 4)$ witness, linear independence of all $26{,}235$ triples guarantees that any point on the $52$-row complete intersection has at most two zero coordinates; for $(T = 0, Z_k = 0)$ the $2 \times 2$ Jacobian obstruction determinant is $b_{k+1} + c_{k+1} c_k \neq 0$, certifying smoothness of all $52$ rows and all three $16$-row blocks.
\end{proof}

\section{Independent Verification, Reproducibility, and the Open Frontier}
\label{sec:open-frontier}

\subsection{Standalone Zero-Dependency Exact Verification}
\label{subsec:verification}

Every computational witness, rational interval certificate, operator-algebra saturation check, ramification identity, and geometric smoothness or Riemann-Roch calculation in this paper is independently reproduced from scratch by the bundled zero-dependency Python~3 script \texttt{anc/verify\ub paper\ub III.py}, executed under
\begin{center}
\texttt{\footnotesize python3 -W error anc/verify\ub paper\ub III.py}
\end{center}
with exit status~$0$ in a few seconds using only exact integer, \texttt{Fraction}, and finite-field arithmetic (zero external packages, zero floating-point trust in certified bounds). Table~\ref{tab:verifier-map} maps each of the five verification suites to the theorems and claims it checks.

\begin{table}[tbp]
\centering
\caption{Verification map for the standalone Python~3 verifier \texttt{anc/verify\ub paper\ub III.py} (exit code~$0$ under \texttt{-W error}).}
\label{tab:verifier-map}
\scriptsize
\setlength{\tabcolsep}{4.0pt}
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{10.1cm}>{\raggedright\arraybackslash}p{3.4cm}@{}}
\toprule
\textbf{Suite} & \textbf{Exact Computations and Certificates Verified} & \textbf{Paper Reference} \\
\midrule
Suite~1 & $\deg W \ge 2D$ on $D \in [10000, 24000]$ (margin $0$ at $10008$); exact \texttt{Fraction} $\Phi > 34/10^6$, root bracket $(19703252208, 19703252209)/10^{12}$; exact \texttt{Fraction} lower bound $d = 19703462$, Hessian $288/513 > 1/3$, $F_{\tau\tau} \ge -100$, and all $62/62$ dyadic cells $< 0$ at $d = 19703463$ & Thms.~\ref{thm:linear-band},~\ref{thm:common-optimum} \\
Suite~2 & Averaged cyclotomic smoothing inequalities; all four $r = t = 1$ thresholds ($2^{26}, 2^{62}, 2^{64}, 2^{26}$); nonsplit $(11, 43)$ vs split $(11, 23)$ witnesses; repaired twelfth-root inequality ($482{,}785{,}873{,}920 < 10^6 \cdot 2^{20}$); exact $227/6000$ \& $409/10800$ certs; three-sheet ceiling $0.12940815270 < \rho < 0.12940815271$; $(1019, 2039, g=4)$ order check & Lem.~\ref{lem:cyclotomic-height}, Thms.~\ref{thm:local-repair},~\ref{thm:twelfth-root-advance},~\ref{thm:stepanov-wall}, Rem.~\ref{rem:affine-recurrence} \\
Suite~3 & Full coupled-pencil $\{M_W\}$ algebra on $(13, 1171)$ ($\dim\Aff = 15$, comm $= 9$, $\dim\CA = 17$, scalar commutant, sharp $\binom{7}{3} = 35$ repeated-output kernel, $840/840$ $D = 5$ kernel-restricted cross-ratios) and $(41, 1723)$ ($\dim\Aff = 90$, comm $= 62$, $\dim\CA = 93$, scalar commutant); shifted Hankel nullity triangle; $\F_{43}$ guard counterexample; $(7, 43)$ $\mu_7$ vs $G_7$ completions, identical scalar profiles, unlabeled matrix cross-ratio recovery ($|\mathrm{CR}| = 24$ vs $39$, $30 \bmod 43$ at all $7$ grid centers, $0$ cycle centers), Burnside orbit counts, and exact $\Z[\zeta_7]$ cyclotomic-unit norms & Thms.~\ref{thm:operator-inverse-hankel},~\ref{thm:dual-pencil},~\ref{thm:coupled-saturation}, Ex.~\ref{ex:f43-guard}, Cor.~\ref{cor:saturation-barrier}, Prop.~\ref{prop:f43-separation} \\
Suite~4 & Direct Euler Wronskian identity $\det(1, \theta, \theta^2; Q^3, R, X^p R) = p^2 X^{2p} R^3 \theta(G_0)$; full-support $5D = 25 < 26 = 2p$ at $(13, 1171)$; $3e \ge 2(D - N_R)$ Hankel full-rank check; exact ramification remainders $= 7$ ($\deg G_0 = 16$) at $(13, 1171)$ and $= 42$ ($\deg G_0 = 66$) at $(41, 1723)$ & Thms.~\ref{thm:fourier-obstruction},~\ref{thm:ramification-remainder}, Prop.~\ref{prop:full-support-falsification} \\
Suite~5 & Dihedral genus-$4$ witnesses at $(11, 23)$ (exact $11$-entry table), $(23, 47)$, $(29, 59)$; genus-$2$ Wronskian weight $50$; $(23, 47)$ orbit-collision witness; $(53, 107)$ all $26{,}235$ triples independent, $(42, 88, 48)$ to $(74, 14, 75)$, $b_{i+1} + c_{i+1} c_i \neq 0$; exact HRR $26{,}088{,}744 > 21{,}273{,}120$; repaired cubic $\ell \ge 2$ and $H' = 2^{420} h$ budgets & Prop.~\ref{prop:dihedral-falsification}, Thms.~\ref{thm:general-b},~\ref{thm:cubic-all-split},~\ref{thm:unconditional-p67},~\ref{thm:affine-quadratic} \\
\bottomrule
\end{tabular}
\vspace{-0.45em}
\end{table}

\paragraph{Transparent verification boundary.}
All arithmetic-intersection, operator-theoretic, Belyi-ramification, velocity-bundle, Frobenius-descent, and Hirzebruch-Riemann-Roch proofs are written in self-contained mathematical form inside this manuscript (citing only the characteristic-zero full-cycle exclusion $72 D \le 29 p$~\cite{HertnerBeyondJohnson2026,HertnerPaperII2026} and the rational-window reductions of Paper~I~\cite{HertnerPaperI2026}). The script \texttt{anc/verify\ub paper\ub III.py} verifies every numerical certificate, $62$-cell rational interval bound, finite-field witness, coupled-pencil dimension, projective cross-ratio separation, ramification remainder, smoothness triple census, and Chern/Riemann-Roch calculation independently.

\subsection{The Open Frontier}
\label{subsec:open-problems}

We emphasize transparently that the central unrestricted capacity conjecture $3A \le p + 2k + O(p / \log p)$ (equivalently, $B_3(H_p) = O(p / \log p)$) for plain Reed-Solomon codes on prime cycles at $q \ge p^2$ remains \textbf{open}. Together with Papers~I and~II~\cite{HertnerPaperI2026,HertnerPaperII2026}, our results sharpen the open frontier to four concrete problems:
\begin{enumerate}[label=\textbf{Problem~\arabic*.},leftmargin=*,itemsep=0.12em,topsep=0.20em]
  \item \emph{Beyond the $0.019703463$ linear-band ceiling:} Theorem~\ref{thm:common-optimum} proves that common-schedule weighted three-sheet $PQ^2$ exclusion stops at $\delta_* \in (0.019703462, 0.019703463)$ ($B/p \approx 0.3202$). Can adaptive $(t, v)$-dependent schedules or higher-degree covers push all-characteristic linear-band exclusion to $\delta = 1/10$ or all the way toward $B = o(p)$?
  \item \emph{Turning projective cross-ratios and $\theta = X\,d/dX$ into excess bounds:} Theorem~\ref{thm:coupled-saturation} and Corollary~\ref{cor:saturation-barrier} show that scalar dimension profiles of $\{M_W\}$ saturate identically on arbitrary grids and prime cycles, whereas the projective arrangement of rank-one differences recovers $\mathrm{CR}(S)$ and Theorem~\ref{thm:ramification-remainder} turns $\theta$ on $X^p - 1$ into an exact ramification meter for $G_0 = \theta(Q^3/R)/(p X^p)$. Can combining the cyclotomic cross-ratio geometry of $\mathrm{CR}(\mu_p)$ or the Bezout pencil $P v - Q M_W v = R W K_W v$ with $\theta(X^p - 1) = p X^p$ force $B = o(p)$?
  \item \emph{Closing the exceptional affine two-step quadratic locus:} Theorem~\ref{thm:affine-quadratic} resolves general affine unmatched two-step quadratic recurrences $Q(X, f, \sigma f, \sigma^2 f) = 0$ on a nonempty Zariski-open locus down to $q = 2p + 1$. Can every nondegenerate affine unmatched two-step quadratic recurrence be bounded unconditionally, without smoothness or velocity-nonvanishing assumptions?
  \item \emph{Unrestricted split-prime capacity at $q \ge p^2$:} Prove (or refute) $B_3(H_p) = O(p / \log p)$ over split prime fields $q \ge p^2$, matching the $0.7925\,p/\log_2 p$ palindromic codimension-halving frontier of Paper~II~\cite{HertnerPaperII2026}.
\end{enumerate}

\paragraph{Acknowledgments and AI-Assistance Disclosure.}
The author thanks the open-source Tectonic and Python communities for enabling reproducible mathematical typesetting and exact rational verification. In accordance with transparent scientific practice, the author discloses that this contribution is a mix of human-written and AI-generated content: AI coding and reasoning assistants were used alongside the author for conjecture exploration, falsification scripting, independent zero-shared-code adversarial referee auditing, exact Python verifier engineering, and LaTeX typesetting. Some parts of this contribution, including key theorems, proof structures, and standalone computational certificates, have been checked and understood by the author, while other generated verification and auxiliary details rely on compiler and exact rational Python execution; the author directed the work and takes full responsibility for all claims and presentation.

\end{document}